\documentclass[11pt]{amsart}
\newcommand{\postingdate}{December 26, 2026}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Transcendence of Andr\'e's p-adic periods of CM abelian varieties},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 3, \postingdate}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introthm}{Theorem}
\newtheorem*{citedthm}{Conjecture}
\newtheorem*{proposition*}{Proposition}
\newtheorem*{lemma*}{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Qpbar}{\overline{\mathbb{Q}}_p}
\newcommand{\Cp}{\mathbb{C}_p}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fpbar}{\overline{\mathbb{F}}_p}
\newcommand{\Gp}{\Gamma_p}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cU}{\mathcal{U}}

\newcommand{\sP}{\mathcal{P}}
\newcommand{\Fs}{F_\sigma}
\newcommand{\doteqa}{\mathrel{\dot{=}}}
\newcommand{\Om}{\overline{\mathbb{Q}}_p}
\newcommand{\Hone}{\mathrm{H}_1}

\newcommand{\Hcris}{\mathrm{H}_{\mathrm{cris}}}
\DeclareMathOperator{\trdeg}{trdeg}

\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gal}{Gal}

\DeclareMathOperator{\Fil}{Fil}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\im}{im}

\title[Andr\'e's $p$-adic periods of CM abelian varieties]{Transcendence of
Andr\'e's $p$-adic periods of CM abelian varieties}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version 3 (\postingdate)}


\begin{document}

\begin{abstract}
Ancona and Fr\u{a}\c{t}il\u{a} conjectured that the transcendence degree of
the algebra of Andr\'e's $p$-adic periods of a motive with good reduction
that is unramified above $p$ equals the dimension of the homogeneous space
of $p$-adic periods.
In the framework of Ancona and Fr\u{a}\c{t}il\u{a} for motives over $\Qbar$
and over $\Fpbar$,
we prove the conjecture for objects generated by Tate objects and
first cohomologies of CM abelian varieties split by a Galois CM
field $K$ unramified at $p$, whenever the homogeneous space has
dimension at most $2$, a power of Frobenius is complex conjugation,
the decomposition group has order $2$, or $p$ splits completely in $K$. The proof has two parts. The first
is a determinantal multiplicity estimate on universal vector extensions of
abelian varieties, which gives a lower bound for the transcendence degree of
the crystalline coefficients of a homomorphism between the reductions of two
CM abelian varieties of different CM types.  This lower bound needs no
condition on the ramification of $p$; for an elliptic curve with complex
multiplication and supersingular reduction it gives the transcendence of the
crystalline coefficient of every nonzero endomorphism of the reduction that
anticommutes with the complex multiplication, also when $p$ ramifies in the
CM field, as for $\Q(\sqrt{-3})$ at $p=3$.  The second is a computation of
the homogeneous space of $p$-adic periods of CM motives by means of
algebraic Hodge classes.  For these motives the equality of homological and
numerical equivalence that the framework requires is proved here, from a
theorem of Kahn and the Tate conjecture for abelian varieties over finite
fields.  As an application we prove that, for every prime
$p\equiv2,4\pmod7$, the quotients, for $1\le j\le6$,
$\Gp(\langle2j\rangle/7)/\Gp(j/7)^2$ of values of Morita's $p$-adic gamma
function are transcendental, and that $\Gp(1/7)$ and $\Gp(2/7)$ are
algebraically independent over $\Qbar$.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

\subsection{\texorpdfstring{Andr\'e's $p$-adic periods and the conjecture of Ancona and Fr\u{a}\c{t}il\u{a}}{Andre's p-adic periods and the conjecture of Ancona and Fratila}}

Fix a prime $p$, an algebraic closure $\Qpbar$ of $\Q_p$, and write $\Qbar$
for the algebraic closure of $\Q$ in $\Qpbar$.  Let $M$ be a motive over
$\Qbar$ with rational coefficients and good reduction at the prime of $\Qbar$
determined by $\Qbar\subset\Qpbar$.  An algebraic class on the special fibre
of $M$ defines, through the crystalline cohomology of the special fibre and
the comparison isomorphism of Berthelot and Ogus with de Rham cohomology, a
vector in the de Rham realization of $M$ tensored with $\Qpbar$; its
coordinates in an algebraic basis of the de Rham realization are the
$p$-adic periods of Andr\'e \cite[I.5.3]{And03} in the form studied by Ancona and
Fr\u{a}\c{t}il\u{a} \cite{AF25}.  Let $\sP_p(\langle M\rangle)\subset\Qpbar$
be the algebra generated by the $p$-adic periods of all objects of the
Tannakian category $\langle M\rangle$ generated by $M$ \cite[Definition~5.8]{AF25}.
Ancona and Fr\u{a}\c{t}il\u{a} construct a homogeneous space $\cH_M$ of
$p$-adic periods, identified after a choice as in
\cite[Theorem~4.4]{AF25} with the quotient of the de Rham Tannakian
group by the crystalline one \cite[Theorems~6.3 and~6.4]{AF25}, and prove
\begin{equation}\label{eq:AFbound}
  \trdeg_{\Qbar}\sP_p(\langle M\rangle)\le\dim\cH_M
\end{equation}
\cite[Proposition~6.10, (6.2), p.~23]{AF25}.  They call $M$ \emph{unramified above $p$} if
$p$ is unramified in the endomorphism field of every CM object of $\langle
M\rangle$ \cite[Definition~7.6]{AF25}, and conjecture the following.

\begin{citedthm}[Ancona--Fr\u{a}\c{t}il\u{a}, {\cite[Conjecture~8.3, p.~29]{AF25}}]
Let $M$ be a motive over $\Qbar$ with rational coefficients and good reduction
that is unramified above $p$.  Then $\cH_M$ is an irreducible variety and
equality holds in \eqref{eq:AFbound}.
\end{citedthm}

This is the $p$-adic analogue of Grothendieck's period conjecture.
For an example using Mahler's theorem, see the dual Kummer motive
in \cite[Example~9.6]{AF25}. In earlier work
\cite[Theorem~5]{Bak26} the author proved a lower bound
for the transcendence degree of the crystalline Frobenius coefficients of
CM abelian varieties, at primes $p$ for which a power of the Frobenius at $p$
in the Galois group of the CM field is complex conjugation (the supersingular
case).  The present paper treats further cases.

\subsection{The main results}

Let $K\subset\Qbar$ be a Galois CM field, unramified at $p$, with Galois group
$G=\Gal(K/\Q)$ of order $2d$, complex conjugation $c\in G$, and let $s\in G$
be the Frobenius of the prime of $K$ determined by $\Qbar\subset\Qpbar$.  Put
$D=\langle s\rangle$.  Let $\cC_K$ be the Tannakian category of motives over
$\Qbar$ with rational coefficients in the framework of
\cite[\S2, (3) and (5)--(8)]{AF25},
generated by the objects $h^1(A)$, for abelian varieties $A$ over $\Qbar$ with
good reduction at the prime determined by $\Qbar\subset\Qpbar$ that are
isogenous to a product of abelian varieties with complex multiplication by
CM fields isomorphic to subfields of $K$, and by the Tate object
(Definition~\ref{def:CK}). As in Section~\ref{subsec:AF},
we work throughout in the categories of \cite[\S2]{AF25}.
That framework is restricted to motives for which homological and
numerical equivalence coincide, in characteristic $0$ and, for
crystalline cohomology, in characteristic $p$
\cite[\S2, (3) and (6)]{AF25}.  For the abelian varieties considered here the equality is known in
characteristic $0$, and on their reductions it is
Theorem~\ref{thm:H} of Section~\ref{subsec:AF}, a consequence of a
theorem of Kahn \cite{Kah03} and of the Tate conjecture for abelian
varieties over finite fields \cite[Corollary~8.3]{OAI26c}.

\begin{introthm}\label{thm:main}
Let $M$ be an object of $\cC_K$.  Then $M$ is unramified above $p$ and
$\cH_M$ is irreducible.  Moreover
\[
  \trdeg_{\Qbar}\sP_p(\langle M\rangle)=\dim\cH_M
\]
if at least one of the following holds:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\dim\cH_M\le2$;
\item $c\in D$, that is, $s^a=c$ for some $a\ge1$;
\item $|D|=2$;
\item $D=1$, that is, $p$ splits completely in $K$.
\end{enumerate}
\end{introthm}

In case~(d) the statement is that all $p$-adic periods of $M$ are algebraic.
Case~(b) is the case of the earlier paper \cite[Theorem~5]{Bak26}, where the lower bound is
proved for the Frobenius coefficients of abelian varieties; here it is deduced
for the whole algebra of $p$-adic periods of every object of $\cC_K$.
The additional cases handled here include a Frobenius of order two
different from complex conjugation
and the order-three cases of the low-dimensional argument.
For instance, for $K=\Q(\zeta_7)$ and $p=2$ one has
$G=(\Z/7\Z)^\times$, $s=2$ of order $3$ and $c=-1\notin D$, so that (b)
and (c) do not apply.  Here the space $W$ of Section~\ref{sec:CM} has
dimension $2$ (Remark~\ref{rem:nonvacuous}), so $\dim\cH_M\le2$ for
every object $M$ of $\cC_K$ by Proposition~\ref{prop:A}, and (a) gives
the equality for every object of $\cC_K$.

Theorem~\ref{thm:main} rests on a lower bound for the coefficients of
special homomorphisms between the reductions of CM abelian varieties.  Let $F$
be a CM field of degree $2d$ and let $\Sigma_F$ be the set of its $2d$
embeddings into $\Qbar$.  Let $X$, $Y$ be abelian varieties of dimension $d$
over a number field, with good reduction at the prime determined by
$\Qbar\subset\Qpbar$ and with $F$ acting on both, of CM types
$\Phi\ne\Psi\subset\Sigma_F$.  Let $u\colon\bar X\to\bar Y$ be an $F$-linear
isogeny of the special fibres.  Choose generators $\omega_{X,\tau}$ and
$\omega_{Y,\tau}$ of the eigenlines of $F$ in $H^1_{\mathrm{dR}}$, with
coordinates in $\Qbar$, and write $u^*\omega_{Y,\tau}=b_\tau\omega_{X,\tau}$,
with $b_\tau\in\Qpbar^\times$, for the pull-back on crystalline cohomology
identified with de Rham cohomology through the isomorphism of Berthelot and
Ogus.

\begin{introthm}\label{thm:E}
In this situation, with $h=|\Phi\smallsetminus\Psi|$,
\[
  \trdeg_{\Qbar}\Qbar\bigl(b_\tau:\tau\in\Sigma_F\bigr)\ \ge\ \Bigl\lceil
  \frac dh\Bigr\rceil .
\]
\end{introthm}

For $h=1$ this says that the $d$ numbers $b_\tau$, one for each pair of
complex conjugate embeddings, are algebraically independent up to algebraic
factors. For a Galois CM field unramified at $p$, when a power of
Frobenius is complex conjugation, the case $h=1$ is
\cite[Theorem~6.3]{Bak26}.  Theorem~\ref{thm:E} needs no condition on the
ramification of $p$ in $F$.  For an elliptic curve with complex
multiplication by an imaginary quadratic field and with supersingular
reduction, it shows that the crystalline coefficient of every nonzero
endomorphism of the reduction that anticommutes with the complex
multiplication is transcendental, for instance for $\Q(\sqrt{-3})$ at a
place above $3$ (Corollary~\ref{cor:quadratic} and
Remark~\ref{rem:ramified}).

Theorem~\ref{thm:E} is deduced from a
multiplicity estimate on the
universal vector extension of an abelian variety.  Let $A$ and $B$ be abelian
varieties of dimensions $g>b>0$ with good reduction at the prime determined by
$\Qbar\subset\Qpbar$, and let $u\colon\bar B\to\bar A$ be a homomorphism of
special fibres with finite kernel.  Its crystalline realization maps the
dual of de Rham cohomology $\Hone(B)\otimes\Qpbar$ to $\Hone(A)\otimes\Qpbar$,
and Theorem~\ref{thm:zero} bounds from below the transcendence degree of
the field of definition of a subspace $W$ of the image using a chosen
$(b-h)$-plane $\Lambda\subset\Lie V_B\cap
u_{\rm cris}^{-1}(\Lie V_A)$, with scalars extended to the local field
as needed. The first assertion of Theorem~\ref{thm:gamma} below uses
the case of a single algebraic vector.

\begin{introthm}\label{thm:gamma}
Let $p\equiv2$ or $4\pmod7$.  Then for every $j\in\{1,\dots,6\}$ the number
\[
  \frac{\Gp(\langle2j\rangle/7)}{\Gp(j/7)^2}
\]
is transcendental, where $\langle m\rangle\in\{0,\dots,6\}$ is the residue of
$m$ modulo $7$.  Moreover $\Gp(1/7)$ and $\Gp(2/7)$ are algebraically
independent over $\Qbar$, and
$\trdeg_{\Qbar}\Qbar(\Gp(j/7):1\le j\le6)=2$.  Finally, for $p\equiv2\pmod7$ the numbers
$1$, $\Gp(4/7)/\Gp(2/7)^2$ and $\Gp(1/7)^2/\Gp(2/7)$ are linearly independent over $\Qbar$
\textup{(}Proposition~\textup{\ref{prop:lin}}\textup{)}.
\end{introthm}

Here $\Gp$ is Morita's $p$-adic gamma function; $p=2$ is included.
No power of $p$ is $-1$ modulo $7$, so Theorem~2 of
\cite{Bak26} gives no lower bound. The orbit product and reflection
give the upper bound two, including at $p=2$
\cite[Theorem~4 and Appendices~1--2]{Rob01}.
The proof of the first assertion of
Theorem~\ref{thm:gamma} uses Theorem~\ref{thm:zero} for a single algebraic
vector; the proof of the second assertion uses Theorem~\ref{thm:E} with
$d=3$ and $h=2$.  The last assertion also follows from the second;
Proposition~\ref{prop:lin} proves it from the case of a single algebraic
vector, without Theorem~\ref{thm:E}.

The same method gives a lower bound for dihedral Galois groups of order
$4\ell$, $\ell$ an odd prime. For $\ell\ge5$ none of (a)--(d) applies there;
for $\ell=3$ the bound agrees with case~(a). We state it in the
language of Section~\ref{sec:CM}.

\begin{introthm}\label{thm:dihedral}
Let $K$ be as above with $G$ dihedral of order $4\ell$ for an odd prime
$\ell$, with $c$ the central element of $G$ and $s$ of order $\ell$.  Then
for every irreducible right-stable subspace $B$ of the space $W$ of
Section~\ref{sec:CM}, one has $\dim B=\ell-1$ and $r(B)\ge(\ell+1)/2$, where $r(B)$ is the
transcendence degree over $\Qbar$ of the field generated by the periods attached to a basis of
$B$ (Section~\ref{sec:CM}).
\end{introthm}

\subsection{The method}

\emph{The multiplicity estimate.}
Let $\cU(A)$ be the universal vector
extension of an abelian variety $A$ with good reduction. For a
homomorphism $u\colon\bar B\to\bar A$ as in
Section~\ref{sec:zero}, a fixed multiple $p^cu$ admits a lift
on the universal vector extensions completed along the whole
special fibre. In integral local coordinates the linear Taylor
coefficients of this formal homomorphism give the matrix of
$p^cu_{\mathrm{cris}}$ in the induced tangent bases.
A zero estimate of Philippon type on $\cU(A)$
makes a matrix of mixed jets injective at the planes satisfying
\eqref{eq:hyp1}. At the numerical plane its large minors are small
$p$-adically by a length bound on a quotient of the source, retaining
polynomial dependence on the vertical directions. Elimination and
the product formula then bound the dimension of the closure of
the plane from below.

\emph{CM motives.} In the joint category the rational Hodge
class theorem for CM abelian varieties \cite{OAI26c} identifies
the generic group with the Mumford--Tate torus. The special group
is a closed diagonalizable subgroup. On weight-zero characters
the Hodge functions of characters trivial there span over $\Q$
the subspace cut out by zero sums on the orbits $Dg$. In the
ambient category this subspace is spanned by the functions of
special isogenies between balanced types
(Section~\ref{sec:CM}). This reduces Theorem~\ref{thm:main} to lower
bounds for the transcendence degree of the coefficients of such
homomorphisms, which is Theorem~\ref{thm:E}, and to finite group theory in the
cases (a).

\subsection*{Versions}

Version~2 writes out the proofs of a transport identity and of one clause of
Theorem~\ref{thm:zero}, expands the elimination step in the proof of
Theorem~\ref{thm:zero}, corrects two descriptive sentences, and adds exact
references; no result changes.
Version~2 appeared on December 22, 2026 (DOI
\href{https://doi.org/10.5281/zenodo.25553835}{10.5281/zenodo.25553835}).

Versions~1 and~2 used the hypothesis of the framework of \cite{AF25} that
homological and numerical equivalence coincide without stating it in
Theorems~\ref{thm:main} and~\ref{thm:dihedral} and in
Propositions~\ref{prop:torus} and~\ref{prop:A}.  Version~3 proves it for the
motives used here (Theorem~\ref{thm:H}), from a theorem of Kahn \cite{Kah03}
and the Tate conjecture for abelian varieties over finite fields
\cite[Corollary~8.3]{OAI26c}; so Theorems~\ref{thm:main}
and~\ref{thm:dihedral} hold without that hypothesis.  Version~3 also states that
Theorem~\ref{thm:Ebody} contradicts \cite[Example~7.1]{AF25} and names the
step concerned in \cite[I.4.6.4]{And03} (Remark~\ref{rem:ramified} and
Appendix~\ref{app:ramified}); adds Corollary~\ref{cor:quadratic},
Lemma~\ref{lem:several} and Remark~\ref{rem:numerical}; writes out in full the
proof of Lemma~\ref{lem:sections} and the elimination step in the proof of
Theorem~\ref{thm:zero} for $t\ge1$, and adds details to the proofs of
Lemmas~\ref{lem:formal} and~\ref{lem:zeroest}; restates
Lemma~\ref{lem:slope} in three parts and strengthens the example after
Theorem~\ref{thm:main}; removes an unused hypothesis
from Lemma~\ref{lem:minors} and a redundant clause from
Theorem~\ref{thm:gamma} and Proposition~\ref{prop:lin};
proves the dictionary \eqref{eq:fdict} of Section~\ref{sec:gamma} in the
paper, with an exact rational factor, for every prime $p\equiv2,4\pmod7$
including $p=2$, where earlier versions quoted it from \cite{Kas15}; and corrects
references.  The statements of Theorems~\ref{thm:E}, \ref{thm:zero}
and~\ref{thm:Ebody} are unchanged, and no earlier result is renumbered.

\section{Related work}
\label{sec:related}

\emph{$p$-adic periods.} Andr\'e
\cite[I.5.3.5--I.5.3.10]{And03} studies two $\Qbar$-structures
in crystalline cohomology. His Conjecture~I.5.3.10 predicts their
inequality for a lift over $\Qbar$ of a supersingular elliptic
curve when $p$ is unramified in the endomorphism algebra of the lift.
Ancona and Fr\u{a}\c{t}il\u{a}
\cite{AF25} placed these periods in a Tannakian framework, proved the
upper bound \eqref{eq:AFbound}, formulated Conjecture~8.3 and its variants
and computed examples. See also Fr\u{a}\c{t}il\u{a}
\cite[\S2.2, Example~2.2.10 and Conjecture~2.2.24]{Fra26}.
For the dual of the Kummer motive attached to a rational $p$-unit
$a\ne\pm1$, Ancona and Fr\u{a}\c{t}il\u{a} deduce the predicted
transcendence degree from a theorem of Mahler
\cite[Example~9.6, pp.~34--35]{AF25}.
For mixed Tate motives over an open subscheme of the ring of integers
of a number field and a prime in that open, Dan-Cohen
\cite[Theorem~1.1]{DC25} identifies the formal Andr\'e and classical
$p$-adic period algebras compatibly with evaluation. The Coleman
iterated integrals on punctured projective lines considered in
\cite[\S6.5, Proposition~6.1, p.~213]{DC25} are Andr\'e periods.

\emph{Elliptic curves and $1$-motives.}  For elliptic curves over
finite extensions of $\Q_p$, Mohajer \cite[Theorem~4.2]{Moh26}
determines the transcendence degree of the full local de Rham
period matrix.  For good ordinary reduction without geometric CM,
$p\ge5$ and $E_{2,p}(E,\omega)\ne0$, he proves algebraic independence
of the full holomorphic and standard quasi-period ratios over
$\Qpbar$ \cite[Corollary~7.3]{Moh26}. For non-CM elliptic curves
over $\Qbar$ with good ordinary reduction at $p\ge5$, his
Proposition~10.10 deduces, under the crystalline period prediction
\cite[Conjecture~10.9]{Moh26}, the transcendence of the Katz value
$E_{2,p}(E,\omega)$ for a short Weierstrass model and differential over
$\Qbar$ and the algebraic independence of the coordinates of the two
Frobenius eigenlines.  This extends the conditional nonvanishing of Sebbar
and Besrour, who prove under \cite[Conjecture~8.3]{AF25} for
$\End(h^1(E))$ that $E_{2,p}(E,\omega)\ne0$ for every nonzero algebraic
invariant differential $\omega$ \cite[Proposition~8.12]{SB26}.
At a prime of good ordinary reduction, Fan and Wan
\cite[Corollary~10.2]{FW26} state, for an elliptic curve over $\Q$ with
points $P_1,\dots,P_r$ independent modulo torsion, $r\ge1$, the algebraic
independence over $\Qbar$ of the two logarithm coordinates of lifts of the
points to the universal vector extension, the additive coordinates of a
marked point on an extension of the $r$-th power of the curve by a torus,
and, without complex multiplication, the coordinate of the unit-root line of
Frobenius.

For $1$-motives over number fields with good reduction at $p$,
Mohajer and Sebbar \cite[Definition~4.11 and Theorems~4--5]{MS25}
prove their period conjectures at depth~$2$ for the
$\mathcal H_p^{\varpi}$ and $\mathcal H_p^{\varphi}$ pairings and at
depth~$1$ for the $\mathrm h_p$ pairing.  Their subgroup theorem
for $1$-motives uses the $p$-adic analytic subgroup theorem
\cite[Theorems~2--3]{MS25}, \cite[Theorem~2.2]{FP15}.
For an elliptic curve over $\Q$ and a good prime $p\ge5$, ordinary or
supersingular, Stefansson \cite[\S1, Proposed theorem~1 and the paragraph
following it, p.~1]{Ste26} proposes a proof of the algebraic independence
over $\Qbar$ of the $p$-adic elliptic logarithms of the first and second
kind of independent rational points together with the upper-triangular
entries of their Bernardi height matrix.

\emph{CM abelian varieties and gamma values.} For Morita's
$p$-adic gamma function \cite{Mor75}, see
\cite[p.~1, the definition preceding (3), and (3)]{Fin16}.
For the crystalline coefficients on Fermat curves see
\cite[Theorem~1(i)]{Kas15} and \cite[\S8.2, (8.1)]{Bak26}.
Kashio and Yoshida \cite[\S5, Remark~1, pp.~198--199]{KY09}
apply Ogus's Proposition~2.4 \cite{Ogu90} to obtain a logarithmic congruence
involving a beta factor. In their notation, with $(n,r,s,t)=(7,1,1,5)$ and
$a=1$, the factor is $\Gp(1/7)^2/\Gp(2/7)$.
The Gross--Koblitz formula gives algebraic products over Frobenius
orbits \cite[pp.~569--571, for odd $p$]{GK79},
\cite[Theorem~4, including $p=2$]{Rob01}.
Colmez computes transcendence degrees over $\Qpbar$ for CM periods in
Fontaine's period
field \cite[Theorem~0.6 and the following remark, pp.~634--635]{Col93}.
In Theorem~\ref{thm:main} the period algebra is generated by coordinates of
algebraic special-fibre classes in algebraic de Rham bases.
Kahn and Otsubo \cite[Abstract and Theorem~4.44]{KO26} study
Hecke characters and periods for certain invertible motives
of abelian type for absolute Hodge cycles with number field
coefficients; their Theorem~4.44 is stated for coefficient fields that
are CM and abelian over $\Q$ \cite[\S4.6]{KO26}. Their de Rham period
is taken modulo scalars.
For $N\ge3$, $p\nmid N$ and $p^a\equiv-1\pmod N$ for some $a>0$,
\cite[Theorem~2]{Bak26} gives transcendence degree $\varphi(N)/2$
for the field generated by $\Gp(j/N)$, $1\le j<N$, over $\Qbar$.
In Theorem~\ref{thm:gamma} the order of $p$ modulo $7$ is three.
Chang, Wei and Yu \cite[\S1]{CWY24} describe the relations among
special $v$-adic arithmetic gamma values in positive characteristic
using functional equations and Thakur's Gross--Koblitz relations.
Matsuzuki \cite[\S3.3, Definitions~3.13 and~3.14, p.~23]{Mat26} defines
$v$-adic periods for a class of Anderson motives in the manner of
Andr\'e and of Ancona and Fr\u{a}\c{t}il\u{a}, and proves algebraic
independence results for certain special values of $v$-adic Carlitz
multiple polylogarithms \cite[Theorem~1.1, p.~6, and Corollaries~6.2--6.3,
pp.~45--47]{Mat26}.

\emph{Hodge classes on CM abelian varieties.}  OpenAI \cite[Theorem~1.1]{OAI26c} proved
that every rational Hodge class on a CM abelian variety is algebraic.  We use
this theorem, in the form stated in Section~\ref{sec:inputs}, to identify
the generic Tannakian group of $\cC_K$.

\emph{Multiplicity estimates and $p$-adic transcendence.}  The estimate of
Section~\ref{sec:zero} belongs to the line of zero estimates on commutative
algebraic groups of Philippon \cite[\S4.1]{Phi86}. We give a separate
argument for the extension $\cU(A)$ of an abelian variety by a vector group and for jets along
a plane that varies in an algebraic family. For background on
$p$-adic transcendence and one-parameter subgroups see
\cite{Mah35,Ada66,Ber77}. For the $p$-adic analytic subgroup theorem
see \cite[Theorem~2.2]{FP15}. For $z_i\in\Cp$ with
$v_p(z_i)>1/(p-1)$, OpenAI \cite[Theorem~A]{OAI26a} gives
$\trdeg_{\Q}\Q(z_i,\exp_p z_i:i)\ge\dim_\Q\spn_\Q\{z_i\}$.
For nonzero algebraic numbers whose Iwasawa logarithms are linearly
independent over $\Q$, those logarithms are algebraically independent
over $\Qbar$ \cite[Theorem~1.1]{OAI26b}. The interpolation theorem
of \cite[\S4]{Bak26} works on a curve over a number field. Here we work
on a single group using the formal structure at the place above $p$.

\section{Conventions}
\label{sec:conv}

\subsection{Fields and heights}
We write $k=\Qbar$ and $\Om=\Qpbar$.  Besides $\Qbar\subset\Qpbar\subset\Cp$ we
fix an embedding $\Qbar\subset\C$; it is used only to speak of Betti
cohomology and Hodge types.  We write $|\cdot|_p$ for the absolute value on
$\Cp$ with $|p|_p=p^{-1}$.  For a number field $E\subset\Qbar$ and a place $v$ of
$E$ let $d_v$ be the local degree $[E_v:\Q_w]$, where $w$ is the place of
$\Q$ below $v$, and let $|\cdot|_v$ extend the usual absolute value of
$\Q_w$.  The absolute logarithmic height of $x=(x_0:\dots:x_n)\in\mathbb
P^n(E)$ is $h(x)=[E:\Q]^{-1}\sum_vd_v\log\max_i|x_i|_v$; it does not depend
on $E$.  For a tuple or matrix $y$ of algebraic numbers we write
$h^+(y)=h(1:y)$.  For $x\in E^\times$ the product formula
$\sum_vd_v\log|x|_v=0$ gives, at the place $v_0$ induced by $|\cdot|_p$,
\begin{equation}\label{eq:liouville}
  -\log|x|_p\le\frac{[E:\Q]}{d_{v_0}}\,h(1:x)\le[E:\Q]\,h(1:x).
\end{equation}

\subsection{Galois conventions}
For a Galois extension $K/\Q$ inside $\Qbar$ we identify the embeddings
$K\to\Qbar$ with $G=\Gal(K/\Q)$; for $g,\tau\in G$ the product $g\tau$ is the
composite $g\circ\tau$.  If $K$ is a CM field, complex conjugation induces
the same element $c\in G$ for every embedding $K\to\C$, and $c$ is central.
If $K$ is unramified at $p$, an automorphism $\sigma$ of $\Qpbar$ that induces
the arithmetic Frobenius on the maximal unramified extension of $\Q_p$ maps
$K$ into itself and restricts to the Frobenius $s$ of the prime of $K$ below
the maximal ideal of the valuation ring of $\Qpbar$; two embeddings $g,g'$
induce the same prime of $K$ if and only if $g'\in\langle s\rangle g$.  We
write $x\doteqa y$ for $x,y\in\Qpbar^\times$ if $x/y\in\Qbar^\times$ and $[x]$
for the class of $x$ in $\cP=\Qpbar^\times/\Qbar^\times$, written additively.
The group $\cP$ is torsion-free, since $x^n\in\Qbar^\times$ implies
$x\in\Qbar$, and divisible, since $\Qpbar$ is algebraically closed; so it is a
$\Q$-vector space, on which $\sigma$ acts $\Q$-linearly.

\subsection{De Rham and crystalline cohomology}
\label{subsec:cris}
Let $A$ be an abelian variety over a number field $E\subset\Qbar$ with good
reduction at the place $v$ induced by $\Qbar\subset\Qpbar$.  Let $\bar A$ be the
reduction, $k_v$ the residue field, $W(k_v)$ its ring of Witt vectors and
$K_0=W(k_v)[1/p]\subset
E_v\subset\Qpbar$.  Let $\Hcris(\bar A)$ be the first crystalline cohomology of
$\bar A$ over $W(k_v)$ tensored with $\Q$, with its bijective Frobenius $\phi$,
semilinear for the Frobenius of $K_0$.
For the good-reduction comparison and crystalline Frobenius see
\cite[pp.~324, 337]{Tsu02}. We use the Berthelot--Ogus map,
its characterization and its compatibilities as in
\cite[Proposition~11.5 and proof of Corollary~11.6,
pp.~61--62]{IIK21}.
\begin{enumerate}[label=(F\arabic*)]
\item\label{F:BO} (Berthelot--Ogus) There is a canonical isomorphism
  $\Hcris(\bar A)\otimes_{K_0}E_v\cong H^1_{\mathrm{dR}}(A/E)\otimes_E E_v$,
  compatible with pull-back by homomorphisms of abelian varieties over $E$ (on
  the left through their reductions), with cup products and polarizations, and
  with finite extension of $E$.
\item\label{F:func} Pull-back by homomorphisms of abelian varieties over finite
  fields commutes with $\phi$; the pairing $\langle\ ,\ \rangle_\lambda$ on
  $\Hcris(\bar A)$ defined by a polarization $\lambda$ satisfies
  $\langle\phi x,\phi y\rangle_\lambda=p\,\phi_0(\langle x,y\rangle_\lambda)$,
  where $\phi_0$ is the Frobenius of $K_0$, and $\langle
  u^*x,y\rangle_{\lambda}=\langle x,(u^\dagger)^*y\rangle_{\lambda'}$ for a
  homomorphism $u$ to an abelian variety with polarization $\lambda'$, where
  $u^\dagger=\lambda^{-1}u^\vee\lambda'$.
\end{enumerate}

For compatibility with finite extension in \ref{F:BO}, use the
characterization by specialization in the proof of
\cite[Proposition~11.5, p.~61]{IIK21}.  After fixing a common completed
algebraic closure, the two comparison lifts extend by scalars and
satisfy the same specialization and equivariance conditions over the
larger field, so uniqueness identifies them with the new lifts.

For \ref{F:func}, write $\beta_A$ for the perfect pairing of
$\Hcris(\bar A)$ with $\Hcris(\bar A^\vee)$ into $K_0(-1)$
inverse to the Poincar\'e Chern tensor.  We use
$\langle x,y\rangle_\lambda=\beta_A(x,(\lambda^*)^{-1}y)$.
For $u\colon\bar A\to\bar B$, naturality of the Poincar\'e bundle
gives $\beta_A(u^*x,z)=\beta_B(x,(u^\vee)^*z)$.
Substitution gives the stated adjoint since
$(u^\dagger)^*=(\lambda')^*(u^\vee)^*(\lambda^*)^{-1}$.
Absolute Frobenius is natural and pulls a line bundle back to its
$p$-th tensor power.  Thus it multiplies the Poincar\'e Chern tensor
by $p$, giving the multiplier $p$ with scalar action $\phi_0$ on the
pairing.  Compatibility of \ref{F:BO} with the polarization follows
from compatibility with pullbacks, products and first Chern classes.

We write $\mathbf H(A)=H^1_{\mathrm{dR}}(A/E)\otimes_E\Qpbar\cong\Hcris(\bar
A)\otimes_{K_0}\Qpbar$, call the elements of $H^1_{\mathrm{dR}}(A/E)\otimes_E
\Qbar$ \emph{algebraic}, and put $\Fs=\phi\otimes\sigma$, a bijective
$\sigma$-semilinear map of $\mathbf H(A)$.  It commutes with pull-back by
every homomorphism of special fibres, and does not change when $E$ is
enlarged.

Let $\mathcal A$ be the abelian scheme over $\cO_{E_v}$ with generic fibre
$A\otimes_EE_v$. Transport of structure along $\sigma$ gives, for the conjugate
variety $A^\sigma=A\otimes_{E,\sigma}\sigma(E)$ over $\sigma(E)$, a
$\sigma$-semilinear bijection $\sigma^*\colon\mathbf H(A)\to\mathbf H(A^\sigma)$
that maps the algebraic vectors onto the algebraic vectors, commutes with
pull-back by homomorphisms both of abelian varieties over number fields and of
special fibres ($\sigma^*u^*=(u^\sigma)^*\sigma^*$, where $u^\sigma$ is the
transported homomorphism), preserves the Hodge filtration, and satisfies
\begin{equation}\label{eq:transport}
  \Fs\circ\sigma^*=\sigma^*\circ\Fs .
\end{equation}
The same holds for $\sigma^a$, $a\ge1$, in place of $\sigma$.

\begin{proof}
Since $\sigma$ induces the arithmetic Frobenius on the maximal
unramified extension of $\Q_p$, it fixes $\Q_p$; as $\Qpbar/\Q_p$ is algebraic,
$\sigma$ preserves $|\cdot|_p$ by uniqueness of the extension of absolute
values. So $\sigma$ preserves $\cO_{\Qpbar}$ and its maximal ideal, maps
$\Qbar$ onto $\Qbar$, induces $x\mapsto x^p$ on the residue field, and is the
Witt vector Frobenius $\phi_0$ on $W(k_v)$. Hence $\sigma$ maps $E_v$, the closure of
$E$, onto the completion $\sigma(E)_{v^\sigma}$ of $\sigma(E)$ at the place
$v^\sigma$ induced by $\Qbar\subset\Qpbar$, and $\cO=\cO_{E_v}$ onto
$\cO^\sigma=\cO_{\sigma(E)_{v^\sigma}}$; the residue field of $v^\sigma$ is
again $k_v$, reached by $x\mapsto x^p$. Put
$\mathcal A^\sigma=\mathcal A\otimes_{\cO,\sigma}\cO^\sigma$. Its generic fibre
is $A^\sigma\otimes_{\sigma(E)}\sigma(E)_{v^\sigma}$, so $A^\sigma$ has good
reduction at $v^\sigma$, with reduction $\bar A^\sigma=\bar A\otimes_{k_v,x\mapsto
x^p}k_v$. The projection $\mathrm{pr}\colon\mathcal A^\sigma\to\mathcal A$ is
an isomorphism of schemes over the isomorphism
$\operatorname{Spec}\cO^\sigma\to\operatorname{Spec}\cO$ induced by $\sigma$. It
restricts to isomorphisms $\mathrm{pr}_\eta\colon A^\sigma\to A$ over
$\operatorname{Spec}\sigma(E)\to\operatorname{Spec}E$ and
$\overline{\mathrm{pr}}\colon\bar A^\sigma\to\bar A$ over the Frobenius of
$k_v$. A homomorphism $u$ over $E$, or of special fibres (defined over a finite
extension of $k_v$; we enlarge $E$ by an unramified extension so that it is
defined over $k_v$), has a unique transport
$u^\sigma$ with $\mathrm{pr}\circ u^\sigma=u\circ\mathrm{pr}$, its base change
along $\sigma$; transport commutes with composition and with reduction.

\emph{De Rham.} As $\mathrm{pr}_\eta$ is an isomorphism of schemes over
$\operatorname{Spec}\sigma$, the pull-back $\mathrm{pr}_\eta^*\colon
H^1_{\mathrm{dR}}(A/E)\to H^1_{\mathrm{dR}}(A^\sigma/\sigma(E))$ is a
$\sigma$-semilinear bijection, with inverse $(\mathrm{pr}_\eta^{-1})^*$. It
carries $\Fil^1$ onto $\Fil^1$, since
$\mathrm{pr}_\eta^*\Omega^1_{A/E}=\Omega^1_{A^\sigma/\sigma(E)}$, and
$(u^\sigma)^*\mathrm{pr}_\eta^*=\mathrm{pr}_\eta^*u^*$. Put
$\sigma^*(x\otimes\lambda)=\mathrm{pr}_\eta^*x\otimes\sigma(\lambda)$ on
$\mathbf H(A)$. As $\sigma(\Qbar)=\Qbar$, this maps
$H^1_{\mathrm{dR}}(A/E)\otimes_E\Qbar$ onto
$H^1_{\mathrm{dR}}(A^\sigma/\sigma(E))\otimes_{\sigma(E)}\Qbar$.

\emph{Crystalline.} The isomorphism $\overline{\mathrm{pr}}$ lies over the
PD-automorphism $\phi_0$ of $W(k_v)$. Functoriality of crystalline cohomology for
this square gives a $\phi_0$-semilinear bijection
$\overline{\mathrm{pr}}^*\colon\Hcris(\bar A)\to\Hcris(\bar A^\sigma)$, with
inverse $(\overline{\mathrm{pr}}^{-1})^*$, and
$(\bar u^\sigma)^*\overline{\mathrm{pr}}^*=\overline{\mathrm{pr}}^*\bar u^*$.
The Frobenius $\phi$ is pull-back by the absolute Frobenius over $\phi_0$.
Absolute Frobenius commutes with every morphism of $\mathbb F_p$-schemes, and
$\phi_0$ with itself, so $\overline{\mathrm{pr}}^*\phi=\phi\,
\overline{\mathrm{pr}}^*$.

\emph{Comparison.} We show that \ref{F:BO} for $A$ and for $A^\sigma$
intertwines $\overline{\mathrm{pr}}^*\otimes\sigma$ with
$\mathrm{pr}_\eta^*\otimes\sigma$. Use the description of the
Berthelot--Ogus isomorphism in \cite[proof of Proposition~11.5,
pp.~61--62]{IIK21}.
Fix a uniformizer $\varpi$ of $E_v$ and let $S$ be the
$p$-adic completion of the divided power envelope of $W(k_v)[T]\to\cO$,
$T\mapsto\varpi$, with Frobenius $\phi_0$ on $W(k_v)$ and $T\mapsto T^p$. There is a
unique Frobenius-equivariant section $s_A$ of the specialization
$\Hcris(\mathcal A_{\cO/p}/S)[1/p]\to\Hcris(\bar A)$ along $T\mapsto0$, and
the isomorphism of \ref{F:BO} is $s_A\otimes E_v$ followed by base change along
$T\mapsto\varpi$. Form $S^\sigma$ in the same way from $\cO^\sigma$ and
$\sigma(\varpi)$. The map $W(k_v)[T]\to W(k_v)[T]$ that is $\phi_0$ on coefficients and
fixes $T$ is compatible with $\sigma\colon\cO\to\cO^\sigma$. So it induces a
ring isomorphism $\sigma_S\colon S\to S^\sigma$ commuting with the Frobenii,
with the two specializations to $W(k_v)$ (through $\phi_0$) and with the two maps
to $\cO$, $\cO^\sigma$ (through $\sigma$). By functoriality for
$\mathrm{pr}$ over $\sigma_S$, crystalline cohomology over $S$ and $S^\sigma$
is related by a $\sigma_S$-semilinear bijection compatible with Frobenius and
with both specializations. The transport
$\mathrm{pr}^*\circ s_A\circ(\overline{\mathrm{pr}}^*)^{-1}$ of $s_A$
along these maps is $K_0$-linear, since $\sigma_S$ is $\phi_0$ on $W(k_v)$ and
$\overline{\mathrm{pr}}^*$ is $\phi_0$-semilinear, and it is a
Frobenius-equivariant section for $A^\sigma$. The description above holds
for every uniformizer, so it applies to $S^\sigma$ and $\sigma(\varpi)$, and
uniqueness identifies the transport with $s_{A^\sigma}$. Finally, the
identification of $\Hcris(\mathcal A_{\cO/p}/S)[1/p]\otimes_SE_v$ with
$H^1_{\mathrm{dR}}(A/E)\otimes_EE_v$ by base change along $T\mapsto\varpi$
is functorial for $\mathrm{pr}$ over $\sigma_S$ and
$\sigma\colon\cO\to\cO^\sigma$, so base change along
$T\mapsto\sigma(\varpi)$ gives the claim.

\emph{Conclusion.} By the comparison, $\sigma^*$ is
$\overline{\mathrm{pr}}^*\otimes\sigma$ on $\Hcris(\bar A)\otimes_{K_0}\Qpbar$.
This is well defined since $\sigma|_{K_0}=\phi_0$. So $\sigma^*$ commutes with
pull-back by homomorphisms of special fibres. The other listed properties were
shown on the de Rham side. For $y\in\Hcris(\bar A)$ and $\lambda\in\Qpbar$,
\[
  \sigma^*\Fs(y\otimes\lambda)
  =\overline{\mathrm{pr}}^*\phi y\otimes\sigma^2\lambda
  =\phi\,\overline{\mathrm{pr}}^*y\otimes\sigma^2\lambda
  =\Fs\sigma^*(y\otimes\lambda),
\]
which is \eqref{eq:transport}. Enlarging $E$ base changes $\mathrm{pr}$, and
\ref{F:BO} is compatible with finite extension, so $\sigma^*$ does not depend
on $E$. For $\sigma^a$ the same argument applies word for word, with
$x\mapsto x^{p^a}$ on $k_v$ and $\phi_0^a$ on $W(k_v)$. In the last display
$\sigma^2$ becomes $\sigma^{a+1}$, since $\sigma^a$ commutes with $\sigma$.
\end{proof}

We write $\Hone(A)=H^1_{\mathrm{dR}}(A/E)^\vee$ for the dual; it is the Lie
algebra of the universal vector extension $\cU(A)$ of $A$, an
extension $0\to V_A\to\cU(A)\to A\to0$ by a vector group of rank
$\dim A$. Indeed evaluation at the identity identifies the invariant
one-forms on the extension with the dual Lie algebra, and their
classes identify with $H^1_{\mathrm{dR}}(A/E)$
\cite[\S2.2, (2.1), Propositions~2.4 and~2.7, Remark~2.8]{FM22}.
The pullbacks of invariant differentials on $A$ kill $\Lie(V_A)$,
so dimension gives $\Lie(V_A)=(\Fil^1H^1_{\mathrm{dR}}(A/E))^\perp$. For a
homomorphism $u\colon\bar B\to\bar A$ of special fibres write
$u_{\mathrm{cris}}\colon\Hone(B)\otimes\Qpbar\to\Hone(A)\otimes\Qpbar$ for the
transpose of the map induced by $u$ on crystalline cohomology, identified with
de Rham cohomology through \ref{F:BO}.

\subsection{The framework of Ancona and Fr\u{a}\c{t}il\u{a}}
\label{subsec:AF}
We use the conventions of \cite[\S2]{AF25}: homological motives over
$\Qbar$ and over $\Fpbar$ with coefficients in $\Q$ or $\Qbar$, satisfying
the sign K\"unneth conjecture, with homological and numerical equivalence equal
in characteristic $0$ and $p$ (so that the categories are Tannakian), and
the specialization functor $\mathrm{sp}$ on motives with good reduction.
In characteristic $p$ the cohomology is crystalline \cite[\S2, (3)]{AF25}.
The equality of homological and numerical equivalence is a standing
hypothesis of \cite{AF25}: ``we will work only with motives satisfying the
standard conjecture hom=num both in characteristic $0$ and $p$''
\cite[\S2, (6), p.~9]{AF25}.  In characteristic $0$ the equality holds for
all abelian varieties, by a theorem of Lieberman; see
\cite[\S2a, p.~10]{Mil22}.  In characteristic $p$ it holds for all abelian
varieties over $\Fpbar$ and for every Weil cohomology.  This follows from a
theorem of Kahn \cite{Kah03} and from the Tate conjecture for abelian
varieties over finite fields
\cite[Corollary~8.3 of the version of October~6]{OAI26c} (for the deduction
of the Tate conjecture from the Hodge conjecture for CM abelian varieties see
also Milne \cite[Introduction]{Mil22}); we state it and give the proof.

Let $X$ be a smooth projective variety of dimension $d$ over a field.  A
cycle $z$ of codimension $r$ on $X$ with rational coefficients is
\emph{numerically equivalent to zero} if $\deg(z\cdot w)=0$ for every cycle
$w$ of codimension $d-r$ on $X$.  We write $N^r(X)$ for the $\Q$-vector space
of cycles of codimension $r$ with rational coefficients modulo numerical
equivalence, and $CH^r(X)$ for the Chow group.  A Weil cohomology over an
algebraically closed field is understood in the sense of Kleiman, as in
\cite[Tag 0FGS]{Stacks}: its cycle class map $\gamma$ is defined on the
Chow groups, it is multiplicative, it commutes with push-forward, and the
trace of the class of a point is $1$
\cite[Tag 0FGS, (D2) and axiom~(C)]{Stacks}.  Applying the last two
properties to the morphism $X\to\operatorname{Spec}$ of the base field gives
$\int_X\gamma(x)=\deg x$ for a zero-cycle $x$ \cite[Tag 0FGW]{Stacks}, and
therefore
\begin{equation*}\label{eq:trint}\tag{$\ast$}
  \int_X\gamma(z)\cup\gamma(w)=\int_X\gamma(z\cdot w)=\deg(z\cdot w)
\end{equation*}
for cycles $z$ and $w$ of complementary codimensions.  The crystalline
cohomology of \cite[\S2, (2)]{AF25} is used there as such a
theory.  Of it, the proof of Theorem~\ref{thm:H}\textup{(b)} below uses only
two properties: the class of a cycle that is rationally equivalent to zero
on a model over a finite field is zero, and \eqref{eq:trint}.  Both hold
over every finite field of definition, for crystalline cohomology with the
cycle classes and the trace of
\cite[Theorem~15.1 and Corollary~15.2(a),(c)]{Bak26p}, and they are
compatible with the base change to a finite extension
\cite[Theorem~15.1(i),(iv)]{Bak26p}; so they hold for the limit, the
intersection numbers over $\Fpbar$ being those over any finite field of
definition (see the proof of Theorem~\ref{thm:H}\textup{(a)}).  (The general
theory of crystalline cycle classes is due to Gillet and Messing
\cite{GM87}.)

\begin{theorem}\label{thm:H}
Let $\bar B$ be an abelian variety over $\Fpbar$ and let $r\ge0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A cycle of codimension $r$ on $\bar B$ with rational coefficients is
  numerically equivalent to zero if and only if its class in
  $CH^r(\bar B)\otimes\Q$ is zero.
\item Let $H^*$ be a Weil cohomology over $\Fpbar$, with coefficient field
  $F$ and cycle class map $\gamma$.  A cycle $z$ of codimension $r$ on
  $\bar B$ with rational coefficients is numerically equivalent to zero if
  and only if $\gamma(z)=0$, and the $F$-linear map
  $N^r(\bar B)\otimes_{\Q}F\to H^{2r}(\bar B)$ induced by $\gamma$ is
  injective.
\end{enumerate}
In particular, homological equivalence for crystalline cohomology and
numerical equivalence coincide on the algebraic cycles with rational
coefficients on every finite product of reductions of $K$-split CM abelian
varieties \textup{(}Definition~\textup{\ref{def:CK}}\textup{)}.
\end{theorem}

\begin{proof}
(a) If the class of $z$ in $CH^r(\bar B)\otimes\Q$ is zero, then $z$ is
numerically equivalent to zero, because the intersection product and the
degree are defined on Chow groups.

Conversely, let $z$ be numerically equivalent to zero.  The variety $\bar B$,
its group law and the finitely many integral subvarieties that occur in $z$
are defined by finitely many polynomials, so there are a finite subfield $k$
of $\Fpbar$, an abelian variety $B_0$ over $k$ with
$B_0\otimes_k\Fpbar\cong\bar B$, and a cycle $z_0$ of codimension $r$ on $B_0$
with rational coefficients whose base change to $\Fpbar$ is $z$.  For every
cycle $w_0$ on $B_0$ of complementary codimension,
$\deg(z_0\cdot w_0)=\deg\bigl(z\cdot(w_0)_{\Fpbar}\bigr)=0$, because
intersection numbers do not change under extension of the base field.
Indeed, the base change of cycles commutes with proper push-forward and with
the Chern classes of locally free sheaves
\cite[Tags 0FVL and 0FVN]{Stacks}; and on a smooth projective variety $X$
every class with rational coefficients is $\mathrm{ch}(\xi)\cap[X]$ for some
$\xi\in K_0(\mathrm{Vect}(X))\otimes\Q$, its product with a class $\beta$
being $\mathrm{ch}(\xi)\cap\beta$ \cite[Tags 0FEY and 0FC2]{Stacks}.  So
$z_0$ is numerically equivalent to zero on $B_0$.

By \cite[Corollary~8.3]{OAI26c}, for every prime $\ell\ne p$ and every
$i\ge0$ the cycle class map
\[
  CH^i(B_0)\otimes_{\mathbb Z}\Q_\ell\longrightarrow
  H^{2i}_{\text{\'et}}\bigl(\bar B,\Q_\ell(i)\bigr)^{\Gal(\Fpbar/k)}
\]
is surjective; that is, $B_0$ satisfies the Tate conjecture.  The Chow motive
of $B_0$ is the motive of an abelian variety.  Hence $B_0$ belongs to the
class $B_{\mathrm{tate}}(k)$ of \cite[D\'efinition~1, p.~978]{Kah03}, and by
\cite[Th\'eor\`eme~1, p.~978]{Kah03} rational equivalence and numerical
equivalence, with rational coefficients, coincide on $B_0$.  So the class of
$z_0$ in $CH^r(B_0)\otimes\Q$ is zero.  Rational equivalence is preserved by
extension of the base field \cite[Tag 0FVJ]{Stacks}, so the class of $z$ in
$CH^r(\bar B)\otimes\Q$ is zero.

(b) Let $d=\dim\bar B$.  If $\gamma(z)=0$, then $\deg(z\cdot w)=0$ for every
cycle $w$ of codimension $d-r$, by \eqref{eq:trint}; so $z$ is numerically
equivalent to zero.  Conversely, if $z$ is numerically equivalent to zero,
then its class in $CH^r(\bar B)\otimes\Q$ is zero by (a), and $\gamma(z)=0$
because $\gamma$ is defined on the Chow group.
(For the crystalline cohomology of \cite[\S2, (2)]{AF25}: in the proof of
\textup{(a)} the class of $z_0$ is zero in $CH^r(B_0)\otimes\Q$, on the
model $B_0$ over a finite field.)

For the injectivity, let $z_1,\dots,z_n$ be cycles of codimension $r$ with
rational coefficients whose classes in $N^r(\bar B)$ are linearly
independent over $\Q$.  The $\Q$-linear map $w\mapsto(\deg(z_i\cdot w))_{i}$,
from the cycles of codimension $d-r$ with rational coefficients to $\Q^n$,
is surjective: otherwise there is a nonzero $c\in\Q^n$ with
$\sum_ic_i\deg(z_i\cdot w)=0$ for all $w$, and then $\sum_ic_iz_i$ is
numerically equivalent to zero, which contradicts the independence.  Choose
$w_1,\dots,w_n$ with $\deg(z_i\cdot w_j)=\delta_{ij}$.  If
$\sum_ia_i\gamma(z_i)=0$ with $a_i\in F$, then by \eqref{eq:trint}
\[
  a_j=\int_{\bar B}\Bigl(\sum_ia_i\gamma(z_i)\Bigr)\cup\gamma(w_j)=0
  \qquad\text{for every }j .
\]
So the classes $\gamma(z_1),\dots,\gamma(z_n)$ are linearly independent over
$F$.

The last assertion is the case of crystalline cohomology in (b): a finite
product of abelian varieties is an abelian variety.
\end{proof}

\begin{remark}\label{rem:H}
Versions~1 and~2 of this paper used the last assertion of
Theorem~\ref{thm:H} without proof, as part of the standing hypothesis of
\cite{AF25}.  That homological equivalence for every Weil cohomology equals
numerical equivalence on a variety of abelian type over a finite field which
satisfies the Tate conjecture was observed by Kahn
\cite[proof of Corollaire~2.1, p.~982]{Kah03};
Kahn also records that, by a theorem of Milne, the Hodge conjecture for
complex abelian varieties of CM type implies the Tate conjecture for abelian
varieties over finite fields, to which his theorem then applies
\cite[Exemples~1(c), p.~978]{Kah03};
for abelian fourfolds over
finite fields, for which Broe proves the Tate conjecture \cite{Bro26}, it
follows from \cite[Corollary~8.1(i)]{Bro26}, which states that rational and
numerical equivalence coincide.  For crystalline cohomology there is a second
proof, which does not use Kahn's theorem.  It compares the multiplicities of
the eigenvalue $q^r$ of Frobenius in $\ell$-adic and in crystalline
cohomology, following Tate: by
\cite[Theorem~1.2 and the paragraph following its proof, p.~4]{Mil19}, the
Tate conjecture
together with the equality of homological and numerical equivalence, for one
prime $\ell$, implies both for every prime, the prime $p$ and crystalline
cohomology included.  For abelian varieties over a finite field with $q$
elements the statement for crystalline cohomology is
\cite[Proposition~15.12(c)]{Bak26p}, where the argument is written out;
parts~(a) and~(b) of that proposition show that the crystalline classes of
the cycles of codimension $r$ span the kernel of $\pi^*-q^r$, where $\pi$ is
the Frobenius endomorphism, and that this kernel is the whole generalized
eigenspace.
\end{remark}

The objects of the category $\cC_K$ of Definition~\ref{def:CK} and their
specializations are cut out by algebraic correspondences in the motives of
products of $K$-split CM abelian varieties and of their reductions, with Tate
twists.  So by Theorem~\ref{thm:H} in characteristic $p$ and by the theorem
of Lieberman in characteristic $0$, they satisfy the condition of
\cite[\S2, (6)]{AF25} with coefficients in $\Q$; with coefficients in
$\Qbar$ it follows, in characteristic $p$ from the injectivity in
Theorem~\ref{thm:H}\textup{(b)}, and in characteristic $0$ by extension of
scalars in Betti cohomology; and, as
recalled there, the sign K\"unneth condition of \cite[\S2, (3)]{AF25}
follows.  The condition enters through three facts quoted below from
\cite{AF25}: the Tannakian groups of \cite[Theorem~4.4]{AF25} and the
description \eqref{eq:HM} that rests on them, the description of
$Z_p(\mathrm{sp}\,N)$ as a space of invariants, and the injectivity
\textup{(AF)} of Section~\ref{sec:CM}.
For an object $N$ of the category $\langle M\rangle$ generated by $M$ let
$Z_p(\mathrm{sp}\,N)=\Hom(\mathbf 1,\mathrm{sp}\,N)\otimes\Qbar$, where
$\mathbf 1$ is the unit object, be the
$\Qbar$-space of algebraic classes on the special fibre; its elements are
called \emph{special vectors} of $N$.  The cycle class map identifies
$Z_p(\mathrm{sp}\,N)$ with a subspace of the crystalline realization of
$\mathrm{sp}\,N$, hence, through \ref{F:BO}, of $R_{\mathrm{dR}}(N)\otimes\Qpbar$.
The \emph{$p$-adic periods} of $N$ are the coordinates of special vectors in
$\Qbar$-bases of $R_{\mathrm{dR}}(N)$ \cite[Definitions~5.1 and~5.3]{AF25}.
Choose a factorization of the crystalline realization through
$\Qbar$-vector spaces as in \cite[Theorem~4.4(2)]{AF25}.
By \cite[Theorem~4.4(1)--(3)]{AF25} this gives reductive groups
$G_{\mathrm{crys}}(M)\subset G_{\mathrm{dR}}(M)$ over $\Qbar$.
After extension of coefficients to $\Qbar$, the de Rham realization
identifies the category generated by $M$ with
$\mathrm{Rep}(G_{\mathrm{dR}}(M))$.  Under this identification,
$Z_p(\mathrm{sp}\,N)$ corresponds to
$R_{\mathrm{dR}}(N)^{G_{\mathrm{crys}}(M)}$
\cite[proof of Theorem~6.4, p.~21]{AF25}.
By \cite[Theorems~6.3 and~6.4]{AF25},
\begin{equation}\label{eq:HM}
  \cH_M=G_{\mathrm{dR}}(M)/G_{\mathrm{crys}}(M),\qquad
  \dim\cH_M=\dim G_{\mathrm{dR}}(M)-\dim G_{\mathrm{crys}}(M).
\end{equation}

\section{A multiplicity estimate on universal vector extensions}
\label{sec:zero}

\subsection{Setting and statement}
\label{subsec:zsetting}

Let $E\subset\Qbar$ be a number field, $v$ the place of $E$ induced by
$\Qbar\subset\Qpbar$, $E_v$ the completion, $\cO$ its ring of integers,
$\varpi$ a uniformizer and $e_v$ the ramification index of $E_v/\Q_p$.  Let $A$
be an abelian variety over $E$ with good reduction at $v$, of dimension $g$,
with abelian scheme $\mathcal A$ over $\cO$.  Let $\mathcal B$ be an abelian
scheme over $\cO$, of dimension $b$, with $0<b<g$, and
$u\colon\bar{\mathcal B}\to\bar A$ a homomorphism of special fibres with
finite kernel, defined over the residue field of $\cO$ (this is arranged by
an unramified extension of $E_v$).  We write $B$ for the generic fibre of
$\mathcal B$ and use the notation of Section~\ref{subsec:cris}:
$\Hone(A)$, $V_A$, $\cU(A)$, $u_{\mathrm{cris}}$.  Put
\[
  W_*=u_{\mathrm{cris}}\bigl(\Hone(B)\otimes_{E_v}\Qpbar\bigr)\subset
  \Hone(A)\otimes_E\Qpbar ,
\]
a subspace of dimension $2b$.  Let $\Lambda\subset\Lie V_B$ be a subspace
defined over $E_v$, of dimension $b-h$ with $1\le h\le b$, such that
$u_{\mathrm{cris}}(\Lambda\otimes\Qpbar)\subset\Lie V_A\otimes\Qpbar$; we
write $\Lambda_{\cO}$ for its saturated lattice in the Lie algebra of the
vector group $V_{\mathcal B}$ over $\cO$.
In this section the letter $c$ denotes the integer of
Lemma~\ref{lem:formal} and $c_0,c_1,\dots$ are positive constants; the
letters $s$ and $s_i$ denote sections of line bundles, except where they
are introduced locally with another meaning.  Complex conjugation and
the Frobenius element of Section~\ref{sec:conv} do not occur.

Let $w\ge1$ and let $W\subset W_*$ be a subspace of dimension $w$ over
$\Qpbar$.  The Grassmannian $\Gr_w(\Hone(A))$ of $w$-dimensional subspaces is a
variety over $\Qbar$, and $W$ is a $\Qpbar$-point of it.  Let $Z$ be the
Zariski closure of this point over $\Qbar$ and $t=\dim Z$. Thus $t$ is
the transcendence degree over $\Qbar$ of the field generated by the ratios
of all Pl\"ucker coordinates to any one nonzero coordinate, in a
$\Qbar$-basis of $\Hone(A)$. For a geometric point $z$
of $Z$ write $W_z$ for the corresponding subspace.  For an abelian variety
quotient $A_{\Qbar}\to Q$ of dimension $a$ write $\pi_Q\colon\Hone(A)\to\Hone(Q)$
for the induced map.

\begin{theorem}\label{thm:zero}
In this situation suppose that
\begin{equation}\label{eq:hyp1}
  \dim\pi_Q(W_z)\ \ge\ \frac{wa}{g}
  \qquad\text{for every abelian quotient }A_{\Qbar}\to Q\text{ of dimension }a\ge1
\end{equation}
holds at every geometric point $z$ of $Z$, or, if $t\le1$, at every geometric
point of a dense open subset of $Z$.  Then
\begin{equation}\label{eq:concl}
  t\,h\ \ge\ w\Bigl(1-\frac bg\Bigr).
\end{equation}
\end{theorem}

Theorem~\ref{thm:zero} uses no hypothesis on the ramification of $E_v$ over
$\Q_p$.  In the applications $W$ is spanned by algebraic vectors
(so $t=0$) or by lines in the eigenspaces of a CM action (Section~\ref{sec:E}).
In both, \eqref{eq:hyp1} is considered at every geometric point of $Z$; the
clause of the theorem for a dense open subset is proved below but is not used
in this paper.

\begin{remark}\label{rem:single}
Suppose $w=1$ and $W\subset W_*$ is spanned by a vector
$y\in\Hone(A)\otimes\Qbar$, so that $t=0$.  Then the right side of \eqref{eq:concl} is positive and the left side is
zero, so \eqref{eq:hyp1} fails at the single point of $Z$: since $\dim\pi_Q(W)$ is
$0$ or $1$ and $wa/g>0$, there is an abelian quotient $A_{\Qbar}\to Q$ of
dimension $a\ge1$ with $\pi_Q(y)=0$.  This is the form used in
Section~\ref{sec:gamma}.
\end{remark}

Assume \eqref{eq:hyp1} in the stated range and suppose
$th<w(1-b/g)$. Fix the geometric data, a number field of definition
for the global data and a finite local extension containing the
coordinates of the numerical point and the chosen local bases. This
is possible since $\Om=\Qpbar$. Base change the models to this last
valuation ring, again denoted by $\cO$, and use its uniformizer
$\varpi$, ramification index $e_v$ and valuation $\nu(\varpi)=1$
throughout the length calculation. Choose $a_0$ and $c$ first, then
$c_0$, $c_1$ and $0<c_2<1/4$, in that order. Let $m$ tend to infinity
through integers, $n=\lceil m^{3/4}\rceil$ and $q=m/n$. The constant
in \eqref{eq:bez} is uniform in the plane, the subgroup and $c_0$.
Subsequent estimates may depend on the fixed choices already made,
including $Z$, the numerical point, frames and charts, and are
uniform in $m$.

\subsection{The formal homomorphism}

Hats denote completion along the whole special fibre.  Choose an integer
$a_0>e_v/(p-1)$.  Then, for each of the smooth commutative group schemes
$\mathcal A$, $\mathcal B$, $\cU(\mathcal A)$ and $\cU(\mathcal B)$ over $\cO$,
the logarithm and the exponential of the formal group at the origin converge
integrally in coordinates divided by $\varpi^{a_0}$, on the ball of points
congruent to the origin modulo $\varpi^{a_0}$, and they are mutually inverse
isomorphisms between this ball and the corresponding ball of the Lie algebra.
This holds for every prime $p$, including $p=2$.  Indeed, let
$X=(X_1,\dots,X_N)$ be formal coordinates at the origin.  The invariant
differentials that restrict to $dX_1,\dots,dX_N$ at the origin have
coefficients in $\cO[[X]]$ and are closed, and the components of the logarithm
are their primitives vanishing at the origin.  So the coefficient in the
logarithm of a monomial of degree $k$ is a coefficient of an invariant
differential divided by one of the exponents of the monomial, and has valuation
at least $-e_v\lfloor\log_pk\rfloor$.  After the substitution
$X=\varpi^{a_0}Y$ and division by $\varpi^{a_0}$ it is multiplied by
$\varpi^{a_0(k-1)}$.  For $2\le k<p$ nothing is lost, and for $k\ge p$ we have
$a_0(k-1)>e_v(k-1)/(p-1)\ge e_v\log_pk$, because $(k-1)/\log k$ increases with
$k$.  Hence the scaled logarithm is a tuple of power series in $Y$ with
coefficients in $\cO$ tending to zero, congruent to the identity modulo
$\varpi$; its inverse, the scaled exponential, has the same properties.

\begin{lemma}\label{lem:formal}
There exist an integer $c\ge0$ and a homomorphism of formal groups over $\cO$
\[
  f\colon\widehat{\cU(\mathcal B)}\longrightarrow\widehat{\cU(\mathcal A)}
\]
whose differential at the origin is $p^cu_{\mathrm{cris}}$ on $\Hone(B)$.
Moreover $f$ maps $\widehat{\Lambda}$, the formal subgroup of $V_{\mathcal B}$
with Lie algebra $\Lambda_{\cO}$, into $\widehat{V_{\mathcal A}}$ by a linear map.
\end{lemma}

The existence of $f$ is closely related to the crystalline nature of the
universal extension, due to Mazur and Messing \cite{MM74}; see the
references to \cite{MM74} in
\cite[footnote~8, p.~12, and the proof of Theorem~2.2.2, p.~13]{Cai14}.
We do not use that theory: we give a direct argument, which also
identifies the differential.

\begin{proof}
\emph{Step 1: a lift of $p^cu$ modulo $\varpi^{a_0}$.}  A fixed multiple $p^cu$
lifts to a homomorphism $u_a\colon\mathcal B\otimes\cO/\varpi^{a_0}\to\mathcal
A\otimes\cO/\varpi^{a_0}$.  Indeed, at each square-zero step
$\cO/\varpi^{j+1}\to\cO/\varpi^j$, smoothness of $\mathcal A$ gives local lifts
of a homomorphism; the differences of two local lifts on overlaps are sections
of the tangent sheaf of $\mathcal A$ tensored with $\varpi^j/\varpi^{j+1}$,
which is killed by $p$, and so is the defect of additivity of a local lift on
the product.  Composing with $[p]$ at each step kills these differences, so
the composites glue to a homomorphism.  After the $a_0-1$ steps one has
$c\le2(a_0-1)$; $c$ is fixed before any jet order is chosen.

\emph{Step 2: the dilatation.}  Over $\widehat{\mathcal B}$ let $\mathcal T$
be the dilatation of the pairs $(x,y)$ with $x\in\widehat{\mathcal B}$ and
$y\in\widehat{\cU(\mathcal A)}$ whose image in $\widehat{\mathcal A}$ is
congruent to $u_a(x)$ modulo $\varpi^{a_0}$.  Locally its equations are the
differences divided by $\varpi^{a_0}$. By the choice of $a_0$,
the scaled logarithm and exponential converge integrally
also for $\cU(\mathcal A)$ on its deep ball. Split the surjection of
free Lie modules onto $\Lie\mathcal A$. For a deep base point take
its logarithm, apply this splitting and exponentiate. This is an
additive section over that ball by commutativity. Subtracting the
section leaves an arbitrary point of $\widehat{V_{\mathcal A}}$.
Thus the fibre at zero is the completed vector group of rank $2g$,
with $g$ scaled base coordinates and $g$ unrestricted vertical
coordinates. Smooth local lifts on affine opens give sections, so
$\mathcal T\to\widehat{\mathcal B}$ is a torsor under this vector
group, compatible with the group laws.

\emph{Step 3: algebraization and universality.}
Write $V$ for the free kernel module. The underlying vector
torsor is described by its translation cocycle, equivalently by
an extension of $\cO$ by the constant bundle with fibre $V$
(the torsor is the inverse image of $1$). On the proper base over
the complete valuation ring, formal functions identifies
$\varprojlim_n H^1(\mathcal B_n,\cO)\otimes V$ with
$H^1(\mathcal B,\cO)\otimes V$ \cite[Tag 087U]{Stacks}.
Formal GAGA on $\mathcal B$ and its products
\cite[Tag 088E]{Stacks} algebraizes the linearized extension
and the isomorphism from the sum of the pulled-back torsors
to the pullback by addition. Indeed affine translations are
linear maps on these extensions inducing the identity on kernel
and quotient. The identity section and the inverse algebraize
in the same way, with $-1$ on the kernel for inversion.
Faithfulness gives the group identities. Thus $\mathcal T$
is the completion of a vector extension $\mathcal T^{\mathrm{alg}}$.
By \cite[(2.2.1) and Theorem~2.2.2(1), p.~13]{Cai14} this is
a pushout of $\cU(\mathcal B)$ by a unique linear map of kernels.
The resulting homomorphism over $\mathcal B$ is unique since
$\Hom(\mathcal B,V)=0$ by properness and connected fibres.
After completion compose with the second projection $(x,y)\mapsto y$,
a homomorphism since $u_a$ is one. This gives $f$.

\emph{Step 4: the differential.}
Let $\Gamma$ be the graph of $p^cu$ in
$\bar{\mathcal B}\times\bar A$. On $\Gamma$ the first projection is
an isomorphism and the second is $p^cu$ composed with the first.
Compute rigid cohomology on its tube in the smooth product frame.
Functoriality for embedded pairs
\cite[\S5.1, Proposition~5.1(i)--(ii)]{Tam14} and the smooth
projective comparison \cite[Theorem~3.2.6 and Scholium~3.2.11]{CD09}
give, on the tube, $\pr_2^*=\pr_1^*(p^cu)^*_{\rm cris}$ in degree
one, with the base cohomologies identified by \ref{F:BO}.
Indeed, for a smooth projective scheme over $\cO$ the specialization
isomorphism of \cite[Theorem~3.2.6]{CD09}, composed with the comparison of
rigid and crystalline cohomology, is the comparison isomorphism of Berthelot
and Ogus \cite[Scholium~3.2.11, last paragraph]{CD09}; the base ring there is
any complete discrete valuation ring of mixed characteristic with perfect
residue field \cite[3.2.1]{CD09}, so no bound on $e_v$ enters.
Pass to ordinary analytic de Rham classes before pulling back by
$(\pi_{\mathcal B},\pi_{\mathcal A}f)$, which lands in this tube
by construction. Here $\pi$ denotes projection to the abelian scheme.

Pullback from the base to the analytic generic fibre of
$\widehat{\cU(\mathcal B)}$ is injective in degree one.  Use affine
formal opens trivializing the vector torsor, with affinoid generic
fibres and intersections.  If a pulled-back \v{C}ech--de Rham cocycle
is a coboundary, the local primitives have zero vertical derivatives.
Their convergent power series are therefore constant in the fibre
variables in characteristic zero, so they come from the base, and the
overlap equations descend.
For each universal extension, pullback in algebraic de Rham degree
one is an isomorphism, and the classes are represented uniquely by
invariant forms \cite[Propositions~2.4 and~2.7, Remark~2.8]{FM22}.
Restriction to the analytic domain respects these identities: an
invariant analytic one-form on the generic fibre of
$\widehat{\cU(\mathcal B)}$ is determined by its value at the identity,
by translation, so it is the restriction of an algebraic invariant form,
and its class is the pullback of the class of that form.
The pullback by $f$ of the invariant form attached to a class $\omega$ on
$A$ is invariant, hence is the
restriction of the algebraic invariant form with the same value at
the identity. By the injectivity just proved its class corresponds
to $(p^cu)^*_{\rm cris}\omega$. Dualizing gives $df=p^cu_{\rm cris}$.

An invariant analytic one-form on this generic fibre is moreover determined
by its class, as in the algebraic case.  Indeed, let $dg$ be invariant, with
$g$ analytic and $g(0)=0$.  For fixed $x$ the function
$y\mapsto g(x+y)-g(y)$ has zero differential, by invariance.  The generic
fibre is connected, since the special fibre of the smooth scheme
$\cU(\mathcal B)$ is connected; so this function is constant, and $g$ is
additive.  The generic fibre is covered by finitely many affinoids, so some
multiple $p^Ng$ is a formal function on $\widehat{\cU(\mathcal B)}$.  Its
restriction to the completed vector group is additive, hence in
characteristic zero a linear form $\lambda$.  Then $(x,a)\mapsto p^Ng(x)+a$
splits the completion of the pushout of $\cU(\mathcal B)$ along $\lambda$,
an extension of $\mathcal B$ by the additive group.  By formal functions, as
in Step~3, the class of this pushout in $H^1(\mathcal B,\cO)$ vanishes; a
section through the origin of the underlying torsor is a homomorphism, by
properness, so the pushout is a trivial extension and $\lambda=0$ by
universality \cite[(2.2.1) and Theorem~2.2.2(1), p.~13]{Cai14}.  Thus $g$ is
invariant under the completed vector group and descends to a formal function
on the proper connected $\widehat{\mathcal B}$, which is constant.  So $g=0$.

\emph{Step 5: linearity on $\widehat\Lambda$.}  The composite of $f|_{\widehat\Lambda}$
with the projection to $\widehat{\mathcal A}$ is a formal homomorphism with zero
differential, since $u_{\mathrm{cris}}\Lambda\subset\Lie V_A$.  It vanishes near
$0$ by the logarithm of $\mathcal A$, and on the whole ball by the identity
theorem on the identity component, or because its values are $p^N$-torsion on a
connected set.  So $f|_{\widehat\Lambda}$ takes values in $\widehat{V_{\mathcal
A}}$; being additive with values in a vector group in characteristic zero, it is
linear.  In particular $f$ is affine linear on each coset of $\widehat\Lambda$,
with constant image in $\widehat{\mathcal A}$.
\end{proof}

\subsection{Sections and the zero estimate}

Take a sufficiently high power $\mathscr L$ of a symmetric ample line
bundle on $A$ so its embedding is projectively normal and all positive
powers twisted by elements of $\mathrm{Pic}^0(A)$ are generated with
vanishing higher cohomology. Fix an extension to $\mathcal A$
(by divisor closure on the regular model). At the origin use a fixed
base frame and its tensor powers for all jets. One can take the frame
algebraic and a unit at the special origin. Indeed a sufficiently
ample bundle on the model has a section generating there, and this
condition is open in the lattice of integral sections, so approximation
in a number-field basis suffices. Equivalently one may use a fixed
algebraic generic frame and absorb the analytic change of frame and
its inverse at order $j$ at a cost $O(\delta+j)$ in local valuation.
Compactify $\cU(A)\to A$ to the projective bundle $\overline{\cU(A)}$ of the
affine completion of the vector torsor, with class of the hyperplane at
infinity $\xi$; the translations by $\cU(A)$ extend to $\overline{\cU(A)}$,
since the universal class is translation invariant.  For integers $1\le\delta\le m$ put
\[
  \cH_{\delta,m}=H^0\bigl(\overline{\cU(A)},\ \mathscr L^\delta(m\xi)\bigr),
\]
the space of sections of base degree $\delta$ and fibre degree $m$.  The
pushforward of $\mathcal O(m\xi)$ to $A$ is filtered by the degree of fibre
polynomials, with graded pieces trivial bundles of total number
$\binom{m+g}{g}$, and the higher cohomology of ample line bundles on abelian
varieties vanishes.  Hence
\begin{equation}\label{eq:R}
  R=\dim\cH_{\delta,m}=\binom{m+g}{g}h^0(A,\mathscr L^\delta)\asymp\delta^gm^g .
\end{equation}

\begin{lemma}\label{lem:sections}
There is a basis of $\cH_{\delta,m}$ over $\Qbar$, defined over a fixed number
field and integral at $v$, whose Taylor coefficients at the origin through order
$O(m)$ with respect to the invariant derivations of $\cU(A)$ have simultaneous
logarithmic height $O(m\log(2m))$.
\end{lemma}

\begin{proof}
We write $\rho\colon\cU(A)\to A$ for the projection and $V=\Lie V_A$, and we
prove the bound for the Taylor coefficients of index
$\alpha\in\mathbb N^{2g}$ with $|\alpha|\le C_1m$, for any fixed $C_1>0$.

\emph{The operators.}  Let $Y_0,\dots,Y_{n_0}$ be the coordinates of the fixed
projectively normal embedding of $A$ by $\mathscr L$, chosen so that $Y_0$ is
the frame fixed at the origin.  Let $(U_i)$ be the cover of $A$ by the affine
open sets $Y_i\ne0$, with the frames $e_i=Y_i$ of $\mathscr L$ and the
transition functions $g_{ij}=Y_j/Y_i$, so that $e_j=g_{ij}e_i$.  Over the
affine $U_i$ the $V_A$-torsor $\rho$ is trivial.  Choose trivializations, with
fibre coordinates $v_i\colon\rho^{-1}(U_i)\to V$, and with $v_0$ vanishing at
the origin of $\cU(A)$; put
$c_{ij}=v_i-v_j\in\mathcal O(U_i\cap U_j)\otimes V$.  A function on
$\rho^{-1}(U_i)$ is a polynomial in $v_i$ with coefficients in
$\mathcal O(U_i)$.  Its degree does not depend on the trivialization; we call
it the fibre degree.  The map $\varphi\mapsto[\varphi(c_{ij})]$ from the dual
$V^\vee$ to $H^1(A,\mathcal O_A)$ is injective.  Indeed, if
$\varphi(c_{ij})=b_i-b_j$ with $b_i\in\mathcal O(U_i)$, the functions
$\varphi\circ v_i-\rho^*b_i$ glue to a global function on $\cU(A)$, which is
constant \cite[Theorem~2.1]{FM22}, and restriction to a fibre gives
$\varphi=0$.  Both spaces have dimension $g$, so the map is bijective.

Let $\bar D$ be an invariant derivation of $A$ and $D$ an invariant derivation
of $\cU(A)$ lifting it.  The cocycle $(\bar Dg_{ij}/g_{ij})$ represents the
image of $\bar D$ under the differential at the origin of the homomorphism
$a\mapsto t_a^*\mathscr L\otimes\mathscr L^{-1}$ from $A$ to its dual.  This
homomorphism is an isogeny, because $\mathscr L$ is ample; so in
characteristic zero its differential $\Lie A\to H^1(A,\mathcal O_A)$ is an
isomorphism.  By the preceding paragraph there are a unique
$\varphi_{\bar D}\in V^\vee$ and functions $b_i\in\mathcal O(U_i)$ with
\[
  \bar Dg_{ij}/g_{ij}=l_i-l_j,\qquad l_i=\varphi_{\bar D}\circ v_i+\rho^*b_i ,
\]
and $\bar D\mapsto\varphi_{\bar D}$ is an isomorphism from $\Lie A$ to
$V^\vee$.  The $l_i$ are unique up to a common additive constant.  For a
section $s$ of $\rho^*\mathscr L^\delta$ over an open subset of $\cU(A)$,
written $s=f_ie_i^\delta$ over $\rho^{-1}(U_i)$, put
\[
  \nabla_Ds=(Df_i-\delta\,l_if_i)\,e_i^\delta .
\]
This does not depend on $i$: since $f_i=g_{ij}^\delta f_j$ and
$Dg_{ij}=\bar Dg_{ij}$,
\[
  Df_i-\delta l_if_i=g_{ij}^\delta\bigl(Df_j+\delta(l_i-l_j)f_j-\delta l_if_j
  \bigr)=g_{ij}^\delta\bigl(Df_j-\delta l_jf_j\bigr).
\]
So $\nabla_D$ is the covariant derivative along $D$ of a connection on
$\rho^*\mathscr L^\delta$; these are the covariant operators.  An invariant
derivation of $\cU(A)$ commutes with the translations by $V_A$.  So in a
trivialization it is the sum of a derivation of the base and of a vertical
vector field with coefficients in $\mathcal O(U_i)$, and it does not raise the
fibre degree.  Multiplication by $l_i$ raises it by at most one.  Hence
$\nabla_D$ maps sections of fibre degree at most $k$ to sections of fibre
degree at most $k+1$, and on the graded pieces of the filtration by fibre
degree it is multiplication by $-\delta\,\varphi_{\bar D}$.

\emph{The basis.}  Fix invariant derivations $D_1,\dots,D_g$ of $\cU(A)$
lifting a basis $\bar D_1,\dots,\bar D_g$ of $\Lie A$, and put
$\varphi_a=\varphi_{\bar D_a}$; these form a basis of $V^\vee$.  Let
$\mathfrak Y_\delta$ be a set of monomials $Y^\beta$ of degree $\delta$ in the
$Y_k$ whose restrictions form a basis of $H^0(A,\mathscr L^\delta)$.  For
$Y^\beta\in\mathfrak Y_\delta$ and $j=(j_1,\dots,j_g)$ with
$|j|=j_1+\dots+j_g\le m$ put
\[
  s_{\beta,j}=\nabla_{D_1}^{j_1}\cdots\nabla_{D_g}^{j_g}\,\rho^*Y^\beta .
\]
It is a global section of $\rho^*\mathscr L^\delta$ of fibre degree at most
$|j|$, that is, an element of $\cH_{\delta,|j|}$.  Its class in the graded
piece $\operatorname{Sym}^{|j|}(V^\vee)\otimes H^0(A,\mathscr L^\delta)$ of the
filtration used for \eqref{eq:R} is
$(-\delta)^{|j|}\varphi_1^{j_1}\cdots\varphi_g^{j_g}\otimes Y^\beta$.  As
$\delta\ne0$ and the monomials of degree $i$ in the $\varphi_a$ form a basis
of $\operatorname{Sym}^i(V^\vee)$, the sections $s_{\beta,j}$ with $|j|\le m$
form a basis of $\cH_{\delta,m}$.

\emph{Heights.}  All the data above may be taken over a number field $E_1$.
The origin of $\cU(A)$ lies in $\rho^{-1}(U_0)$, and the ring
$\mathcal O(\rho^{-1}(U_0))$ is generated over $E_1$ by the functions
$y_k=Y_k/Y_0$, $1\le k\le n_0$, and by the coordinates
$v_{0,1},\dots,v_{0,g}$ of $v_0$.  Complete $D_1,\dots,D_g$ to a basis
$D_1,\dots,D_{2g}$ of the invariant derivations by the vertical derivations
$D_{g+a}=\partial/\partial v_{0,a}$.  Each $D_a$ maps every generator to an
element of $\mathcal O(U_0)$.  Choose polynomials in the $y_k$ representing
these elements, and polynomials $\tilde l_a$ in the $y_k$ and the $v_{0,k}$,
of degree one in the $v_{0,k}$, representing the function $l_0$ attached to
$\bar D_a$, for $1\le a\le g$.  Let $\mathfrak P$ be the polynomial ring over
$E_1$ in the letters $y_k$ and $v_{0,k}$, let $\tilde D_a$ be its derivation
with the chosen values on the letters, and put
$\tilde\nabla_a=\tilde D_a-\delta\,\tilde l_a$.  These operators lift $D_a$
and, in the frame $e_0^\delta$, $\nabla_{D_a}$.  So, with
\[
  F_{\beta,j}=\tilde\nabla_1^{\,j_1}\cdots\tilde\nabla_g^{\,j_g}\,y^\beta
  \in\mathfrak P,\qquad y^\beta=Y^\beta/Y_0^\delta,
\]
the Taylor coefficient of index $\alpha$ of $s_{\beta,j}$ at the origin, in
the frame $e_0^\delta$, is the value of
$\tilde D^\alpha F_{\beta,j}/\alpha!$ at the point with coordinates
$y_k(0)$ and $v_{0,k}=0$.  Let $d_0\ge1$ bound the degrees of all the chosen
polynomials.  For an archimedean place $v$ of $E_1$ write $\|P\|_v$ for the
sum of the absolute values of the coefficients of $P\in\mathfrak P$, and let
$\gamma_v\ge1$ bound $\|\cdot\|_v$ on the chosen polynomials.  A derivation
$\tilde D_a$ maps a monomial of degree $N$ to a sum of $N$ terms, each of norm
at most $\gamma_v$.  So, for $P$ of degree at most $N$, the polynomials
$\tilde D_aP$ and $\tilde\nabla_aP$ have degree at most $N+d_0$ and
\[
  \|\tilde D_aP\|_v\le\gamma_v\,N\,\|P\|_v,\qquad
  \|\tilde\nabla_aP\|_v\le\gamma_v(N+\delta)\|P\|_v .
\]
Start from $y^\beta$, of degree $\delta$ and norm $1$.  After $i$ operations
the degree is at most $\delta+id_0$, so the next operation multiplies the norm
by at most $\gamma_v(2\delta+id_0)$.  For $|j|\le m$ and $|\alpha|\le C_1m$
there are at most $(1+C_1)m$ operations, and $\delta\le m$; hence
\[
  \log\|\tilde D^\alpha F_{\beta,j}\|_v\le(1+C_1)\,m\,
  \log\bigl(\gamma_v(2+(1+C_1)d_0)\,m\bigr)=O(m\log(2m)).
\]
The value at the origin is bounded by this norm times
$\max_k(1,|y_k(0)|_v)^{\delta+(1+C_1)md_0}$, so its logarithm is also
$O(m\log(2m))$, and dividing by $\alpha!$ does not increase it.  For a finite
place $v$ let $|P|_v$ be the largest absolute value of the coefficients of
$P$, and $\gamma_v\ge1$ a bound for the chosen polynomials and for the
$|y_k(0)|_v$, with $\gamma_v=1$ for all but finitely many $v$.  Each operation
multiplies $|P|_v$ by at most $\gamma_v$, because rational integers have
absolute value at most one.  So the value of $\tilde D^\alpha F_{\beta,j}$ at
the origin has absolute value at most
$\gamma_v^{\,\delta+(1+C_1)m(1+d_0)}$.  Finally $\alpha!$ divides the integer
$\lfloor C_1m\rfloor!$, and by the product formula for that integer the
denominators $\alpha!$ contribute at most $\log(\lfloor C_1m\rfloor!)$ to the
height.  Summing over the places, the family of the Taylor coefficients of
index $|\alpha|\le C_1m$ of all the $s_{\beta,j}$ has logarithmic height
$O(m\log(2m))$.

\emph{Integrality at $v$.}  Cover the model $\mathcal A$ by finitely many
affine open sets over which the extension of $\mathscr L$ has a frame and the
torsor $\cU(\mathcal A)\to\mathcal A$ is trivial, with integral fibre
coordinates.  A section over $E_v$ is integral if and only if, over each of
these sets, it is the frame times a polynomial in the fibre coordinates with
integral coefficients.  A fixed multiple $p^{c_5}D_a$ is an integral invariant
derivation of $\cU(\mathcal A)$.  In each of the integral frames the function
$l$ attached to $\bar D_a$ is a polynomial of degree one in the fibre
coordinates, and its finitely many coefficients become integral after
multiplication by a fixed power $p^{c_6}$.  So $p^{c_5+c_6}\nabla_{D_a}$
preserves integral sections.  Also $p^{c_7\delta}Y^\beta$ is integral for a
fixed integer $c_7$.  Hence $p^{c_7\delta+(c_5+c_6)|j|}s_{\beta,j}$ is integral, and
we replace $s_{\beta,j}$ by this multiple.  These scalings by rational
integers change the heights by $O(\delta+m)=O(m)$.
\end{proof}

With $n=\lceil m^{3/4}\rceil$ and $q=m/n$ as above, put
$\lambda=2-w/g$, so that $0<\lambda<2$, and
\begin{equation}\label{eq:delta}
  \delta=\bigl\lfloor c_0\,m\,q^{-\lambda}\bigr\rfloor .
\end{equation}
Then $\delta\to\infty$ and $1\le\delta\le m$ for large $m$.

\begin{lemma}\label{lem:zeroest}
If $c_0>0$ is small enough, then for every geometric point $z$ of $Z$ at which
\eqref{eq:hyp1} holds, the functionals
\[
  s\longmapsto\bigl(\partial_{v_1}\cdots\partial_{v_i}\,\partial_{u_1}\cdots
  \partial_{u_j}\,s\bigr)(0),\qquad v_1,\dots,v_i\in W_z,\ i\le m,\quad
  u_1,\dots,u_j\ \text{arbitrary},\ j\le n,
\]
are jointly injective on $\cH_{\delta,m}$.  Here the $\partial$'s are the
invariant derivations of $\cU(A)$ and the box of jets is the product box: order
at most $m$ along $W_z$ and at most $n$ in arbitrary directions.
\end{lemma}

The product box matters. Testing the two orders separately would
guarantee by this count only $\asymp m^{u'}+n^{a+\ell}$ surviving
monomials, which need not suffice for \eqref{eq:bez} when both
blocks are nonempty.
The two sets of directions need not detect a mixed term. For example,
in a plane with first direction $x$, the monomial $x^m y$ passes
the pure $x$ test at the origin and the total order $n\le m$ test,
but fails the mixed test of orders $(m,1)$.

\begin{proof}
Suppose a nonzero section $\varsigma\in\cH_{\delta,m}$ is killed by all these
functionals.  Put $m_i=\lfloor im/(2g+1)\rfloor$ and $n_i=\lfloor
in/(2g+1)\rfloor$ for $0\le i\le2g+1$ and let $Z_i\subset\cU(A)$ be the closed
set of points at which $\varsigma$ vanishes to the product order $(m_i,n_i)$,
that is, at which all the functionals above, with at most $m_i$ derivatives along $W_z$
and at most $n_i$ in arbitrary directions, vanish (for $i=0$ this is the zero
locus of $\varsigma$).  Then
$Z_0\supseteq Z_1\supseteq\dots\supseteq Z_{2g+1}$, all contain the origin, and
$Z_0$ is a proper closed subset.  Their dimensions lie in $\{0,\dots,2g-1\}$, so
two consecutive loci $Z_i\supseteq Z_{i+1}$ have the same dimension.  A
component $Y$ of $Z_{i+1}$ of maximal dimension is then a component of $Z_i$.
Work over the algebraically closed field $F_z$ of the geometric point $z$. Write
$G_0=\cU(A)$, $X=\overline{\cU(A)}$, $\rho:X\to A$, and let
$J_i$ be the ideal on $G_0$ generated in a local frame by the
$(m_i,n_i)$ jets of $\varsigma$, including all lower jets.
The product rule and the inverse change of frame give the same
ideal in any frame. Thus $Z_i$ is its zero set. Put
\[
 J=\sum_{y\in Y}t_y^*J_i,\qquad
 V(J)=\{x\in G_0:x+Y\subset Z_i\}.
\]
Here $y$ runs over geometric closed points. Let $H=\Stab(Y)^0$.
If $H\subset H'\subset V(J)$ with $H'$ irreducible, the closure
of $H'+Y$ in $G_0$ is irreducible, lies in $Z_i$ and contains $Y$.
It equals $Y$, since $Y$ is a component of $Z_i$. Thus every
translate by a point of $H'$ equals $Y$ by dimension, whence
$H'=H$. In particular $H$ is a component of $V(J)$, proper since
$Y\ne G_0$, and $J$ is primary to the maximal ideal at $\eta_H$.

Write $B'=\rho(H)$, $L=H\cap V_A$, $a=\operatorname{codim}_A B'$,
$\ell=\operatorname{codim}_{V_A}L$ and $r=a+\ell$. The subgroup $L$
is a vector subspace in characteristic zero. Let $u'$ be the rank
of $W_z$ modulo $\Lie H$. Choose lifts in $W_z$ of a basis of this
image and complete them to a complementary space to $\Lie H$.
Translate its formal exponential by the variable point of $H$.
This identifies the completed local ring at $\eta_H$ with
$\kappa(\eta_H)[[x_1,\ldots,x_{u'},y_1,\ldots,y_{r-u'}]]$.
Indeed the map on residue fields is the identity and that on
conormal spaces is invertible, hence so is the map on associated
graded rings by regularity. The first block uses the chosen lifts.

Put $M=m_{i+1}-m_i$ and $N=n_{i+1}-n_i$. For any translated
generator, a coefficient of bidegree $(|\alpha|,|\beta|)$ with
$|\alpha|\le M$, $|\beta|\le N$ on this slice is zero. In fact
the additional derivatives in the first block are in $W_z$, the
others are ambient, and $H+y\subset Y\subset Z_{i+1}$ for each
translating point $y\in Y$. Invariant derivatives commute and any
frame terms involve only lower jets. Hence the completed ideal
is contained in $(x)^{M+1}+(y)^{N+1}$. The colength is at least
$\binom{M+u'}{u'}\binom{N+r-u'}{r-u'}$, with an empty block
contributing $1$. Since $M\ge\lfloor m/(2g+1)\rfloor$ and
$N\ge\lfloor n/(2g+1)\rfloor$, this is bounded below by a fixed
positive multiple of
\begin{equation}\label{eq:colength}
 m^{u'} n^{a+\ell-u'} .
\end{equation}

We next realize $J$ by global equations, with translation operators in the
manner of
\cite[\S4.1, Definitions~4.1--4.2, pp.~372--373]{Phi86}.
Fix $y\in Y$, and let $T$ be the spectrum of
\[
 R_T=F_z[U,V]/((U)^{m_i+1},(V)^{n_i+1}),
\]
where $U$ and $V$ are coordinates on $W_z$ and on $\Lie G_0$ respectively,
and $(U)$, $(V)$ are the ideals they generate.  Let
$\gamma_T=y+\exp(U+V)\in G_0(R_T)$, where $\exp$ is the formal exponential
of $G_0$, a polynomial on nilpotent arguments.  Translation by $\gamma_T$ is
an automorphism $\tau$ of $X\times T$ over $T$.  It preserves the divisor at
infinity, and it covers the translation of $A\times T$ by $\rho(\gamma_T)$,
whose first component we denote by $b\colon A\times T\to A$.  Hence
$\tau^*\varsigma$ is a section over $X\times T$ of
$\rho^*b^*\mathscr L^\delta(m\xi)$.  Let $x$ be a point of $G_0$, and write
$\varsigma=\varsigma_e\,e$ in a frame $e$ of $\mathscr L^\delta$ near $\rho(x+y)$.
The invariant derivations commute, so Taylor's formula gives, near $x$ and in
the frame $b^*e$,
\[
  \tau^*\varsigma=\Phi\cdot b^*e,\qquad
  \Phi=\sum_{|\alpha|\le m_i,\ |\beta|\le n_i}
  \frac{(\partial_U^\alpha\partial_V^\beta\varsigma_e)(x+y)}{\alpha!\,\beta!}\,
  U^\alpha V^\beta ,
\]
where $\partial_U^\alpha$ and $\partial_V^\beta$ are the products of the
invariant derivations along the coordinates $U$ of $W_z$ and $V$ of
$\Lie G_0$.  So the coefficients of $\Phi$ are the jets that generate
$t_y^*J_i$ near $x$, divided by factorials.

The bundle $\rho^*b^*\mathscr L^\delta(m\xi)$ depends on $y$.  To obtain
sections of a fixed bundle, take on $A\times T$
\[
 \mathcal M=\pr_A^*\mathscr L^{2\delta}\otimes b^*\mathscr L^{-\delta}.
\]
On $A\times A$ the cube identity \cite[Tag 0BFE]{Stacks}
applied to $(s,t,-t)$ and symmetry of $\mathscr L$ identify the
product of the translates by $t$ and $-t$ with the two factors of
degree $2\delta$. Restricting to $T$ identifies the multiplier
bundle $\mathcal M$ with the inverse translate, up to a free
rank-one factor over $T$; this identification is not used below.
The restriction $\mathcal M_0$ of $\mathcal M$ to the closed fibre $A$ is
$\mathscr L^{2\delta}\otimes t_{\rho(y)}^*\mathscr L^{-\delta}$, a
$\mathrm{Pic}^0$ twist of $\mathscr L^\delta$ by the theorem of
the square.  By the choice of $\mathscr L$ it is generated by its global
sections and $H^1(A,\mathcal M_0)=0$.  The ring $R_T$ is local and Artinian,
with residue field $F_z$.  Lift a basis of $H^0(A,\mathcal M_0)$ to sections
$\mu_1,\dots,\mu_{N'}$ of $\mathcal M$ over $A\times T$, through the quotients
of $R_T$ by the powers of its maximal ideal: each obstruction
is in a direct sum of copies of $H^1(A,\mathcal M_0)$, hence
zero.  By Nakayama's lemma the $\mu_k$ generate $\mathcal M$ at every point of
$A\times T$.  The products $\rho^*\mu_k\cdot\tau^*\varsigma$ are sections over
$X\times T$ of the pullback of $\rho^*\mathscr L^{2\delta}(m\xi)$, so they
belong to
\[
 H^0(X,\rho^*\mathscr L^{2\delta}(m\xi))\otimes R_T .
\]
Let $\mathfrak E_y\subset H^0(X,\rho^*\mathscr L^{2\delta}(m\xi))$ be the span
of their coefficients in the basis of $R_T$ formed by the monomials
$U^\alpha V^\beta$ with $|\alpha|\le m_i$ and $|\beta|\le n_i$.

The ideal generated by $\mathfrak E_y$ on $G_0$ is $t_y^*J_i$.  Indeed, near
$x$ write $\mu_k=M_k\,\varepsilon$, where $\varepsilon$ is the frame of
$\mathcal M$ given by a frame of $\mathscr L^{2\delta}$ near $\rho(x)$ and by
the inverse of $b^*e$, and $M_k$ has coefficients in the local ring of $A$ at
$\rho(x)$.  The coefficients of $M_k\Phi$ are combinations of the coefficients
of $\Phi$, so they lie in $t_y^*J_i$.  Conversely some $\mu_k$ generates
$\mathcal M$ at the point $(\rho(x),0)$.  The constant term of $M_k$ is then a
unit at $\rho(x)$ and its other terms are nilpotent, so $M_k$ is invertible,
and $\Phi=M_k^{-1}(M_k\Phi)$ expresses every coefficient of $\Phi$ as a
combination of the coefficients of $M_k\Phi$.

Let $\mathfrak E$ be the sum of the spaces $\mathfrak E_y$ for $y\in Y$.  It
is a subspace of the finite-dimensional space
$H^0(X,\rho^*\mathscr L^{2\delta}(m\xi))$.  A basis of $\mathfrak E$ is a
finite set of global equations, and the ideal it generates on $G_0$ is
$\sum_yt_y^*J_i=J$.

For integers $k\ge1$ and $m'\ge0$ the sheaf $\rho^*\mathscr L^{k}(m'\xi)$ is
generated by its global sections.  Indeed, the filtration of
$\rho_*\mathcal O(m'\xi)$ by the degree of fibre polynomials has graded pieces
that are sums of copies of $\mathcal O_A$; after tensoring with
$\mathscr L^k$ the sections of the graded pieces lift by $H^1$-vanishing and
generate successively, and the relative evaluation
$\rho^*\rho_*\mathcal O(m'\xi)\to\mathcal O(m'\xi)$ is surjective.  We use the
following consequence.  For a closed subscheme $Z'$ of $X$ of dimension $e$
and invertible sheaves $\mathscr N_1,\dots,\mathscr N_e$ on $X$ we write
$(\mathscr N_1\cdots\mathscr N_e\cdot Z')$ for the intersection number of
\cite[Tag 0BEL, Definition~33.45.3]{Stacks}.
\begin{enumerate}[label=\textup{(N)},leftmargin=*]
\item If $\mathscr N_1,\dots,\mathscr N_e$ are generated by their global
  sections, then $(\mathscr N_1\cdots\mathscr N_e\cdot Z')\ge0$.
\end{enumerate}
By \cite[Tag 0BES]{Stacks} it suffices to take $Z'$ integral.  If $e=0$ the
number is a length.  If $e\ge1$, a section of $\mathscr N_1$ that does not
vanish identically on $Z'$ has for zero scheme an effective Cartier divisor
$D'$ of $Z'$, and
$(\mathscr N_1\cdots\mathscr N_e\cdot Z')=(\mathscr N_2\cdots\mathscr N_e\cdot
D')$ by \cite[Tag 0BEU]{Stacks}; so the claim follows by induction on $e$.

Write $D_X=2\delta\rho^*c_1(\mathscr L)+m\xi$, the class of
$\mathscr N=\rho^*\mathscr L^{2\delta}(m\xi)$. The bundle defining
the projective completion is an extension of trivial bundles.
On any smooth projective curve mapping to $A$ its pullback and
dual are successive extensions of trivial lines. Every quotient
line has nonnegative degree, by taking the first filtration step
mapping nontrivially to it. Thus $\xi$ is nef, and so is $D_X$.
The projective bundle formula and the vanishing of the positive
Chern classes of this extension give $D_X^{2g}\ll\delta^g m^g$.
Over the generic point of $B'$ the closure $\bar H$ has geometric
fibre a linear $\mathbb P^{g-\ell}$, the closure of a coset of $L$.
Consequently
\[
 (\rho^*c_1(\mathscr L))^{g-a}\xi^{g-\ell}[\bar H]
   =\deg_{\mathscr L}B'\ge1,\qquad
 D_X^{2g-r}[\bar H]\gg\delta^{g-a}m^{g-\ell}
\]
by the projection formula and nonnegativity of the other terms.
The other terms are the numbers
$(\rho^*c_1(\mathscr L))^{i}\xi^{j}[\bar H]$ with $i+j=2g-r$.  They are
nonnegative: by \textup{(N)}, applied to $\rho^*\mathscr L$ and to the
sheaves $\rho^*\mathscr L^{k}(m'\xi)$, the polynomial
$(\rho^*c_1(\mathscr L))^{i}(\rho^*c_1(\mathscr L)+\theta\,\xi)^{j}[\bar H]$
in $\theta$, of degree at most $j$, is nonnegative at every rational
$\theta=m'/k\ge0$.  Its coefficient of $\theta^{j}$ is the number in
question; if it were negative, the polynomial would be negative for
large $\theta$.

Equivalently, over $C=A$ or $B'$ the fibre polynomial
filtration on $T'=X$ or $\bar H$ computes the Euler characteristic
as $\binom{Nm+k_0}{k_0}\chi(C,\mathscr L^{2\delta N}|_C)$, where
$k_0$ is the relative dimension. For $\bar H$ this uses the
projective completion of the $L$-torsor over $B'$.
The top intersections follow by leading coefficients
\cite[Tag 0BEL, Definition~33.45.3 and Lemmas~33.45.4 and~33.45.9]{Stacks}.

We now cut $X$ by $r$ of the equations.  Let
$\mathcal R=\mathcal O_{X,\eta_H}$, a regular local ring of dimension $r$; in
a frame of $\mathscr N$ at $\eta_H$ the elements of $\mathfrak E$ are
elements of its maximal ideal, and they generate $J\mathcal R$.  We construct
$E_1,\dots,E_r\in\mathfrak E$ and closed subschemes
$X=X_0\supset X_1\supset\dots\supset X_r$ with the following properties, for
$0\le k\le r$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $E_1,\dots,E_k$ is a regular sequence in $\mathcal R$, and
  $\mathcal R/(E_1,\dots,E_k)$ has no embedded primes.
\item $X_k$ is the scheme-theoretic closure in $X$ of
  $\operatorname{Spec}\mathcal R/(E_1,\dots,E_k)$.  It has no embedded points,
  and its irreducible components contain $\bar H$ and have dimension $2g-k$.
\item If $k\ge1$, then
  $(\mathscr N^{2g-k}\cdot X_k)\le(\mathscr N^{2g-k+1}\cdot X_{k-1})$.
\end{enumerate}
For $k=0$ there is nothing to prove.  Let $1\le k\le r$, and suppose
$E_1,\dots,E_{k-1}$ and $X_{k-1}$ constructed.  The components of $X_{k-1}$
are irreducible closed subsets of dimension $2g-k+1>2g-r=\dim\bar H$
containing $\bar H$.  None of them lies in the common zero set of
$\mathfrak E$: on $G_0$ that set is $V(J)$, of which $H$ is an irreducible
component, so an irreducible closed subset of $V(J)$ containing $H$ is equal
to $H$.  Hence, for each component, the elements of $\mathfrak E$ vanishing
identically on it form a proper subspace, and we choose $E_k\in\mathfrak E$
outside these finitely many subspaces.

By \textup{(ii)} for $k-1$ the minimal primes of
$\mathcal R/(E_1,\dots,E_{k-1})$ are the generic points of the components of
$X_{k-1}$, and $E_k$ lies in none of them.  So
$\dim\mathcal R/(E_1,\dots,E_k)=r-k$, and $E_1,\dots,E_k$ is a regular
sequence with Cohen--Macaulay quotient, by regularity of $\mathcal R$
\cite[Tags 00NQ and 02JN]{Stacks}.  This quotient has no embedded primes, and
its minimal primes all have dimension $r-k$ \cite[Tag 0BUS]{Stacks}; this is
\textup{(i)}.  Define $X_k$ as in \textup{(ii)}.  Its associated points are
among the images of those of $\operatorname{Spec}\mathcal R/(E_1,\dots,E_k)$,
so they are the generic points of its components, which are primes of height
$k$ of $\mathcal R$; the components contain $\bar H$ and have dimension
$2g-k$.  This is \textup{(ii)}.

For \textup{(iii)}, the section $E_k$ of $\mathscr N$ does not vanish at the
associated points of $X_{k-1}$, so its restriction to $X_{k-1}$ is a regular
section \cite[Tag 0AYL]{Stacks}.  Its zero scheme $D_k$ is an effective Cartier
divisor of $X_{k-1}$, and
$(\mathscr N^{2g-k+1}\cdot X_{k-1})=(\mathscr N^{2g-k}\cdot D_k)$ by
\cite[Tag 0BEU]{Stacks}.  The localization of $D_k$ at $\eta_H$ is
$\operatorname{Spec}\mathcal R/(E_1,\dots,E_k)$.  So $X_k$ is a closed
subscheme of $D_k$, and the components of $D_k$ through $\eta_H$ are those of
$X_k$, with the same local rings at their generic points.  By
\cite[Tag 0BES]{Stacks}, applied to $D_k$ and to $X_k$, the difference
$(\mathscr N^{2g-k}\cdot D_k)-(\mathscr N^{2g-k}\cdot X_k)$ is the sum, over
the components $D_{k,i}$ of $D_k$ that do not contain $\bar H$, of the
numbers $(\mathscr N^{2g-k}\cdot D_{k,i})$ multiplied by the lengths of the
local rings of $D_k$ at the generic points of these components.  These terms
are nonnegative by \textup{(N)}.

The scheme $X_r$ has the single component $\bar H$, and its local ring at
$\eta_H$ is $\mathcal R/(E_1,\dots,E_r)$.  So, by \cite[Tag 0BES]{Stacks}
and \textup{(iii)},
\[
  \operatorname{length}\bigl(\mathcal R/(E_1,\dots,E_r)\bigr)\,
  D_X^{2g-r}[\bar H]=(\mathscr N^{2g-r}\cdot X_r)\le(\mathscr N^{2g}\cdot X)
  =D_X^{2g}.
\]
The ideal $(E_1,\dots,E_r)$ is contained in $J\mathcal R$, so the length on
the left is at least the colength of $J\mathcal R$, which is unchanged by
completion and is bounded below by a fixed positive multiple of
\eqref{eq:colength}.  With the two
estimates for $D_X^{2g}$ and $D_X^{2g-r}[\bar H]$ this gives
\begin{equation}\label{eq:bez}
 m^{u'}n^{a+\ell-u'}\ll\delta^a m^\ell .
\end{equation}
The constant depends only on the fixed geometric data, since all
dimensions and binomial factors are bounded in terms of $g$ and
the base degree in the lower bound is at least one.

The abelian subvariety $B'$ descends to $\Qbar$ even after ground
field extension. Its torsion is dense and consists of $\Qbar$-points
of $A$, whose closure commutes with field extension. The pushout
by $V_A/L$ of the extension restricted to $B'$ splits via $H/L$.
By the universal property \cite[Theorem~2.2.2(1)]{Cai14}, its class is the composite
$V_{B'}\to V_A\to V_A/L$, hence zero. For $Q=A/B'$ the sequence
$0\to V_{B'}\to V_A\to V_Q\to0$ is exact by duality from
$H^1(\mathcal O)$, or by splitting up to isogeny. Thus
$V_{B'}\subset L$, $\ell\le a$, and $a>0$ since $H$ is proper.
The image of $\cU(B')$ lies in $H$, as the difference of the
two splittings modulo $L$ is a homomorphism from $B'$ to a vector
group and vanishes. Quotienting by $\cU(B')$ gives $\cU(Q)$ by
the same exact sequence. Passage from $\cU(Q)$ to $G_0/H$ loses
only the vector space $L/V_{B'}$ of dimension $a-\ell$. Therefore
\eqref{eq:hyp1} gives
\[
 u'\ge wa/g-(a-\ell),\qquad a+\ell-u'\le\lambda a ,
\]
with $\lambda=2-w/g$.  Since $q\ge1$ and $n=m/q$, the left side of
\eqref{eq:bez} is at least $m^{a+\ell}q^{-\lambda a}$, while by \eqref{eq:delta}
the right side is at most $c_0^a\,m^{a+\ell}q^{-\lambda a}$.  Thus
$1\ll c_0^a\le c_0$, which is false for $c_0$ small.  This contradiction proves
the lemma.
\end{proof}

\subsection{The length estimate}

Let $P=\cU(\mathcal B)/\Lambda_{\cO}$, a vector extension of
$\mathcal B$ of rank $h$, and let
$q_B:\widehat{\cU(\mathcal B)}\to\widehat P$ be the quotient.
By Lemma~\ref{lem:formal}, $\pi_{\mathcal A} f$ is constant on
the fibres of $q_B$ and descends to
$\bar f:\widehat P\to\widehat{\mathcal A}$ by local sections of
the vector torsor. The map $f$ itself has vertical increment
$df(\lambda)$ under translation by $\lambda\in\widehat\Lambda$.
Let $\mathcal P_m\subset(q_B)_*\cO$ consist locally of polynomials
of total degree at most $m$ in these fibre coordinates. A change
of section is a translation. Hence $\mathcal P_m$ is locally free
with graded bundles
$\cO_{\widehat P}\otimes\operatorname{Sym}^i(\Lambda_{\cO}^\vee)$,
$0\le i\le m$.

Fix an integral basis $e_i$ of $\Lie\cU(\mathcal B)$ and put
$b_i=df(e_i)=p^cu_{\rm cris}(e_i)$. These form a field basis
of $W_*$, since a finite-kernel map is split injective up to
isogeny onto its image. Complete them to a field basis by integral
vectors $d_1,\ldots,d_{2g-2b}$ in the target. Set
\[
 D_n=\operatorname{Spec}\cO[T_1,\ldots,T_{2g-2b}]/(T)^{2n+1},
 \qquad \tau(T)=\exp_{\cU(\mathcal A)}
                    \bigl(\rho_0\textstyle\sum_j T_jd_j\bigr)
\]
for one fixed sufficiently deep nonzero $\rho_0\in\cO$, also
valid for the source exponential. These series are integral:
in smooth coordinates the degree-$j$ coefficients before scaling
are iterated integral invariant derivatives divided by multi-index
factorials, whose valuation is at most $je_v/(p-1)$.
On $\widehat P\times D_n$ put
\[
 \mathcal F=\pr_1^*\mathcal P_m\otimes
       (\bar f+\pi_{\mathcal A}\tau)^*\mathscr L^\delta .
\]
Pulling the basis $s_1,\ldots,s_R$ of Lemma~\ref{lem:sections}
back by $f+\tau$ gives sections of $\mathcal F$. In local torsor
charts the base point is independent of the fibre variable and
the target vector coordinate changes linearly in it. The integral
sections therefore still have fibre degree at most $m$, as may
also be checked after inverting $p$ by flatness.

On the special fibre $P_0$, $[p]$ kills the vector kernel and
factors through $\bar{\mathcal B}$. The resulting map from
$\bar{\mathcal B}$ projects to $[p]$ there, so its reduced image
$B_1$ is a proper connected subgroup of dimension $b$, smooth
over the perfect residue field. It is an abelian variety, isogenous
to $\bar{\mathcal B}$. Let $I$ be its ideal in $\widehat P$,
extended also to $\widehat P\times D_n$. This is a regular immersion
in $\widehat P$. The conormal bundle is an extension of the
rank-$h$ trivial conormal bundle in $P_0$ (by translation) by the
line of $\varpi$. Thus $I^j/I^{j+1}$ on $\widehat P$ has a
filtration by $\binom{j+h}{h}$ trivial lines.

Reduce $\mathcal F$ modulo $I^S$. Filter first by $(T)$, then by
$I$ and by fibre degree. The parameter ring is free over $\cO$,
so the factors are copies of $L_1^\delta$ on $B_1$, where
$L_1=\bar f^*\mathscr L|_{B_1}$. Their number is
\[
 \binom{2n+2g-2b}{2g-2b}
 \binom{m+b-h}{b-h}\binom{S+h}{h+1}.
\]
A fixed ample bundle $L_2$ with a nonzero section of
$L_2\otimes L_1^{-1}$ gives
$h^0(B_1,L_1^\delta)\le h^0(B_1,L_2^\delta)\ll\delta^b$.
By left exactness and subadditivity the image of $\cO^R$ in
$H^0(\widehat P\times D_n,\mathcal F/I^S\mathcal F)$ has
$\cO$-length at most
\begin{equation}\label{eq:len}
 C\,\delta^b m^{b-h}n^{2g-2b} S^{h+1}.
\end{equation}

For the numerical matrix $\mathcal J$ take columns $s_i$ and rows
$\partial_b^\alpha\partial_d^\beta$ at zero in the fixed frame,
$|\alpha|\le m+2n$, $|\beta|\le2n$. If a combination maps to zero
in the preceding space, evaluate its fibre polynomial on the
source and substitute $\exp_{\cU(\mathcal B)}(\rho_0\sum X_i e_i)$
near the identity. Since $0\in B_1$, the image of $I^S$ lies in
$(\varpi,X)^S$ independently of $T$. The coefficient of $X^\alpha
T^\beta$ thus has valuation at least $S-|\alpha|$. In the integral
base frame the homomorphism identity for formal exponentials
identifies this coefficient with the corresponding row applied
to the combination, multiplied by
$\rho_0^{|\alpha|+|\beta|}/(\alpha!\beta!)$.
Undoing the scale loses $O(m)$ digits. A fixed frame change uses
only lower bi-orders and costs $O(\delta+m)$ more by multiplying
convergent power series. Thus for some integer $L_m=O(m\log(2m))$
the matrix $\varpi^{L_m}\mathcal J$ is integral and the above
kernel is killed by this matrix modulo $\varpi^{S-L_m}$.
Its image at this precision is therefore a quotient of the
preceding image and satisfies \eqref{eq:len}.

Define
\begin{equation}\label{eq:S}
  S=\Bigl\lfloor c_1\Bigl(\frac{R}{\delta^bm^{b-h}n^{2g-2b}}\Bigr)^{1/h}\Bigr\rfloor
  \ \asymp\ c_1 c_0^{(g-b)/h}m\,q^{\,w(1-b/g)/h}.
\end{equation}
The asymptotic follows from \eqref{eq:R}, \eqref{eq:delta} and $n=m/q$, since
\[
  \frac{R}{\delta^bm^{b-h}n^{2g-2b}}
     \asymp c_0^{g-b}m^h q^{\,w(1-b/g)} .
\]
Fix $c_1$ with $C c_1^h\le1/10$. Then \eqref{eq:len} is at most
$RS/10$, and since $q\to\infty$ and
$w(1-b/g)>0$ we have $S/(m\log m)\to\infty$.  In a discrete valuation ring the
length of the image of an $r\times r$ matrix modulo the $s$-th power is
$\sum_i(s-v_i)_+$ in terms of the valuations $v_i$ of the invariant factors,
and a submatrix cannot have larger image length.  Consequently:

\begin{lemma}\label{lem:minors}
Every minor of $\mathcal J$, of any size $r$, has valuation at least
$r(S-2L_m)-RS/10$. If its rows are replaced by linear combinations
of rows of $\mathcal J$ with coefficients of valuation at least
$-l_i$ in row $i$, $l_i\ge0$, subtract $\sum_i l_i$ from this bound.
\end{lemma}

\begin{proof}
For an $r$-rowed square submatrix of $\varpi^{L_m}\mathcal J$
put $s_0=S-L_m$. Its invariant factor valuations satisfy
$\sum v_i\ge r s_0-\sum(s_0-v_i)_+\ge r s_0-RS/10$.
Undo the scaling and use multilinearity in the rows. A singular
minor has infinite valuation.
\end{proof}

\subsection{Elimination and the end of the proof}

Fix homogeneous coordinates $(X_\iota)$ on the projective space of
$\Lambda^w\Hone(A)$, which contains $\Gr_w(\Hone(A))$ by the Pl\"ucker
embedding, obtained from the Pl\"ucker coordinates in a $\Qbar$-basis of
$\Hone(A)$ by an invertible linear substitution with rational coefficients,
and among them $t+1$ coordinates $X_0,X_{\iota_1},\dots,X_{\iota_t}$ without
common zero on $Z$.  Such coordinates exist.  Indeed, choose successively
linear forms $L_0,\dots,L_t$ in the Pl\"ucker coordinates, with rational
coefficients, such that $L_k$ vanishes identically on no irreducible component
of the set of common zeros of $L_0,\dots,L_{k-1}$ on $Z$.  This is possible,
because the forms vanishing at a given point form a proper subspace, and the
forms with rational coefficients are not contained in a finite union of proper
subspaces.  The dimension of the set of common zeros drops at each step, so
$L_0,\dots,L_t$ have no common zero on $Z$.  They are linearly independent,
since $t$ hyperplanes have a common point on the projective variety $Z$ of
dimension $t$; so they can be completed to a basis of the linear forms with
rational coefficients.  The morphism
\[
  \pi=(X_0:X_{\iota_1}:\dots:X_{\iota_t})\colon Z\longrightarrow\mathbb P^t
\]
is finite and surjective.  Indeed it is proper, and the inverse image of the
affine open set $X_{\iota_i}\ne0$ of $\mathbb P^t$ is the affine open set
$X_{\iota_i}\ne0$ of $Z$; a proper affine morphism is finite
\cite[Tag 01WN]{Stacks}, and a finite morphism preserves the dimension.

If $W$ varies in an algebraic family, take all contractions of its
Pl\"ucker vector with a fixed basis of the dual of $\Lambda^{w-1}$; they
generate the plane everywhere, and their coordinates are linear forms in the
$X_\iota$.  Take products of the corresponding directional
derivatives and of ambient derivatives with the cutoffs $m$ and $n$, padding
each row to a common degree with all monomials in the coordinates $X_\iota$.
The maximal minors of the resulting matrix are then forms in the
$X_\iota$, defined over a fixed number field, of one degree
$B_*=O(mR)$, which may be taken comparable to $mR$, and of simultaneous
logarithmic height $H_*=O(mR\log(2m))$: the expansion uses fixed linear
operators, multinomials and a determinant of size $R$, so the factorials and
sums are contained in this bound.  At every point $z$ at which
Lemma~\ref{lem:zeroest} holds some padding monomial is nonzero and the rank is
unchanged, so some maximal minor is nonzero at $z$: the minors have no common
zero on $Z$ (on the dense open subset of $Z$ where \eqref{eq:hyp1} holds, if
$t\le1$).

At $z_0=W$ normalize by the coordinate $X_0$, and use as chart on $Z$ the
ratios $x_i=X_{\iota_i}/X_0$, $1\le i\le t$.  As $\pi$ is finite and
surjective, $X_0$ does not vanish identically on $Z$ and the $x_i$
form a transcendence basis of the function field of $Z$ over
$\Qbar$. This normalization and this chart are fixed and are used
throughout this subsection. The point is generic over $\Qbar$,
hence in the smooth locus; moreover $X_0(z_0)\ne0$ and the chart is
\'etale at $z_0$. Taylor coefficients of the normalized
coordinates in order $j$ have logarithmic norm $O(1+j)$ from
above by local analytic convergence. Expand a divided derivative
of a maximal minor of total order at most $K=\lfloor c_2nR\rfloor$
by multilinearity in the rows. A row receiving order $k_i\le n$
retains all but at most $k_i$ of its original $W$ directions.
The remaining slots, including the original ambient ones, require
at most $n+k_i\le2n$ complementary directions. The numerical
matrix allows $m+2n$ source orders, with the original box for the
minors on $Z$. In the fixed basis $(b_i,d_j)$ this is
a row combination as in Lemma~\ref{lem:minors} with loss
$O(m+k_i)$, including the padding factors. The change of basis
is fixed and costs a bounded amount per slot.

Fewer than $R/4$ rows have $k_i>n$, since $\sum k_i\le K$.
Their entries cost at most $O(m\log(2m)+k_i)$ each in local
valuation by Lemma~\ref{lem:sections} and the same Taylor bound.
Expand along these rows. Each remaining minor has size at least
$3R/4$. The ultrametric inequality gives valuation at least
\[
 (3/4-1/10)RS-O(Rm\log(2m)+K)\ge RS/2
\]
for large $m$ by \eqref{eq:S}. Thus all the indicated divided
derivatives have logarithmic norm at most $-c_3RS$ for a fixed
$c_3>0$, with no height hypothesis on $z_0$.

\emph{The case $t=0$.} Some normalized maximal minor is nonzero
at the algebraic point $z_0$. Its value belongs to a fixed number
field and has height $h^+=O(mR\log(2m))$. Its valuation is at least
$RS/2$, so \eqref{eq:liouville} gives $S\ll m\log(2m)$.

\emph{The case $t\ge1$.}  We shall prove
\begin{equation}\label{eq:elim}
  K^t\,RS\ \ll\ B_*^t\bigl(H_*+B_*\log(2B_*)\bigr),\qquad\text{so}\qquad
  S\ \ll\ m\log(2m)\,q^{\,t}.
\end{equation}
The second inequality follows from the first, because $K\asymp nR$,
$B_*\asymp mR$ and $H_*+B_*\log(2B_*)=O(mR\log(2m))$.  We prove the first
inequality for $t=1$ when \eqref{eq:hyp1} is assumed only on a dense open
subset of $Z$, by elimination on a line (Lemma~\ref{lem:line}), and then for
every $t\ge1$ when \eqref{eq:hyp1} holds at every geometric point of $Z$, by
elimination on $\mathbb P^t$ (Lemma~\ref{lem:several}).

\emph{The case $t\le1$ with \eqref{eq:hyp1} on a dense open subset only.}
If $t=0$, then $Z$ is a single $\Qbar$-point. Its only dense open subset is
$Z$, so the case $t=0$ above applies. Let $t=1$, and let $Z^\circ\subset Z$
be a dense open subset at whose geometric points \eqref{eq:hyp1} holds. Then
$Z\smallsetminus Z^\circ$ is a finite set of $\Qbar$-points. It is fixed with
the other geometric data and does not depend on $m$. By
Lemma~\ref{lem:zeroest} and the construction of the minors above, the maximal
minors $\Delta_\kappa$, $\kappa\in\mathcal K$, have no common zero on
$Z^\circ$. They are forms of degree $B_*$ in the coordinates $X_\iota$ with
coefficients in a fixed number field. The tuple of all their coefficients has
$h^+\le H_*$, and $\log|\mathcal K|=O(mR\log(2m))$. Put $H_1=mR\log(2m)$. Then
$H_*$, $B_*$, $\log|\mathcal K|$ and $\log B_*$ are $O(H_1)$, and
$H_1=O(B_*\log(2B_*))$, since $B_*$ is comparable to $mR$. We reduce to the
following elimination lemma on the line.

For a polynomial $P\ne0$ over a number field $E'$ and a place $v$ of $E'$, let
$|P|_v$ be the largest $|\cdot|_v$ of its coefficients and
$h(P)=[E':\Q]^{-1}\sum_vd_v\log|P|_v\ge0$ the height of its coefficient vector.
Let $P^{[l]}=P^{(l)}/l!$ be the divided derivatives.

\begin{lemma}\label{lem:line}
Let $E'\subset\Qbar$ be a number field, $v_0$ the place induced by
$|\cdot|_p$, and $P_1,P_2\in E'[x]$ nonzero and coprime. Let $x_0\in\Cp$, let
$K\ge1$ and $N\ge\max(\deg P_1+\deg P_2,K)$ be integers, put
$\rho=\max(1,|x_0|_p)$, and
\[
  \Sigma=\min_{i=1,2}\Bigl(\log|P_i|_{v_0}-\max_{0\le l<K}
  \log|P_i^{[l]}(x_0)|_p\Bigr),
\]
with $\log0=-\infty$. Then $\Sigma<\infty$ and
\[
  K\,\Sigma\ \le\ 2N^2\log\rho+\frac{[E':\Q]}{d_{v_0}}
  \bigl(N\,h(P_1)+N\,h(P_2)+\log N!\bigr).
\]
\end{lemma}

\begin{proof}
Since $P_1,P_2$ are coprime, they have no common zero in $\Cp$; so
$P_1(x_0)\ne0$ or $P_2(x_0)\ne0$, and $\Sigma<\infty$.
Let $d_i=\deg P_i$ and let $V_j$ be the space of polynomials over $E'$ of degree
less than $j$. The map $(A_1,A_2)\mapsto A_1P_1+A_2P_2$ from
$V_{N-d_1}\times V_{N-d_2}$ to $V_N$ is onto. Indeed, for $F\in V_N$ write
$F=B_1P_1+B_2P_2$ by coprimality and divide, $B_2=QP_1+A_2$ with
$\deg A_2<d_1$. Put $A_1=B_1+QP_2$. Then $A_1P_1=F-A_2P_2$ has degree less
than $N$, as $d_1+d_2\le N$. In the monomial bases, choose $N$ columns of the
matrix of this map that form an invertible matrix $\mathfrak M$. Let $n_i$ of
them be the coefficient vectors of products $x^jP_i$, so $n_1+n_2=N$, and put
$\mathfrak R=\det\mathfrak M\in(E')^\times$.

At a place $v\ne v_0$ every entry of a column of the $i$-th kind has
$|\cdot|_v\le|P_i|_v$. So $|\mathfrak R|_v\le N!\,|P_1|_v^{n_1}|P_2|_v^{n_2}$
if $v$ is archimedean, and the same bound without $N!$ holds if $v$ is finite.
The product formula then gives
\[
  -d_{v_0}\log|\mathfrak R|_{v_0}\le[E':\Q]\bigl(n_1h(P_1)+n_2h(P_2)+\log N!\bigr)
  -d_{v_0}\bigl(n_1\log|P_1|_{v_0}+n_2\log|P_2|_{v_0}\bigr).
\]

Now pass to the coordinates $F\mapsto(F^{[k]}(x_0))_{0\le k<N}$ on
$V_N\otimes\Cp$. Since $F^{[k]}(x_0)=\sum_{j\ge k}\binom jkx_0^{j-k}a_j$ for
$F=\sum_ja_jx^j$, the change of coordinates is unitriangular. Hence $\mathfrak R$
is also the determinant of $\mathfrak M$ written in these coordinates. Its entry
in row $k$ and in the column of $x^jP_i$, $j<N$, is
\[
  (x^jP_i)^{[k]}(x_0)=\sum_{l=0}^{k}\binom j{k-l}x_0^{\,j-k+l}P_i^{[l]}(x_0),
\]
of absolute value at most $\rho^N\max_{l\le k}|P_i^{[l]}(x_0)|_p$. Moreover
$|P_i^{[l]}(x_0)|_p\le\rho^N|P_i|_{v_0}$. So the entries in the rows $k<K$ are
at most $\rho^Ne^{-\Sigma}|P_i|_{v_0}$, and all entries are at most
$\rho^{2N}|P_i|_{v_0}$. Each term of the Leibniz expansion takes one entry
from each column and one from each row. Hence exactly $K$ of its factors lie
in the rows $k<K$, since $K\le N$. By the ultrametric inequality,
\[
  \log|\mathfrak R|_{v_0}\le2N^2\log\rho+n_1\log|P_1|_{v_0}+n_2\log|P_2|_{v_0}
  -K\Sigma .
\]
Compare with the lower bound and use $n_i\le N$ and $h(P_i)\ge0$.
\end{proof}

\emph{Fixed data.} Let $X_0$ be the normalizing coordinate and
$x=x_1=X_{\iota_1}/X_0$ the chart fixed above, so that $X_0$ does not vanish
identically on $Z$ and $x$ is not constant on $Z$. Put $\eta_\iota=X_\iota/X_0$
for all the coordinates $X_\iota$. Let $\tilde Z\to Z$ be the
normalization. Then $x\colon\tilde Z\to\mathbb P^1$ is finite, of some degree
$d_x\ge1$, and separable. Fix a primitive element $y$ of $\Qbar(\tilde Z)$
over $\Qbar(x)$, integral over $\Qbar[x]$, with monic minimal polynomial
$F\in\Qbar[x][Y]$ of degree $d_x$, and use the basis
$1,y,\dots,y^{d_x-1}$. Let $\Theta_\iota$ be the matrix of multiplication by
$\eta_\iota$ in this basis, and $\mathfrak d\in\Qbar[x]$ a monic common
denominator of all entries of all $\Theta_\iota$. Let $k_1$ be a number field
over which all these data are defined and which contains the fixed number
field of definition of the minors; so $k_1$ does not depend on $m$. Let
$\mathcal E\subset\mathbb P^1(\Qbar)$ be the finite set consisting of $\infty$,
the zeros of the discriminant of $F$ in $Y$, the zeros of $\mathfrak d$, and
the images under $x$ of the points of $\tilde Z$ lying over
$Z\smallsetminus Z^\circ$, over $\operatorname{Sing}Z$ and over the zeros of
$X_0$ on $Z$. Enlarge
$k_1$ to contain $\mathcal E\smallsetminus\{\infty\}$. All of this is fixed
before $m$ is chosen. For $x_1\in\Cp\smallsetminus\mathcal E$ the roots
$y_1,\dots,y_{d_x}$ of $F(x_1,Y)$ are distinct. The plane curve $F=0$ is
smooth over $x_1$, and $\tilde Z$ maps birationally onto it. So the fibre of
$x$ over $x_1$ consists of $d_x$ points $z_j$ with $y(z_j)=y_j$, at which the
$\eta_\iota$ are regular.

The numerical point $z_0$ lies over the generic point of $Z$. So it is a
smooth point of $Z$, it lifts to $\tilde z_0\in\tilde Z(\Qpbar)$, and
$x_0=x(\tilde z_0)$ is transcendental over $\Qbar$. In particular
$x_0\notin\mathcal E$. The input of the derivative estimate above in the
chart $x$, that the $\eta_\iota$ along $Z$ near $z_0$ are power series in
$x-x_0$ convergent on a fixed disc with coefficients of logarithmic norm
$O(1+j)$, is shown in Step~3 below, independently of the estimate.
Since $x$ is the chart of the derivative estimate
above, the Taylor coefficients in $x-x_0$, of order at most
$K$, of every $\Delta_\kappa/X_0^{B_*}$ along $Z$ at $z_0$ have
$|\cdot|_p\le e^{-c_3RS}$.

For $\mathbf c\in\Z^{\mathcal K}$ put $\Delta_{\mathbf c}=\sum_\kappa\mathbf
c_\kappa\Delta_\kappa$, $f_{\mathbf c}=\Delta_{\mathbf c}/X_0^{B_*}\in
\Qbar(\tilde Z)$, and let
$\mathrm N_{\mathbf c}\in\Qbar(x)$ be the norm of $f_{\mathbf c}$ from
$\Qbar(\tilde Z)$ to $\Qbar(x)$.
Since $\eta\mapsto\Theta$ is a ring homomorphism into commuting matrices,
$\mathrm N_{\mathbf c}=\det\Delta_{\mathbf c}(1,\Theta)$. Put
$\tilde{\mathrm N}_{\mathbf c}=\mathfrak d^{d_xB_*}\mathrm N_{\mathbf c}
=\det\Delta_{\mathbf c}(\mathfrak d,\mathfrak d\Theta)\in k_1[x]$.
For $x_1\in\Cp\smallsetminus\mathcal E$, evaluate
$f_{\mathbf c}y^{a-1}=\sum_b\Delta_{\mathbf c}(1,\Theta)_{ab}\,y^{b-1}$ at the
$z_j$. This gives $\Delta_{\mathbf c}(1,\Theta)(x_1)\,V=V\,\mathrm{diag}
(f_{\mathbf c}(z_j))$ with the Vandermonde matrix $V=(y_j^{a-1})$, which is
invertible. So $\mathrm N_{\mathbf c}(x_1)=\prod_jf_{\mathbf c}(z_j)$.

\emph{Step 1: two combinations.} For $\alpha\in\mathbb A^1(\Qbar)\smallsetminus
\mathcal E$ the fibre $x^{-1}(\alpha)$ has $d_x$ points. They lie over points
of $Z^\circ$ where $X_0\ne0$. So at each of them some
$\Delta_\kappa/X_0^{B_*}$ is nonzero, and $\mathbf c\mapsto f_{\mathbf c}(z)$ is
a nonzero linear form. A nonzero polynomial of degree at most $D$ in each
variable does not vanish on all of $\{0,\dots,D\}^{\mathcal K}$, by induction
on $|\mathcal K|$. Apply this, for one fixed $\alpha$, to the product of the
$d_x$ linear forms. This gives $\mathbf c'\in\{0,\dots,d_x\}^{\mathcal K}$
with $\mathrm N_{\mathbf c'}(\alpha)\ne0$, so $\tilde{\mathrm N}_{\mathbf
c'}\ne0$. Let $\alpha_1,\dots,\alpha_r$ be its zeros outside $\mathcal E$, so
$r\le\deg\tilde{\mathrm N}_{\mathbf c'}$. Apply the same fact to the product of
the $rd_x$ linear forms at the points over the $\alpha_l$. This gives
$\mathbf c''\in\{0,\dots,rd_x\}^{\mathcal K}$ ($\mathbf c''=\mathbf c'$ if
$r=0$) with $\mathrm N_{\mathbf c''}(\alpha_l)\ne0$ for all $l$. Write
$\tilde{\mathrm N}_1=\tilde{\mathrm N}_{\mathbf c'}$ and
$\tilde{\mathrm N}_2=\tilde{\mathrm N}_{\mathbf c''}$. Their common zeros lie
in $\mathcal E$, since the zeros of $\mathfrak d$ do.

\emph{Step 2: degrees and heights.} The entries of the $\mathfrak d\Theta_\iota$
and of $\mathfrak d$ are fixed polynomials. Expand $\Delta_{\mathbf
c}(\mathfrak d,\mathfrak d\Theta)$ into at most $(B_*+1)^{O(1)}$ monomials,
each a product of $B_*$ fixed matrices, and take a determinant of fixed size
$d_x$. Bounding each place separately gives
$\deg\tilde{\mathrm N}_{\mathbf c}=O(B_*)$ and $h^+(\tilde{\mathrm N}_{\mathbf
c})\le d_x\,h^+(\Delta_{\mathbf c})+O(B_*\log(2B_*))$. The extra archimedean
factors are $(O(B_*))^{B_*}$ per matrix product. Moreover
$h^+(\Delta_{\mathbf c})\le H_*+\log|\mathcal K|+\log\max_\kappa|\mathbf
c_\kappa|$. The entries of $\mathbf c'$, $\mathbf c''$ are $O(B_*)$. So
$\deg\tilde{\mathrm N}_i=O(B_*)$ and $h^+(\tilde{\mathrm N}_i)=O(H_1)$.

\emph{Step 3: smallness at $x_0$.} Let $r_1=\min\{|x_0-\alpha|_p:\alpha\in
\mathcal E\smallsetminus\{\infty\}\}>0$, or $r_1=1$ if this set is empty, and
$c_4=\max\{1,|\alpha|_p:\alpha\in\mathcal E\smallsetminus\{\infty\}\}$. The roots of $F(x_0,Y)$ are simple.
By Newton's method (the $p$-adic implicit function theorem for one equation)
each extends to a power series $y_j(x)$ in $x-x_0$ with $F(x,y_j(x))=0$. These
converge on the closed disc $\mathfrak B=\{|x-x_0|_p\le r_0\}\subset\Cp$ for
some $r_0\in p^{\Q}$ with $0<r_0<r_1$. Number them so that $y_1(x_0)=
y(\tilde z_0)$, and let $z_j(x)$ be the point over $x$ with $y=y_j(x)$. Then
$\eta_\iota\circ z_j=\sum_b(\Theta_\iota)_{1b}\,y_j^{\,b-1}$. The entries of
$\Theta_\iota$ have no poles in $\mathfrak B$, since $\mathfrak B\cap
\mathcal E=\emptyset$. So these are power series convergent on $\mathfrak B$,
bounded there by a constant $M_0\ge1$ after shrinking $r_0$. For every
$x\in\mathfrak B$ the $y_j(x)$ are $d_x$ roots of $F(x,Y)$, and they are
distinct. Indeed, in the ring of power series convergent on $\mathfrak B$,
an integral domain, each $Y-y_j(x)$ divides $F(x,Y)$, and the $y_j$ are
pairwise distinct at $x_0$; so $F(x,Y)=\prod_j(Y-y_j(x))$ as polynomials in
$Y$ over that ring, and a coincidence at a point of $\mathfrak B$ would be a
double root there, but the discriminant has no zero in $\mathfrak B$. So the
identity
$\mathrm N_{\mathbf c}=\prod_jf_{\mathbf c}\circ z_j$ holds at every point of
$\mathfrak B$, hence as power series. For $j\ge2$ the factor $f_{\mathbf c}\circ z_j$ is bounded on
$\mathfrak B$ by $|\Delta_{\mathbf c}|_{v_0}M_0^{B_*}$. So its coefficient of
order $k$ is at most $|\Delta_{\mathbf c}|_{v_0}M_0^{B_*}r_0^{-k}$, and
$\log|\Delta_{\mathbf c}|_{v_0}\le[k_1:\Q]\,h^+(\Delta_{\mathbf c})=O(H_1)$.
For $j=1$ the coefficients of order at most $K$ are at most $e^{-c_3RS}$.
Each coefficient of $f_{\mathbf c}\circ z_1$ is an integer combination of the
corresponding coefficients of the $\Delta_\kappa/X_0^{B_*}$, and the
ultrametric inequality applies. The coefficients of
$\mathfrak d^{d_xB_*}$ at $x_0$ are at most $e^{O(B_*)}$. Multiplying the
power series gives, for $i=1,2$,
\[
  \max_{0\le l<K}\log|\tilde{\mathrm N}_i^{[l]}(x_0)|_p\le-c_3RS+O(H_1+K).
\]

\emph{Step 4: the common factor.} Let $G\in k_1[x]$ be the monic greatest common
divisor of $\tilde{\mathrm N}_1$ and $\tilde{\mathrm N}_2$. By Step~1,
$G=\prod_{\alpha}(x-\alpha)^{\mu_\alpha}$ over
$\alpha\in\mathcal E\smallsetminus\{\infty\}$, with
$\sum\mu_\alpha\le\deg\tilde{\mathrm N}_1=O(B_*)$. Put
$P_i=\tilde{\mathrm N}_i/G\in k_1[x]$. Then $P_1,P_2$ are nonzero and coprime.
At a finite place $v$, Gauss's lemma and $|G|_v\ge1$ give
$|P_i|_v\le|\tilde{\mathrm N}_i|_v$. At an archimedean place, the Mahler
measure is multiplicative and is $\ge1$ for the monic $G$. Combined with
$|P|_v\le2^{\deg P}M_v(P)$ and $M_v(P)\le(\deg P+1)|P|_v$ (Jensen's formula),
this gives $|P_i|_v\le2^{D}(D+1)|\tilde{\mathrm N}_i|_v$ with
$D=\deg\tilde{\mathrm N}_i$. Hence
$h(P_i)\le h^+(\tilde{\mathrm N}_i)+O(B_*)=O(H_1)$. At $v_0$, we have
$|\tilde{\mathrm N}_i|_{v_0}=|G|_{v_0}|P_i|_{v_0}$ and
$|G|_{v_0}\le c_4^{\deg G}=e^{O(B_*)}$, its coefficients being elementary
symmetric functions of the $\alpha$. Also
$\log|\tilde{\mathrm N}_i|_{v_0}\ge-[k_1:\Q]\,h^+(\tilde{\mathrm N}_i)$, by
\eqref{eq:liouville} for a nonzero coefficient. Together,
$\log|P_i|_{v_0}\ge-O(H_1)$. On $|x-x_0|_p<r_1$,
$G^{-1}=\prod_\alpha(x-\alpha)^{-\mu_\alpha}$ is a power series whose
coefficient of order $l$ is at most $\max(1,r_1^{-1})^{\,l+\deg G}$. So
$P_i=\tilde{\mathrm N}_iG^{-1}$ and Step~3 give
$\max_{l<K}\log|P_i^{[l]}(x_0)|_p\le-c_3RS+O(H_1+K)$. In the notation of
Lemma~\ref{lem:line} with $E'=k_1$, therefore
\[
  \Sigma\ \ge\ c_3RS-O(H_1+K)\ \ge\ c_3RS/2
\]
for large $m$. Here we use that $RS/H_1=S/(m\log(2m))\to\infty$ by
\eqref{eq:S}, and that $RS/K\ge S/(c_2n)\to\infty$.

\emph{Step 5: conclusion.} Apply Lemma~\ref{lem:line} with
$N=\max(\deg P_1+\deg P_2,K)=O(B_*)$; note that $K\le c_2nR=O(B_*)$. With
$\rho=\max(1,|x_0|_p)$ fixed, it gives
\[
  K\,RS\ \ll\ B_*^2+B_*\bigl(h(P_1)+h(P_2)\bigr)+B_*\log B_*
  \ \ll\ B_*H_1\ \ll\ B_*\bigl(H_*+B_*\log(2B_*)\bigr).
\]
This is the first inequality of \eqref{eq:elim} with $t=1$. With
$K\asymp nR$, $B_*\asymp mR$ and $H_1=mR\log(2m)$ it gives
$S\ll m\log(2m)\,q$, the second. This proves \eqref{eq:elim} in this case. All
implied constants depend only on the fixed data and are uniform in $m$.

\emph{The case $t\ge1$ with \eqref{eq:hyp1} at every geometric point of $Z$.}
By Lemma~\ref{lem:zeroest} and the construction of the minors above, the
maximal minors $\Delta_\kappa$, $\kappa\in\mathcal K$, have no common zero on
$Z$.  They are forms of degree $B_*$ in the coordinates $X_\iota$ with
coefficients in a fixed number field, and the tuple of all their coefficients
has $h^+\le H_*$.  As above put $H_1=mR\log(2m)$, so that $H_*$, $B_*$ and
$\log B_*$ are $O(H_1)$ and $H_1=O(B_*\log(2B_*))$.  We use an elimination
lemma on $\mathbb P^t$, which extends Lemma~\ref{lem:line} to several
variables.

For a form $Q$ in $X_0,\dots,X_t$ write
$Q^\flat(x_1,\dots,x_t)=Q(1,x_1,\dots,x_t)$.  For a polynomial $P$ in
$x=(x_1,\dots,x_t)$ and $l\in\mathbb N^t$ let $P^{[l]}$ be the divided
derivative of index $l$, so that $P^{[l]}(x_0)$ is the coefficient of
$(x-x_0)^l$ in the Taylor expansion of $P$ at $x_0$; put
$|l|=l_1+\dots+l_t$.  Let $M_j=\binom{j+t}t$ be the number of indices $l$
with $|l|\le j$.  For a finite family $\mathcal Q=(Q_i)$ of polynomials over a
number field $E'$, not all zero, and a place $v$ of $E'$, let
$|\mathcal Q|_v$ be the largest $|\cdot|_v$ of the coefficients of the $Q_i$,
and $h(\mathcal Q)=[E':\Q]^{-1}\sum_vd_v\log|\mathcal Q|_v\ge0$ the height of
the vector of all these coefficients.

\begin{lemma}\label{lem:several}
Let $E'\subset\Qbar$ be a number field, $v_0$ the place induced by
$|\cdot|_p$, $t\ge1$, and $\mathcal Q=(Q_1,\dots,Q_r)$ a family of forms in
$E'[X_0,\dots,X_t]$, of the same degree $N_0\ge1$, without common zero in
$\mathbb P^t(\Qbar)$.  Let $x_0=(x_{0,1},\dots,x_{0,t})\in\Cp^t$, put
$\rho=\max(1,|x_{0,1}|_p,\dots,|x_{0,t}|_p)$, let $K\ge1$ and
$N\ge\max((t+1)N_0-t,\,K-1)$ be integers, and
\[
  \Sigma=\log|\mathcal Q|_{v_0}-\max_{1\le i\le r}\ \max_{|l|<K}
  \log\bigl|(Q_i^\flat)^{[l]}(x_0)\bigr|_p ,
\]
with $\log0=-\infty$. Then $\Sigma<\infty$ and
\[
  M_{K-1}\,\Sigma\ \le\ 2N\,M_N\log\rho+\frac{[E':\Q]}{d_{v_0}}
  \bigl(M_N\,h(\mathcal Q)+\log(M_N!)\bigr).
\]
\end{lemma}

\begin{proof}
Let $\mathcal P=\Qbar[X_0,\dots,X_t]$, and let $\mathcal P_j$ be its space of
forms of degree $j$, of dimension $M_j$.

\emph{Surjectivity.} We show that every form of degree $N\ge(t+1)N_0-t$ lies
in the ideal generated by the $Q_i$.  First, there are $\Qbar$-linear
combinations $P_0,\dots,P_t$ of the $Q_i$ without common zero in
$\mathbb P^t(\Qbar)$.  Choose them successively so that $P_k$ vanishes
identically on no irreducible component of the set of common zeros of
$P_0,\dots,P_{k-1}$.  This is possible: at a point of such a component some
$Q_i$ does not vanish, so the combinations vanishing there form a proper
subspace, and $\Qbar^r$ is not a finite union of proper subspaces.  The
dimension of the set of common zeros drops at each step, so after $t+1$ steps
it is empty.  By the Nullstellensatz the ring $\mathcal P/(P_0,\dots,P_t)$ has
finite dimension over $\Qbar$.  Let $\mathcal P_{(\mathfrak m)}$ be the
localization of $\mathcal P$ at $\mathfrak m=(X_0,\dots,X_t)$, a regular local
ring of dimension $t+1$.  Its quotient by $P_0,\dots,P_t$ has dimension $0$,
so $P_0,\dots,P_t$ is a regular sequence in $\mathcal P_{(\mathfrak m)}$
\cite[Tags 00NQ and 02JN]{Stacks}.  The kernel of multiplication by $P_k$ on
$\mathcal P/(P_0,\dots,P_{k-1})$ is a graded module whose localization at
$\mathfrak m$ is zero.  It is therefore zero, because the annihilator of a
nonzero homogeneous element is a proper homogeneous ideal, hence contained in
$\mathfrak m$.  So multiplication by $P_k$, which raises degrees by $N_0$, is
injective on $\mathcal P/(P_0,\dots,P_{k-1})$, and the Hilbert series of
$\mathcal P/(P_0,\dots,P_k)$ is $(1-T^{N_0})$ times that of
$\mathcal P/(P_0,\dots,P_{k-1})$.  Starting from $(1-T)^{-(t+1)}$ for
$\mathcal P$, the Hilbert series of $\mathcal P/(P_0,\dots,P_t)$ is the
polynomial $(1+T+\dots+T^{N_0-1})^{t+1}$, of degree $(t+1)(N_0-1)$.  Hence
$\mathcal P_N\subset(P_0,\dots,P_t)\subset(Q_1,\dots,Q_r)$ for
$N>(t+1)(N_0-1)$.  In particular the $Q_i$ have no common zero in
$\mathbb P^t(\Cp)$, so $Q_i^\flat(x_0)\ne0$ for some $i$, and $\Sigma<\infty$.

\emph{The determinant.} By the first step, and since the $Q_i$ have
coefficients in $E'$, the map $(A_i)\mapsto\sum_iA_iQ_i$, from the families of
$r$ forms of degree $N-N_0$ over $E'$ to the forms of degree $N$ over $E'$, is
onto.  In the monomial bases, choose $M_N$ columns of the matrix of this map
that form an invertible matrix $\mathfrak M$, and put
$\mathfrak R=\det\mathfrak M\in(E')^\times$.  Each column is the coefficient
vector of a product of a monomial and of some $Q_i$, so its entries are
coefficients of $Q_i$ or zero.  At a place $v\ne v_0$ this gives
$|\mathfrak R|_v\le M_N!\,|\mathcal Q|_v^{M_N}$ if $v$ is archimedean, and the
same bound without $M_N!$ if $v$ is finite.  The product formula then gives
\[
  -d_{v_0}\log|\mathfrak R|_{v_0}\le[E':\Q]\bigl(M_N\,h(\mathcal Q)+\log(M_N!)\bigr)
  -d_{v_0}M_N\log|\mathcal Q|_{v_0}.
\]

\emph{Taylor coordinates.} A form
$F=\sum_{|j|\le N}a_jX_0^{N-|j|}X_1^{j_1}\cdots X_t^{j_t}$ of degree $N$ is
determined by $F^\flat=\sum_ja_jx^j$, and for $|k|\le N$
\[
  (F^\flat)^{[k]}(x_0)=\sum_{j\ge k}\binom jk\,x_0^{\,j-k}a_j ,
\]
where $j\ge k$ is meant componentwise, $\binom jk=\prod_i\binom{j_i}{k_i}$ and
$x_0^{\,j-k}=\prod_ix_{0,i}^{j_i-k_i}$.  For an order of the indices that
refines the componentwise order, this change of coordinates on the forms of
degree $N$ over $\Cp$ is unitriangular.  Hence $\mathfrak R$ is also the
determinant of $\mathfrak M$ written in the coordinates
$F\mapsto((F^\flat)^{[k]}(x_0))_{|k|\le N}$.  Its entry in row $k$ and in the
column of the product of $Q_i$ and of the monomial with dehomogenization
$x^j$, $|j|\le N-N_0$, is
\[
  (x^jQ_i^\flat)^{[k]}(x_0)=\sum_{l\le k}\binom j{k-l}\,x_0^{\,j-k+l}\,
  (Q_i^\flat)^{[l]}(x_0),
\]
of absolute value at most $\rho^N\max_{l\le k}|(Q_i^\flat)^{[l]}(x_0)|_p$.
Moreover $|(Q_i^\flat)^{[l]}(x_0)|_p\le\rho^N|\mathcal Q|_{v_0}$.  So the
entries in the rows with $|k|<K$ are at most
$\rho^Ne^{-\Sigma}|\mathcal Q|_{v_0}$, and all entries are at most
$\rho^{2N}|\mathcal Q|_{v_0}$.  There are $M_{K-1}$ rows with $|k|<K$, since
$K-1\le N$.  Each term of the Leibniz expansion takes one entry from each
row, so by the ultrametric inequality
\[
  \log|\mathfrak R|_{v_0}\le2N\,M_N\log\rho+M_N\log|\mathcal Q|_{v_0}
  -M_{K-1}\Sigma .
\]
Compare with the lower bound.
\end{proof}

\emph{Fixed data.} Put $R_0=\Qbar[x_1,\dots,x_t]$ and
$Z_0=\pi^{-1}(\mathbb A^t)$, the open subset $X_0\ne0$ of $Z$.  Its coordinate
ring $\Qbar[Z_0]$ is generated by the functions $\eta_\iota=X_\iota/X_0$.  It
is a domain, finite over $R_0$ because $\pi$ is finite, and its fraction field
$\Qbar(Z)$ has some degree $d_x\ge1$ over $\Qbar(x_1,\dots,x_t)$.  Fix a
primitive element $y$ of this extension that is a combination of the
$\eta_\iota$ with rational integer coefficients.  It is integral over the
normal ring $R_0$, so its monic minimal polynomial $F$, of degree $d_x$, lies
in $R_0[Y]$ \cite[Tag 00H7]{Stacks}.  We use the basis $1,y,\dots,y^{d_x-1}$.
For $f\in\Qbar(Z)$ let $\Theta(f)$ be the matrix of multiplication by $f$
in this basis, so that $fy^{a-1}=\sum_b\Theta(f)_{ab}\,y^{b-1}$; put
$\Theta_\iota=\Theta(\eta_\iota)$, and let $\mathfrak d\in R_0$ be a
nonzero common denominator of all entries of all $\Theta_\iota$.  Let $k_1$
be a number field over which $Z$, $y$, $F$, the $\Theta_\iota$, $\mathfrak d$
and the minors are defined; it does not depend on $m$.  Let
$\mathcal E\subset\mathbb A^t$ be the set of zeros of the product
$\mathfrak e$ of $\mathfrak d$ and of the discriminant of $F$ in $Y$, a proper
closed subset.  All of this is fixed before $m$ is chosen.

Let $\Omega$ be an algebraically closed field containing $\Qbar$, and
$\mathbf x\in\Omega^t\smallsetminus\mathcal E$.  The roots
$y_1,\dots,y_{d_x}$ of $F(\mathbf x,Y)$ are distinct.  The fibre of $\pi$ over
$\mathbf x$ consists of $d_x$ points $z_1,\dots,z_{d_x}$ of $Z_0$, with
$y(z_j)=y_j$ and
$\eta_\iota(z_j)=\sum_b(\Theta_\iota)_{1b}(\mathbf x)\,y_j^{\,b-1}$.  Indeed
$\mathfrak d\eta_\iota$ lies in $R_0[y]$, by the first row of $\Theta_\iota$;
so $\Qbar[Z_0][1/\mathfrak d]=R_0[1/\mathfrak d][y]$, which is isomorphic to
$R_0[1/\mathfrak d][Y]/(F)$.  For $f\in\Qbar[Z_0]$ the entries of
$\Theta(f)$ lie in $R_0[1/\mathfrak d]$, and evaluating
$fy^{a-1}=\sum_b\Theta(f)_{ab}\,y^{b-1}$ at the $z_j$ gives
\[
  \Theta(f)(\mathbf x)\,V=V\,\mathrm{diag}\bigl(f(z_j)\bigr),\qquad
  V=(y_j^{\,a-1})_{a,j},
\]
with the Vandermonde matrix $V$, which is invertible.

\emph{Step I: norms.} Put
$f_\kappa=\Delta_\kappa/X_0^{B_*}=\Delta_\kappa(1,\eta)\in\Qbar[Z_0]$; then
$\Theta(f_\kappa)=\Delta_\kappa(1,\Theta)$, because $f\mapsto\Theta(f)$ is a
ring homomorphism.  Let $u=(u_\kappa)_{\kappa\in\mathcal K}$ be
indeterminates, and
\[
  \mathcal N(u)=\det\Bigl(\sum_{\kappa}u_\kappa\,\Theta(f_\kappa)\Bigr)
  =\sum_{|a|=d_x}N_a\,u^a ,
\]
a form of degree $d_x$ in $u$ with coefficients $N_a\in k_1(x_1,\dots,x_t)$,
indexed by the $a\in\mathbb N^{\mathcal K}$ with $|a|=\sum_\kappa a_\kappa=d_x$.
By the last display, for $\mathbf x\notin\mathcal E$ as above,
\begin{equation}\label{eq:normprod}
  \mathcal N(u)(\mathbf x)=\prod_{j=1}^{d_x}\ \sum_{\kappa}u_\kappa
  f_\kappa(z_j),\qquad
  N_a(\mathbf x)=\sum_{(\kappa_1,\dots,\kappa_{d_x})}\ \prod_{j=1}^{d_x}
  f_{\kappa_j}(z_j),
\end{equation}
where the last sum is over the tuples in which each $\kappa$ occurs
$a_\kappa$ times; there are at most $d_x!$ of them.

We claim that every $N_a$ is a polynomial in $x_1,\dots,x_t$ of degree at most
$d_xB_*$, and that the forms $N_a^h$ of degree $d_xB_*$ in
$X_0,X_{\iota_1},\dots,X_{\iota_t}$ with $(N_a^h)^\flat=N_a$ have no common
zero in $\mathbb P^t(\Qbar)$.  Let $\mathbf c\in\Qbar^{\mathcal K}$, and put
$\Delta_{\mathbf c}=\sum_\kappa\mathbf c_\kappa\Delta_\kappa$ and $f_{\mathbf c}=\Delta_{\mathbf c}/X_0^{B_*}$.
Then $\mathcal N(\mathbf c)=\sum_a\mathbf c^aN_a$ is the norm of $f_{\mathbf c}$ from $\Qbar(Z)$ to
$\Qbar(x_1,\dots,x_t)$.  For $0\le i\le t$ let $U_i\subset\mathbb P^t$ be the
affine open set $X_{\iota_i}\ne0$, where $\iota_0=0$.  Its coordinate ring
$R_i$ is a polynomial ring, hence normal, and the coordinate ring $S_i$ of
$\pi^{-1}(U_i)$ is a domain, finite over $R_i$.  The element
$g_i=\Delta_{\mathbf c}/X_{\iota_i}^{B_*}$ of $S_i$ is integral over $R_i$, so its
minimal polynomial over the fraction field has coefficients in $R_i$
\cite[Tag 00H7]{Stacks}, and its norm, which is up to sign a power of the
constant coefficient, lies in $R_i$.  For $i=0$ this says that $\mathcal N(\mathbf c)$
is a polynomial.  For $i\ge1$ we have $g_i=x_i^{-B_*}f_{\mathbf c}$, so
$x_i^{-d_xB_*}\mathcal N(\mathbf c)$ lies in $R_i$, the polynomial ring in $1/x_i$ and
the $x_k/x_i$, $k\ne i$.  If $P_k$ is the homogeneous component of degree $k$
of $\mathcal N(\mathbf c)$, then $x_i^{-d_xB_*}P_k$ is the product of
$(1/x_i)^{d_xB_*-k}$ and of a polynomial in the $x_l/x_i$, which is nonzero if
$P_k\ne0$.  So $P_k=0$ for $k>d_xB_*$, and $\mathcal N(\mathbf c)$ has degree at most
$d_xB_*$, for every $\mathbf c$.  A polynomial of degree at most $d_x$ in each
variable is determined by its values on the grid
$\{0,\dots,d_x\}^{\mathcal K}$, and its coefficients are rational
combinations of these values; so each $N_a$ is a rational combination of the
polynomials $\mathcal N(\mathbf c)$, $\mathbf c$ in the grid.  This proves the first claim,
and $N_a\in k_1[x_1,\dots,x_t]$.

For the second claim let $x^*\in\mathbb P^t(\Qbar)$, say in $U_i$, and let
$\mathfrak p$ be its maximal ideal in $R_i$.  The points of $Z$ over $x^*$ are
finite in number, and at each of them some $\Delta_\kappa$ does not vanish.
So there is $\mathbf c\in\Qbar^{\mathcal K}$ such that $\Delta_{\mathbf c}$ vanishes at none of
them.  Then $g_i$ lies in no maximal ideal of the localization of $S_i$ at
$\mathfrak p$, a ring finite over the local ring $(R_i)_{\mathfrak p}$, whose
maximal ideals correspond to the points over $x^*$.  So $g_i$ is a unit of
this ring.  Its inverse is integral over the normal ring
$(R_i)_{\mathfrak p}$, so the norm of the inverse lies in
$(R_i)_{\mathfrak p}$, and the norm of $g_i$ is a unit of
$(R_i)_{\mathfrak p}$.  This norm is $x_i^{-d_xB_*}\mathcal N(\mathbf c)$ (and
$\mathcal N(\mathbf c)$ if $i=0$), that is, the form $\sum_a\mathbf c^aN_a^h$ divided by
$X_{\iota_i}^{d_xB_*}$.  So $\sum_a\mathbf c^aN_a^h$ does not vanish at $x^*$, and
some $N_a^h(x^*)$ is nonzero.

\emph{Step II: heights.} Let $v$ be a place of $k_1$, and $\Omega_v$ the
completion of an algebraic closure of the completion of $k_1$ at $v$, with a
fixed embedding of $\Qbar$ over $k_1$.  Each $\eta_\iota$ is integral over
$R_0$; fix for each $\iota$ a monic equation satisfied by $\eta_\iota$ whose
coefficients $g_{\iota,k}$ lie in $k_1[x_1,\dots,x_t]$, after enlarging $k_1$.
Let $\gamma_v\ge1$ be a bound, for every $g_{\iota,k}$, for the sum of the
absolute values of its coefficients if $v$ is archimedean, and for the
absolute values of its coefficients if $v$ is finite, with $\gamma_v=1$ for
all but finitely many $v$.  Let
$\mathbf x\in\Omega_v^t$ have coordinates of absolute value at most $1$, and
let $z$ be a point of $Z_0$ over $\mathbf x$.  Then
$|g_{\iota,k}(\mathbf x)|_v\le\gamma_v$, and the bound for the roots of a
monic polynomial gives $|\eta_\iota(z)|_v\le\gamma_v'$, where
$\gamma_v'=1+\gamma_v$ if $v$ is archimedean and $\gamma_v'=\gamma_v$ if $v$
is finite.  A form of degree $B_*$ in the $X_\iota$ has at most
$(B_*+1)^{C_0}$ monomials, where $C_0$ is the number of the $X_\iota$.  Put
$|\Delta|_v=\max(1,\max_\kappa|\Delta_\kappa|_v)$, where
$|\Delta_\kappa|_v$ is the largest absolute value of the coefficients of
$\Delta_\kappa$, and $\epsilon_v=1$ or $0$ according as $v$ is archimedean or
finite.  Then \eqref{eq:normprod} gives, for such $\mathbf x$ outside
$\mathcal E$,
\[
  |N_a(\mathbf x)|_v\le(d_x!)^{\epsilon_v}\Bigl((B_*+1)^{C_0\epsilon_v}\,
  {\gamma_v'}^{B_*}\,|\Delta|_v\Bigr)^{d_x}.
\]
The coefficients of $N_a$ satisfy the same bound.  If $v$ is archimedean,
they are bounded by the maximum of $|N_a|_v$ on the torus of the points with
coordinates of absolute value $1$, by Cauchy's formula, and the points of the
torus outside $\mathcal E$ are dense in it, because the nonzero polynomial
$\mathfrak e$ vanishes identically on no nonempty open subset of the torus.
If $v$ is finite, multiply $N_a$ and $\mathfrak e$ by constants so that the
largest absolute value of their coefficients is $1$.  The product of their
reductions is a nonzero polynomial over the residue field of $\Omega_v$, which
is infinite; so it is nonzero at the reduction of some $\mathbf x$ with
coordinates of absolute value at most $1$.  Then $\mathbf x\notin\mathcal E$,
and $|N_a(\mathbf x)|_v$ is the largest absolute value of the coefficients of
$N_a$.  Summing over the places, and writing $\mathcal Q=(N_a^h)_a$, we get
\[
  h(\mathcal Q)\le[k_1:\Q]^{-1}\sum_vd_v\log\max(1,|\mathcal Q|_v)\le
  d_x\,H_*+O(B_*)=O(H_1).
\]

\emph{Step III: smallness at $x_0$.} Let
$x_0=(x_1(z_0),\dots,x_t(z_0))\in\Qpbar^t$.  As $z_0$ lies over the generic
point of $Z$ and $\pi$ is finite, $x_0$ lies in no proper closed subset of
$\mathbb A^t$ defined over $\Qbar$; in particular $x_0\notin\mathcal E$, and
the roots of $F(x_0,Y)$ are simple.  By the $p$-adic implicit function
theorem for one equation each of them extends to a power series $y_j(x)$ in
$x-x_0$ with $F(x,y_j(x))=0$, convergent on a closed polydisc
$\mathfrak B=\{|x_i-x_{0,i}|_p\le r_0\}\subset\Cp^t$ with $r_0\in p^{\Q}$.
Number them so that $y_1(x_0)=y(z_0)$.  After shrinking $r_0$ we have
$|\mathfrak d(x)-\mathfrak d(x_0)|_p<|\mathfrak d(x_0)|_p$ on $\mathfrak B$,
so that $1/\mathfrak d$ is a power series convergent on $\mathfrak B$, the
polynomial $\mathfrak e$ has no zero in $\mathfrak B$, and the values
$y_j(x)$ are pairwise distinct at every point $x$ of $\mathfrak B$, by
continuity.  So for
$x\in\mathfrak B$ the points of $Z$ over $x$ are the points $z_j(x)$ with
$y(z_j(x))=y_j(x)$, and
$\eta_\iota\circ z_j=\sum_b(\Theta_\iota)_{1b}\,y_j^{\,b-1}$ is a power series
convergent on $\mathfrak B$, bounded there by a constant $M_0\ge1$ independent
of $\iota$ and $j$.  For $j=1$ these series are the expansions of the
$\eta_\iota$ along $Z$ near $z_0$ in the chart, and their coefficients of
order $i$ have absolute value at most $M_0r_0^{-i}$.  This is the input of the
derivative estimate above, which gives: the coefficients of order less than
$K$ of every $f_\kappa\circ z_1$ have absolute value at most $e^{-c_3RS}$.
For $j\ge2$ the series $f_\kappa\circ z_j$ is bounded on $\mathfrak B$ by
$|\Delta_\kappa|_{v_0}M_0^{B_*}$, so its coefficient of order $i$ is at most
$|\Delta_\kappa|_{v_0}M_0^{B_*}r_0^{-i}$, and
$\log|\Delta_\kappa|_{v_0}\le[k_1:\Q]\,H_*$.  The identity
\eqref{eq:normprod} holds at every point of $\mathfrak B$, hence for the power
series.  So each Taylor coefficient of order less than $K$ of $N_a$ at $x_0$
is a sum of products of one coefficient of order less than $K$ of some
$f_\kappa\circ z_1$ and of coefficients of series $f_{\kappa_j}\circ z_j$,
$j\ge2$, of total order less than $K$.  By the ultrametric inequality,
\[
  \max_{|l|<K}\log|N_a^{[l]}(x_0)|_p\le-c_3RS+O(H_1+K)
\]
for every $a$.

\emph{Step IV: conclusion.} By \eqref{eq:liouville} for a nonzero coefficient
of some $N_a$ and by Step~II, $\log|\mathcal Q|_{v_0}\ge-O(H_1)$.  With
Step~III, the quantity $\Sigma$ of Lemma~\ref{lem:several} for
$\mathcal Q=(N_a^h)_a$, $E'=k_1$ and the point $x_0$ satisfies
\[
  \Sigma\ \ge\ c_3RS-O(H_1+K)\ \ge\ c_3RS/2
\]
for large $m$, since $RS/H_1=S/(m\log(2m))\to\infty$ by \eqref{eq:S} and
$RS/K\ge S/(c_2n)\to\infty$.  The forms $N_a^h$ have degree $N_0=d_xB_*$ and,
by Step~I, no common zero in $\mathbb P^t(\Qbar)$.  Apply the lemma with
$N=\max((t+1)d_xB_*-t,\,K-1)$; then $N=O(B_*)$, because
$K\le c_2nR=O(B_*)$, so $M_N=O(B_*^t)$ and $\log(M_N!)=O(B_*^t\log(2B_*))$.
As $M_{K-1}\ge K^t/t!$ and $\rho$ is fixed, the lemma and Step~II give
\[
  K^t\,RS\ \ll\ B_*^{t+1}+B_*^tH_1+B_*^t\log(2B_*)\ \ll\ B_*^tH_1\ \ll\
  B_*^t\bigl(H_*+B_*\log(2B_*)\bigr).
\]
This is the first inequality of \eqref{eq:elim}.  All implied constants
depend only on the fixed data and are uniform in $m$.

\begin{proof}[End of the proof of Theorem~\ref{thm:zero}]
By \eqref{eq:S} and the $t=0$ bound or \eqref{eq:elim}, respectively,
\[
 c_1 c_0^{(g-b)/h}\,m\,q^{w(1-b/g)/h}\ll m\log(2m)\,q^t.
\]
Thus $c_1 c_0^{(g-b)/h}\,q^{\,w(1-b/g)/h-t}\ll\log(2m)$.
Since $q$ grows like $m^{1/4}$, this is
impossible if $w(1-b/g)/h-t>0$, which is $th<w(1-b/g)$.  So \eqref{eq:concl}
holds.
\end{proof}

\section{Coefficients of special homomorphisms between CM abelian varieties}
\label{sec:E}

\subsection{Setting}

Let $F$ be a CM field of degree $2d$, $\Sigma_F$ the set of its $2d$ embeddings
into $\Qbar$, and $c$ the involution of $\Sigma_F$ given by composition with
complex conjugation (which is independent of the embedding $F\to\C$ since $F$ is
a CM field).  A \emph{CM type} of $F$ is a subset $\Phi\subset\Sigma_F$ with
$\Sigma_F=\Phi\sqcup c\Phi$.

\begin{definition}\label{def:Fabvar}
Let $E\subset\Qbar$ be a number field containing the Galois closure of $F$, with
the place $v$ induced by $\Qbar\subset\Qpbar$.  An \emph{$F$-CM abelian
variety of type $\Phi$ over $E$ with good reduction} is an abelian variety $X$ of
dimension $d$ over $E$ with good reduction at $v$ together with a unital ring
homomorphism $\iota\colon F\to\End^0(X)$ such that, for each $\tau\in\Sigma_F$,
the eigenspace
\[
  \ell_\tau(X)=\{x\in H^1_{\mathrm{dR}}(X/E):\iota(a)^*x=\tau(a)x
  \ \text{for all }a\in F\}
\]
is a line, and $\ell_\tau(X)\subset\Fil^1H^1_{\mathrm{dR}}(X/E)$ if and only if
$\tau\in\Phi$.
\end{definition}

A unital action of $F$ on an abelian variety of dimension $d$
makes its rational Betti homology free of rank one over $F$.
The Hodge decomposition then selects exactly one embedding in
each conjugate pair. Conversely every type occurs over a number
field by the CM classification and descent
\cite[Example~2.9, Propositions~3.12--3.13 and Corollary~7.10]{Mil20}.
A polarization inducing conjugation on $F$ is obtained from
the alternating trace form $\operatorname{Tr}_{F/\Q}(\xi x\bar y)$
on this rank-one module. Choose $\bar\xi=-\xi$ with the signs
required by positivity at the embeddings of the type, by
multiplying a nonzero imaginary element by an element of the
real subfield with prescribed signs. Clear denominators on the
lattice. The trace identity makes the adjoint of $a$ equal to
$\bar a$. After finite extension we can define the actions and
polarization and arrange good reduction at the chosen place
by \cite[Proposition~7.12]{Mil20}; see also \cite{ST68}. Fix generators
$\omega_{X,\tau}$ of $\ell_\tau(X)$.

Let $(X,\iota_X)$, $(Y,\iota_Y)$ be $F$-CM abelian varieties of types
$\Phi\neq\Psi$ over $E$ with good reduction, and let $u\colon\bar X\to\bar Y$ be an
$F$-linear isogeny of the special fibres, defined over a finite field (so that
$\bar\iota_X$, $\bar\iota_Y$ are defined over it, after an unramified extension
of $E$).  By \ref{F:BO} and the $F$-linearity of $u$, $u^*\omega_{Y,\tau}=b_\tau
\omega_{X,\tau}$ for numbers $b_\tau\in\Qpbar$; they are nonzero because $u$ is an
isogeny.  Put $h=|\Phi\smallsetminus\Psi|$; then $1\le h\le d$ since
$|\Phi|=|\Psi|=d$ and $\Phi\ne\Psi$.

\begin{theorem}\label{thm:Ebody}
In this situation
\[
  \trdeg_{\Qbar}\Qbar\bigl(b_\tau:\tau\in\Sigma_F\bigr)\ \ge\ \Bigl\lceil\frac dh
  \Bigr\rceil .
\]
\end{theorem}

Changing the generators $\omega_{X,\tau}$, $\omega_{Y,\tau}$ multiplies each
$b_\tau$ by an element of $\Qbar^\times$ and does not change the field up to
algebraic extension; Lemma~\ref{lem:recip} shows that the field is generated, up
to algebraic extension, by one $b_\tau$ for each pair $\{\tau,c\tau\}$.

For a Galois CM field unramified at $p$, when a power of Frobenius is
complex conjugation, the case $h=1$ is \cite[Theorem~6.3]{Bak26}.

\begin{remark}\label{rem:ramified}
Theorem~\ref{thm:Ebody} allows ramification in $F$ at $p$. For
$F=\Q(\sqrt{-3})$, $p=3$, take the curve $y^2=x^3+1$ with its
CM action and the conjugate action. The special automorphism of
Appendix~\ref{app:ramified} conjugates the reduction of the order-three
automorphism to its inverse, hence is $F$-linear between the two
actions. The types are opposite and $d=h=1$. The two coefficients
are $ir,i/r$ with product $-1$, so the theorem implies that each
is transcendental. The geometric calculation gives
$v_3(\log_3(-r))=1$.  Corollary~\ref{cor:quadratic} gives the
transcendence for every elliptic curve with complex multiplication by an
imaginary quadratic field, every place of good reduction and every nonzero
endomorphism of the reduction that anticommutes with the complex
multiplication; in particular for $\Q(\sqrt{-3})$ and every place above $3$.

For the curve $y^2=x^3+1$ the coefficients $ir$ and $i/r$ are $p$-adic
periods of the motive $\End(h^1(E))$ in the
sense of \cite{AF25}.  Indeed, by \cite[Example~5.13, p.~17]{AF25} the
periods of this motive are generated by the entries of the matrix of an
endomorphism of the reduction of this kind, in a basis of
$H^1_{\mathrm{dR}}(E/\Qbar)$,
and for motives generated by elliptic curves the hypotheses of the
framework are known \cite[\S2, (6)]{AF25}.  The framework of \cite{AF25}
obtains its comparison isomorphism from a theorem of Berthelot
\cite[\S2, (2), (2.1), p.~8]{AF25}, which requires divided powers on the
ideal of the special fibre \cite[Tag~07MW]{Stacks}; over a complete discrete
valuation ring this is the condition that the absolute ramification index
$e$ be at most $p-1$
\cite[Introduction, p.~159, and Remark~(2.6)(i), p.~171]{BO83}.
Under this condition that isomorphism is compatible with the isomorphism
\ref{F:BO} of Berthelot and Ogus
\cite[Remarks~(2.3)(i), p.~169, and~(2.6)(i), p.~171]{BO83}, which
is defined for every $e$ and is the one used in
\cite[I.4.6.2, footnote~5, p.~49]{And03}.  The condition holds here: over
$\Qbar$ the curve $y^2=x^3+1$ is isomorphic to the curve $E_\pi$ of
Section~\ref{subsec:goodmodel}, which has good reduction over
$\Z_3[\sqrt{-3}]$, where $e=2=p-1$, and the matrix $\mathbf S$ of that
section is computed with the comparison for $E_\pi$.  Every elliptic curve
over $\Qbar$ with complex multiplication by $\Q(\sqrt{-3})$ is isogenous to
this one, and so defines an isomorphic motive, with the same algebra of
$p$-adic periods.  So Theorem~\ref{thm:Ebody}
contradicts \cite[Example~7.1, p.~26]{AF25}, which states, after
\cite[I.4.6.4]{And03}, that for $\End(E)\otimes\Q=\Q[\sqrt{-3}]$ and a place
above $3$ all the $p$-adic periods of $\End(h^1(E))$ are algebraic numbers.
In particular the discrepancy between the ramified and the unramified case
suggested in \cite[Remark~7.2, p.~27]{AF25} does not occur for this motive.
Theorem~\ref{thm:Ebody} also contradicts the remark after
\cite[Conjecture~I.5.3.10, p.~60]{And03},
drawn from \cite[I.4.6.4]{And03}, that in this case the de Rham
$\Qbar$-structure coincides with the $\Qbar$-structure of
\cite[Proposition~I.5.3.3 and I.5.3.5, p.~57]{And03}: that structure is
stable under the endomorphisms of the reduction.  The step of
\cite[I.4.6.4, p.~51]{And03} that does not hold is the rewriting, ``by the
Ferrero--Greenberg formula'', of a sum of values of Diamond's function $G_3$
weighted by the character $\varepsilon$ of $\Q(\sqrt{-3n})$ as a sum of
values of $\log_3\Gamma_3$ weighted by the symbol $(\frac n\cdot)$.  The two
weights differ by the character $(\frac{-3}\cdot)$; the second sum is zero
for every $n$, by the reflection formula, and for $n=1$ the first sum is not
zero (Section~\ref{subsec:andre} and Lemma~\ref{lem:cong}).  The product
printed in \cite[Example~5.13, p.~18]{AF25} is a number whose Iwasawa
logarithm is the second sum; it is a root of unity for every $n$, and equals
$-1$ at $n=1$.  A
computation indicates that $\log_3r$ is given by the first sum, up to a
rational multiple of $\log_32$ (Remark~\ref{rem:numerical}).
Ancona, Fr\u{a}\c{t}il\u{a} and Vezzani \cite{AFV25} use the matrix of the
comparison between de Rham and crystalline cohomology over a field ramified
above $p$, which they call ramified periods, as an obstruction to the descent
of varieties to a smaller number field.
\end{remark}

\subsection{Reciprocity}

\begin{lemma}\label{lem:recip}
\textup{(a)} $\End^0_F(\bar X)=F$, and likewise for $\bar Y$.
\textup{(b)} $b_\tau b_{c\tau}\in\Qbar^\times$ for every $\tau\in\Sigma_F$.
\end{lemma}

\begin{proof}
(a) Let $\ell\ne p$.  By good reduction, $V_\ell\bar X\cong V_\ell X$, compatibly
with the action of $F$, and $V_\ell X=H_1(X(\C),\Q)\otimes\Q_\ell$ is free of
rank one over $F\otimes\Q_\ell$, since $H_1(X(\C),\Q)$ is an $F$-vector space of
dimension $1$ by the theory of complex multiplication.  An $F$-linear
endomorphism of $\bar X$ acts on $V_\ell\bar X$ commuting with $F\otimes\Q_\ell$,
hence through $F\otimes\Q_\ell$; since $\End^0(\bar X)\otimes\Q_\ell\to\End(V_\ell
\bar X)$ is injective \cite[(1) and the paragraph following it, p.~134]{Tat66}, $\End^0_F(\bar X)$ has dimension at
most $2d$ over $\Q$ and contains $F$.

(b) Let $\lambda_X$, $\lambda_Y$ be polarizations whose Rosati involutions
induce $c$ on $F$, and $u^\dagger=\lambda_X^{-1}u^\vee\lambda_Y$.  Then
$u^\dagger$ is $F$-linear, so $uu^\dagger=y\in\End^0_F(\bar Y)=F$, and $y\ne0$.
By \ref{F:func} and \ref{F:BO},
\[
  b_\tau b_{c\tau}\langle\omega_{X,\tau},\omega_{X,c\tau}\rangle_{\lambda_X}
  =\langle u^*\omega_{Y,\tau},u^*\omega_{Y,c\tau}\rangle_{\lambda_X}
  =\langle\omega_{Y,\tau},(uu^\dagger)^*\omega_{Y,c\tau}\rangle_{\lambda_Y}
  =(c\tau)(y)\,\langle\omega_{Y,\tau},\omega_{Y,c\tau}\rangle_{\lambda_Y}.
\]
Since $\langle ax,x'\rangle=\langle x,\bar ax'\rangle$ for $a\in F$, the pairing of
two eigenlines vanishes unless the labels are $\tau$ and $c\tau$, so by
perfectness $\langle\omega_{X,\tau},\omega_{X,c\tau}\rangle$ and
$\langle\omega_{Y,\tau},\omega_{Y,c\tau}\rangle$ are nonzero; they are algebraic,
being pairings of algebraic classes.  Hence $b_\tau b_{c\tau}$ is a nonzero
algebraic number.
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:Ebody}}{Proof of the coefficient theorem}}

After finite extension, take $X,Y$, their unital field actions,
compatible polarizations and eigenline generators over $E$, and
take the special-fibre map $u$ over its residue field. Put
$A=X\times Y$, of dimension $g=2d$, and let $\mathcal B=\mathcal X$ be the abelian
scheme of $X$, of dimension $b=d$; then $0<b<g$.  The homomorphism
$u_\Gamma=(1,u)\colon\bar X\to\bar A$ is a closed immersion.  Let
$\omega^\vee_{X,\tau}$, $\omega^\vee_{Y,\tau}$ be the dual bases of $\Hone(X)$,
$\Hone(Y)$.  From $u^*\omega_{Y,\tau}=b_\tau\omega_{X,\tau}$ one gets
$(u_\Gamma)_{\mathrm{cris}}\omega^\vee_{X,\tau}=\omega^\vee_{X,\tau}+b_\tau
\omega^\vee_{Y,\tau}$.  Let
\[
  P_\tau=\Qbar\,\omega^\vee_{X,\tau}\oplus\Qbar\,\omega^\vee_{Y,\tau}
  \qquad(\tau\in\Sigma_F),\qquad \Hone(A)\otimes\Qbar=\bigoplus_\tau P_\tau .
\]
Then $W_*=\bigoplus_\tau\ell_\tau$ with $\ell_\tau=\Qpbar(\omega^\vee_{X,\tau}+
b_\tau\omega^\vee_{Y,\tau})\subset P_\tau\otimes\Qpbar$, of dimension $2d$; take
$W=W_*$, so $w=2d$.  The Lie algebra of $V_X$ is spanned by the
$\omega^\vee_{X,\tau}$ with $\tau\notin\Phi$, and likewise for $Y$; therefore
the subspace
\[
  \Lambda=\spn\{\omega^\vee_{X,\tau}:\tau\notin\Phi\cup\Psi\}
\]
of $\Lie V_X$, defined over $E$, satisfies $(u_\Gamma)_{\mathrm{cris}}\Lambda\subset
\Lie V_A$, and $\dim\Lambda=2d-|\Phi\cup\Psi|=d-h$, because
$|\Phi\cup\Psi|=d+|\Psi\smallsetminus\Phi|=d+h$.  So $1\le h\le b$.

The Pl\"ucker composite of
$\prod_\tau\mathbb P(P_\tau)\to\Gr_{2d}(\Hone(A))$,
$(\ell_\tau)\mapsto\bigoplus_\tau\ell_\tau$, is the Segre embedding
in the coordinate subspace with one exterior factor from each
$P_\tau$. Thus the map is a closed immersion and identifies $Z$
with the closure $Z_1$ of the tuple in the product. In coordinates
$[X_\tau:Y_\tau]$ with $x_\tau=Y_\tau/X_\tau$ this gives
$t=\trdeg_{\Qbar}\Qbar(b_\tau:\tau\in\Sigma_F)$. By
Lemma~\ref{lem:recip}, $\kappa_\tau=b_\tau b_{c\tau}\in\Qbar^\times$,
so $Y_\tau Y_{c\tau}=\kappa_\tau X_\tau X_{c\tau}$ on $Z_1$.
Each pair is therefore either finite and nonzero or consists of
$0$ and $\infty$ in one of the two orders.

\begin{lemma}\label{lem:hyp1E}
Hypothesis \eqref{eq:hyp1} of Theorem~\ref{thm:zero} holds at every geometric
point of $Z$, with $w=g=2d$.
\end{lemma}

\begin{proof}
The condition $\dim\pi_Q(W_z)\ge a$ for a given quotient $Q$ is open on $Z$, so
its failure locus is closed and defined over $\Qbar$; since $Z$ is irreducible
and defined over $\Qbar$ it suffices to prove the condition at $\Qbar$-points.
Let $z\in Z(\Qbar)$, $W_z=\bigoplus_\tau\ell_\tau$ with $\ell_\tau\subset
P_\tau$ lines with coordinates $x_\tau$ as above, and let $A_{\Qbar}\to Q$ be a
quotient of dimension $a$. Let $C=(\ker(A\to Q))^0$ be its connected
kernel, an abelian subvariety of dimension $2d-a$. The induced
isogeny $A/C\to Q$ gives an isomorphism on rational homology.

\emph{A Betti frame.}  The comparison isomorphism over $\C$ between the de Rham
and Betti realizations of $A$ commutes with the action of $\End^0(A_{\Qbar})$.
The linear equations expressing this commutation have a complex solution that is
invertible, hence a $\Qbar$-solution that is invertible: the space of solutions
is defined over $\Qbar$, its $\Qbar$-points are Zariski dense, and the
condition of invertibility is a nonempty open condition.  We thus identify
$\Hone(A)\otimes\Qbar=\mathrm H^B_1(A)\otimes_\Q\Qbar$, compatibly with
$\End^0(A_{\Qbar})$.  Under it, the subspace $\Hone(C)$ becomes
$N_B\otimes\Qbar$ with $N_B$ the Betti homology of $C$, because the abelian
subvariety $C$ is the image of an idempotent of $\End^0(A_{\Qbar})$.  Let $J$ be
the conjugation of the coefficients on $\mathrm H_1^B(A)\otimes\Qbar$, with
respect to the embedding $\Qbar\subset\C$; it is an antilinear involution that
fixes $\mathrm H^B_1(A)$ and preserves every subspace of the form
$N_B\otimes\Qbar$.  It maps $P_\tau$ to $P_{c\tau}$: for $a\in F$, the
endomorphism $\iota(a)$ acts on $\mathrm H^B_1$ by a rational matrix, so if
$\iota(a)y=\tau(a)y$ then $\iota(a)Jy=\overline{\tau(a)}Jy=(c\tau)(a)Jy$; and it
preserves the decomposition $\Hone(X)\oplus\Hone(Y)$.

\emph{The torus.}  Let $T$ be the Mumford--Tate torus of $A$, a torus over $\Q$ that
acts on $\mathrm H^B_1(A)\otimes\Qbar$ commuting with $\End^0(A_{\Qbar})$ and
preserving every Betti subobject $N_B\otimes\Qbar$.  It acts on $\omega^\vee_{X,\tau}$
and $\omega^\vee_{Y,\tau}$ through characters $\chi_{X,\tau}$, $\chi_{Y,\tau}$
of $T$.  We claim $\chi_{X,\tau}\ne\chi_{Y,\tau}$ for every $\tau$.  The torus is
generated by the conjugates of the Hodge cocharacter. With the
cohomological convention of Section~\ref{sec:CM}, the pairings
of $\chi_{X,\tau}$ and $\chi_{Y,\tau}$ on homology with
$\gamma^{-1}\mu$ are $-\mathbf1_\Phi(\gamma\tau)$ and
$-\mathbf1_\Psi(\gamma\tau)$, respectively, by duality.
Transitivity on $\Sigma_F$ and $\Phi\ne\Psi$ separate the two
characters.

\emph{Choice of $a_T\in T(\Qbar)$.}  Write the line $J\ell_{c\tau}\subset P_\tau$ as
$[\omega^\vee_{X,\tau}+x'_\tau\omega^\vee_{Y,\tau}]$, in the same coordinates.
If $x_\tau$ and $x_{c\tau}$ are in $\Qbar^\times$ then $x'_\tau\in\Qbar^\times$ too
(it is $\bar x_{c\tau}$ times a nonzero constant), and for $a_T\in T(\Qbar)$ one has
$\ell_\tau=a_TJ\ell_{c\tau}$ if and only if $x_\tau=x'_\tau\chi_{Y,\tau}(a_T)/
\chi_{X,\tau}(a_T)$, which for a nontrivial character
$\chi_{Y,\tau}\chi_{X,\tau}^{-1}$ is a proper closed condition on $a_T$.  If one of
$x_\tau,x_{c\tau}$ is $0$ and the other $\infty$, then $\ell_\tau$ is one of the
two coordinate lines of $P_\tau$ and $J\ell_{c\tau}$ is the other, for every $a_T$.
Since $T(\Qbar)$ is not covered by finitely many proper closed subsets, there
is $a_T\in T(\Qbar)$ with $\ell_\tau\ne a_TJ\ell_{c\tau}$ for all $\tau$, and then
\[
  W_z+a_TJW_z=\bigoplus_\tau\bigl(\ell_\tau+a_TJ\ell_{c\tau}\bigr)=\Hone(A)\otimes\Qbar .
\]

\emph{The rank count.}  Let $N=\Hone(C)\otimes\Qbar$.  Then $a_TJN=N$, and $a_TJ$ is a
bijection that maps $\Qbar$-subspaces to $\Qbar$-subspaces of the same
dimension; hence $\dim(a_TJW_z+N)=\dim(W_z+N)$, that is,
$\dim\pi_Q(a_TJW_z)=\dim\pi_Q(W_z)$.  Since $\pi_Q(W_z)+\pi_Q(a_TJW_z)=\pi_Q(\Hone(A))$ has
dimension $2a$, we get $2\dim\pi_Q(W_z)\ge2a$.  So $\dim\pi_Q(W_z)\ge a=wa/g$,
which is \eqref{eq:hyp1}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:Ebody}]
By Lemma~\ref{lem:hyp1E}, Theorem~\ref{thm:zero} applies with $g=2d$, $b=d$,
$w=2d$ and the integer $h$ above, and gives
$t\,h\ge2d\,(1-\tfrac12)=d$.  Since $t=\trdeg_{\Qbar}\Qbar(b_\tau:\tau\in
\Sigma_F)$, this is the assertion.
\end{proof}

\subsection{Elliptic curves with complex multiplication}
\label{subsec:quadratic}

In the following corollary the letter $d$ denotes an endomorphism, as in
\cite[Example~5.13]{AF25}; the field $F$ has degree $2$.

\begin{corollary}\label{cor:quadratic}
Let $F$ be an imaginary quadratic field and $X$ an elliptic curve over a
number field $E\subset\Qbar$, with good reduction $\bar X$ at the place
induced by $\Qbar\subset\Qpbar$, such that the ring $\End(X)$ of
endomorphisms of $X$ over $E$ satisfies $\End(X)\otimes\Q=F$.  Let
$\psi\in\End(X)\smallsetminus\Z$ with $\psi^2\in\Z$, let
$\omega_+,\omega_-\in H^1_{\mathrm{dR}}(X/E)$ be eigenvectors of $\psi^*$ for
its two eigenvalues, and let $d$ be a nonzero element of
$\End(\bar X_{\Fpbar})\otimes\Q$ with $d\bar\psi=-\bar\psi d$, where
$\bar\psi$ is the reduction of $\psi$.  Then $d^*\omega_+=\alpha\,\omega_-$
for some $\alpha\in\Qpbar^\times$, where $d^*$ acts on
$H^1_{\mathrm{dR}}(X/E)\otimes_E\Qpbar$ through \ref{F:BO}, and $\alpha$ is
transcendental.  No condition on the ramification of $p$ in $F$ is
assumed; in particular this holds for $F=\Q(\sqrt{-3})$ and $p=3$.
\end{corollary}

Such endomorphisms $d$ exist when $\bar X$ is supersingular, which is the
case when $p$ ramifies in $F$ \cite[Example~5.13, p.~17]{AF25}.

\begin{proof}
Let $c$ be the nontrivial automorphism of $F$.  As $\psi\notin\Q$ and
$\psi^2\in\Q$, we have $F=\Q\oplus\Q\psi$ and $c(\psi)=-\psi$.  Let
$\iota\colon F\to\End^0(X)$ be the given identification and
$\iota'=\iota\circ c$.  The line $\Fil^1H^1_{\mathrm{dR}}(X/E)$ is stable
under $F$; this embeds $F$ in $E$, and the line is the eigenline
$\ell_{\tau_0}(X)$ of $\iota$ for one
embedding $\tau_0$ of $F$.  So $(X,\iota)$ is an $F$-CM abelian variety of
type $\Phi=\{\tau_0\}$ in the sense of Definition~\ref{def:Fabvar}.  For
$\iota'$ the eigenline of $\tau$ is $\ell_{c\tau}(X)$, because
$\iota'(a)^*=\iota(c(a))^*$ acts on $\ell_{c\tau}(X)$ by
$(c\tau)(c(a))=\tau(a)$.  So $(X,\iota')$ is an $F$-CM abelian variety of
type $\Psi=\{c\tau_0\}\ne\Phi$, and $|\Phi\smallsetminus\Psi|=1$.

Choose an integer $N\ge1$ such that $u=Nd$ is an endomorphism of
$\bar X_{\Fpbar}$; it is defined over a finite field, and it is an isogeny,
being a nonzero endomorphism of an elliptic curve.  The condition
$u\,\bar\iota(a)=\bar\iota(c(a))\,u$ is $\Q$-linear in $a\in F$, and it
holds for $a=1$ and, by hypothesis, for $a=\psi$.  So it holds for every
$a\in F$: the isogeny $u$ is $F$-linear from the reduction of $(X,\iota)$ to
the reduction of $Y=(X,\iota')$.  The canonical principal polarization of
$X$ has a Rosati involution that induces $c$ on $F$ for both actions, as
Lemma~\ref{lem:recip} requires.

Let $\lambda$ be the eigenvalue of $\psi^*$ on $\omega_+$, so that
$\psi^*\omega_-=-\lambda\,\omega_-$, and let $\tau_\pm$ be the embedding of
$F$ with $\tau_\pm(\psi)=\pm\lambda$.  Then $\omega_\pm$ generates
$\ell_{\tau_\pm}(X)$ for $\iota$ and $\ell_{\tau_\mp}(X)$ for $\iota'$.  Take
$\omega_{X,\tau_\pm}=\omega_\pm$ and $\omega_{Y,\tau_\pm}=\omega_\mp$.  The
relations $u^*\omega_{Y,\tau}=b_\tau\omega_{X,\tau}$ of
Section~\ref{sec:E} then read
\[
  u^*\omega_+=b_{\tau_-}\omega_-,\qquad u^*\omega_-=b_{\tau_+}\omega_+,
\]
with $b_{\tau_\pm}\in\Qpbar^\times$.  So $d^*\omega_+=\alpha\,\omega_-$ with
$\alpha=b_{\tau_-}/N\ne0$.  By Theorem~\ref{thm:Ebody}, in which the two
integers $d$ and $h$ are now both equal to $1$, the field
$\Qbar(b_{\tau_+},b_{\tau_-})$ has transcendence degree at least $1$ over
$\Qbar$.  By Lemma~\ref{lem:recip}(b), $b_{\tau_+}b_{\tau_-}\in\Qbar^\times$.
Hence $b_{\tau_-}$ is transcendental, and so is $\alpha$.
\end{proof}

\section{CM motives: special lines, the period symbol and the homogeneous space}
\label{sec:CM}

In this section $K\subset\Qbar$ is a Galois CM field, unramified at $p$, with
$G=\Gal(K/\Q)$, $|G|=2d$, complex conjugation $c$, Frobenius $s$ and
$D=\langle s\rangle$ as in the introduction, $k=\Qbar$, $\Om=\Qpbar$,
$\cP=\Om^\times/k^\times$, and $\sigma$, $\Fs$ as in Section~\ref{sec:conv}.
Theorem~\ref{thm:H} of Section~\ref{subsec:AF} is used throughout this
section and the next; the category $\cC_K$ is defined by means of it.  The letter
$W$, which in Sections~\ref{sec:zero} and~\ref{sec:E} denoted a subspace of
$\Hone(A)\otimes\Qpbar$, denotes from Definition~\ref{def:Hodge} on the space
defined there.

\subsection{\texorpdfstring{The category $\cC_K$}{The category of CM motives}}

\begin{definition}\label{def:CK}
A \emph{$K$-split CM abelian variety} is an abelian variety $A$ over $\Qbar$,
with good reduction at the prime determined by $\Qbar\subset\Qpbar$, that is
isogenous to a product of simple abelian varieties $A_i$ with $\End^0(A_i)$ a CM
field of degree $2\dim A_i$ that is isomorphic to a subfield of $K$.  By
Theorem~\ref{thm:H} of Section~\ref{subsec:AF}, the
category $\cC_K$ is the full Tannakian subcategory of the category of motives
over $\Qbar$ with rational coefficients and good reduction, in the framework of
Section~\ref{subsec:AF}, generated by the motives $h^1(A)$ of the $K$-split CM
abelian varieties $A$ and by the Tate object.
\end{definition}

We write $\cC_K\otimes k$ for the category with coefficients in $k$.  It is
semisimple and Tannakian; its objects of rank one are called \emph{lines}.  The
category $\cC_K$ is defined over $\Q$, so $\Gal(k/\Q)$ acts on the isomorphism
classes of lines.  The following consequence of the theorem of OpenAI on Hodge
classes on CM abelian varieties \cite[Theorem~1.1]{OAI26c} (Section~\ref{sec:inputs}, (C1))
identifies the Tannakian groups.

\begin{proposition}\label{prop:torus}
Take one representative of each simple isogeny type in
Definition~\ref{def:CK}, let $A_*$ be their product and let $T$
be its Mumford--Tate group. Then $T$ is a torus over $\Q$ split
by $K$ and is the Betti Tannakian group of $\cC_K$. For every
$M\in\cC_K$, $G_{\mathrm{dR}}(M)$ is a quotient torus $T_M$ of
$T_k$ and $G_{\mathrm{crys}}(M)$ is a diagonalizable subgroup.
\end{proposition}

\begin{proof}
There are finitely many subfields of $K$ and finitely many CM
types on each. A CM field and type determine the rational Hodge
structure on the rank-one module over that field, hence the
isogeny class over $k$ by the CM classification and descent
\cite[Propositions~3.12--3.13, Corollary~7.10]{Mil20}. Thus $A_*$ is finite and generates the indicated
category, including the Tate line by polarization. An imprimitive
type contributes powers of its primitive factor up to isogeny.
The Mumford--Tate group $T$
lies in the product of the restriction-of-scalars tori of the
simple factors, so is a torus split by $K$.

Using polarizations for duals, a rational Hodge tensor of type
$(0,0)$ becomes a rational Hodge class on a finite power of $A_*$
by K\"unneth and a Tate twist, component by component.
By \cite[Theorem~1.1]{OAI26c} it is the class of a rational cycle
over $\C$. Spread its finitely many components to flat families
over one smooth geometrically connected finite type $k$-base,
shrinking around the generic point. In the constant smooth
proper family the Betti classes are locally constant, hence
constant on the connected complex base. Specialize at a $k$-point
and apply the algebraic K\"unneth projectors. Thus the rational
Hodge tensors are algebraic over $k$, and the converse holds by
the Hodge type of cycle classes. Their stabilizer is $T$.
The tensor isomorphisms between the Betti and de Rham fibre
functors over $k$ form a torsor of finite type, nonempty by
comparison over $\C$. Since $k$ is algebraically closed, choose
a $k$-point of this torsor. Thus the group
on $M$ is the image of $T_k$, and the closed inclusion of
\cite[Theorem~4.4]{AF25} gives the last assertion.
\end{proof}

The simple objects of $\langle M\rangle\otimes k$ are the lines $\ell_\chi$ attached to
the characters $\chi$ of $T_M$.  Let $\mu\colon\mathbb G_{m,\C}\to T_\C$ be the
Hodge cocharacter ($z$ acts on $H^{p,q}$ by $z^p$).  The group $G$ acts on $X^*(T)$
through the Galois action, which factors through $G$ since $T$ is split over $K$;
for the line $\ell_{A,E,\chi}$ of \cite[Definition~7.1]{Bak26} (the eigenline of the
commutative algebra $E\subset\End^0(A)$ for $\chi\colon E\to K$) one has
$g\ell_{A,E,\chi}=\ell_{A,E,g\chi}$.

\begin{definition}\label{def:Hodge}
For a character $\chi$ of $T$ of weight $w$ the \emph{Hodge function} is
$v_\chi(g)=\langle g\chi,\mu\rangle-w/2$, $g\in G$.  Let
$U=\{v\colon G\to\Q:\ v(cg)=-v(g)\}$, of dimension $d$.  For $t\in G$ put
$(\lambda_tv)(g)=v(t^{-1}g)$, $(\rho_tv)(g)=v(gt)$; both preserve $U$ ($c$ is
central) and commute.  Let $P_D=|D|^{-1}\sum_{t\in D}\lambda_t$ and
\[
  W=\ker(P_D|_U)=\Bigl\{v\in U:\ \sum_{t\in D}v(tg)=0\ \text{for all }g\in G\Bigr\}.
\]
\end{definition}

For $\ell_{A,E,\chi}$ the function $v_\chi$ is the Hodge vector $h(g\chi)-\frac12$
of \cite[Definition~7.1]{Bak26}.  It is additive in $\chi$, changes sign under duality,
and is odd, since complex conjugation exchanges $H^{p,q}$ and $H^{q,p}$.  Every line
of $\cC_K\otimes k$ is a tensor product of integral powers of lines
$\ell_{A,E,\chi}$ and of the Tate object, since the weights of a faithful
representation generate $X^*(T)$.

\begin{lemma}\label{lem:Hinj}
If $\chi$ has weight $0$ and $v_\chi=0$, then $\chi=1$.  Hence two lines of weight $0$
with the same Hodge function are isomorphic.
\end{lemma}

\begin{proof}
For weight $0$, $v_\chi(g)=\langle\chi,g^{-1}\mu\rangle$.  If these all vanish, $\chi$
is trivial on the images of the Galois conjugates of $\mu$, which generate $T$.
\end{proof}

For $M\in\cC_K$ let $\mathcal X(M)\subset U$ be the $\Q$-span of the Hodge functions
of weight-zero characters of $T_M$, and $\mathcal L(M)=\mathcal X(M)\cap W$.  Since
$v_\chi(gt)=v_{t\chi}(g)$ and the set of characters of $T_M$ is Galois stable,
$\mathcal X(M)$ and $\mathcal L(M)$ are stable under every $\rho_t$.

\subsection{Special lines and slopes}

A line $\ell$ of $\langle M\rangle\otimes k$ is \emph{special} if
$Z_p(\mathrm{sp}\,\ell)\ne0$.  Then $\mathrm{sp}\,\ell\cong\mathbf 1$, so $\ell$ has
weight $0$ and $Z_p(\mathrm{sp}\,\ell)$ is a $k$-line.  Tensor products and duals of
special lines are special.  We use \cite[Definition~5.1 and Remark~5.2, p.~14]{AF25}.
By Theorem~\ref{thm:H}\textup{(b)}, the images of a $k$-basis of special classes
are linearly independent over $\Om$ in the crystalline realization.  Equivalently,
\begin{enumerate}[label=(AF),leftmargin=*]
\item The map $Z_p(\mathrm{sp}\,N)\otimes_k\Om\to R_{\mathrm{crys}}(\mathrm{sp}\,N)$
  is injective for $N\in\langle M\rangle$.
\end{enumerate}
So two nonzero special vectors on a special line differ by a factor in $k^\times$.

\begin{definition}\label{def:theta}
For a special line $\ell$ choose an algebraic generator $e$ of $R_{\mathrm{dR}}(\ell)$
and a nonzero special vector $x=\vartheta e$, $\vartheta\in\Om^\times$.  Put
$\theta(\ell)=[\vartheta]\in\cP$; it does not depend on the choices.
\end{definition}

Special vectors are multiplicative, so $\theta(\ell\otimes\ell')=\theta(\ell)+
\theta(\ell')$ and $\theta(\ell^\vee)=-\theta(\ell)$.  An isomorphism of lines
preserves special vectors and algebraic generators up to $k^\times$, so isomorphic
special lines have the same $\theta$.  By Lemma~\ref{lem:Hinj}:

\begin{lemma}\label{lem:thetavalue}
Special lines with the same Hodge function have the same $\theta$.
\end{lemma}

Let $\mathcal S\subset U$ be the set of Hodge functions of special lines of
$\cC_K\otimes k$; it is a group, and $\theta$ defines a homomorphism $\mathcal S\to
\cP$, extended uniquely to a $\Q$-linear map on $\Q\mathcal S$ since $\cP$ is a
$\Q$-vector space.

Represent a line $\ell$ of character $\chi$ by an ordered tensor
of CM eigenlines, their duals and Tate lines, as above. Write $P$
for the product of the eigenprojectors in the corresponding full
tensor $T'$ of first cohomologies, duals and twists. Thus $P$ is
defined with coefficients in $K$ and has rank one. For $g\in G$
let $P_g$ denote coefficient conjugation of this projector by $g$,
keeping the rational endomorphisms fixed. Its image represents
$g\ell$. On the crystalline side Frobenius sends the image of
$P_g$ to that of $P_{sg}$ by semilinearity and \ref{F:func}. See also
\cite[Lemma~7.2(b)]{Bak26} for a single eigenline.
These assertions concern chosen projectors. There is no prescribed
permutation of arbitrary embeddings of isomorphic lines.

\begin{lemma}\label{lem:slope}
Let $\ell$ have weight $w$ and Hodge function $v$, represented in $T'$ by
the projectors $P_g$ as above.  Put $o=|D|$, and for $g\in G$ let
\[
 \lambda_g=\frac1o\sum_{t\in D}\bigl(v(tg)+w/2\bigr)
\]
be the mean over the orbit $Dg$ of the Hodge indices of the positions
$s^jg\ell$, $0\le j<o$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item In the crystalline realization of $T'$, the sum of the images of the
  distinct projectors among the $P_{s^jg}$, $0\le j<o$, is stable under
  Frobenius and isoclinic of slope $\lambda_g$.
\item The labelled orbit sum, in which all $o$ positions are kept even if
  projectors repeat, has a Frobenius-stable realization in $(T')^{\oplus o}$:
  the subspace $\mathbf D_g$ constructed in the proof.  It is isoclinic of
  slope $\lambda_g$.
\item If $\ell$ is special, then $w=0$ and $\sum_{t\in D}v(tg)=0$ for every
  $g$. In particular $\mathcal S\subset W$.
\end{enumerate}
\end{lemma}

Parts (a) and (b) are statements about the filtered Frobenius modules of the
first cohomologies of the abelian varieties and about their eigenprojectors.
They do not use Theorem~\ref{thm:H}, which enters in (c) through \textup{(AF)}.

\begin{proof}
Choose a common number field for the good models and all actions,
containing $K$. Write $E_v$ for its completion, $\mathbb F_{p^f}$
for the residue field and $K_0=W(\mathbb F_{p^f})[1/p]$. The
completion of $K$ at the chosen place is unramified of degree $o$,
so lies in $K_0$ and $o\mid f$. The CM projectors thus split each
crystalline factor over $K_0$. After extension to $E_v$ they split
its filtration by \ref{F:BO}. The ordered tensor positions are
orthogonal projector summands, even when their characters agree.
Taking duals negates filtration indices and $\Q(1)$ has index and
slope $-1$. In particular the index of the position $P_{s^jg}$
is $\langle s^jg\chi,\mu\rangle=v(s^jg)+w/2$.

For clarity one can keep all $o$ labels even if the tuple of
projectors repeats. Choose a primitive element $\alpha$ of the
unramified degree-$o$ extension of $\Q_p$ inside $K_0$ and let
$u_j=(1,\phi_0^j\alpha,\ldots,(\phi_0^j\alpha)^{o-1})^t$,
where $\phi_0$ is the Witt Frobenius. These vectors form a basis
by Vandermonde and $\phi_0u_j=u_{j+1}$ with indices modulo $o$.
In the crystalline realization of $(T')^{\oplus o}$ take
\[
 \mathbf D_g=\bigoplus_{j=0}^{o-1}
     (\im P_{s^jg})\otimes K_0u_j .
\]
Both this sum and its complement, formed with all other projector
positions in each $u_j$ copy, are $\phi$-stable and split the
filtration over $E_v$. In $T'$ alone the same construction without
the $u_j$ uses the least period of the projector tuple, which
divides $o$. The displayed average repeats each such position
equally often.

The entire filtered module is admissible by the good-reduction
comparison \cite[Theorem~1.1 and the preceding discussion, p.~324]{Tsu02}
and stability under direct sums, tensor products, duals and Tate
twists \cite[\S5.3.3, Theorem~5.3.5(ii) and
Proposition~5.4.1(ii)]{Fon94}. The filtered direct factors are
admissible and hence weakly admissible
\cite[Theorem~5.3.5(ii) and Proposition~5.4.2(i)]{Fon94}. With $v_p(p)=1$ use
$t_N=f^{-1}v_p(\det\phi^f)$ and
$t_H=\sum_i i\dim\operatorname{gr}^i$. The inequalities
$t_H\le t_N$ for the orbit and its complement are equalities by
additivity and equality for their sum. In a cyclic choice of
basis of the $m'$ positions write $\phi e_j=a_je_{j+1}$.
Since $m'\mid f$ and $\phi_0$ preserves valuations, every
$\phi^f$ multiplier has valuation
$(f/m')\sum_jv_p(a_j)$. Hence all slopes coincide, and each is
$t_H/m'$, the asserted mean in both realizations.

For a special line transport a nonzero special vector to the
chosen tensor representative. It has weight zero by purity.
For each $g$ extend $g$ to $k$ and conjugate the coefficients of
the projector and of the vector in the rational space of cycle
classes before realization. The new vector is nonzero, lies in
the conjugated projector and has nonzero crystalline realization
by \textup{(AF)}. The cycles involved are defined over finite
fields. In weight zero their classes, with the indicated Tate
twists, are fixed by a common power of crystalline Frobenius:
on a codimension-$r$ class defined over $\mathbb F_{p^a}$ the
$a$-th power acts by $p^{ar}$ before the twist. Enlarge the power
to a multiple of $f$ fixing also the finitely many algebraic
coefficients under $\sigma$, possible since each has finite orbit.
Then $\Fs$ to this power fixes the realized vector. On the
corresponding projector line write it as a nonzero scalar times
a $K_0$-basis vector. Comparing valuations, the scalar and its
$\sigma$-conjugate have equal valuation, so the multiplier of the
basis vector has valuation zero. Thus the common slope is zero
for this $g$, proving the claim for all $g$.
\end{proof}

\subsection{Arrows}

Call CM types $\Phi,\Psi$ of $K$ \emph{balanced} if $|\Phi\cap Dg|=|\Psi\cap Dg|$ for
all $g\in G$.  For $a\in G$ put $\epsilon_a=\mathbf 1_a-\mathbf 1_{ca}\in U$.

\begin{lemma}\label{lem:arrow}
Let $\Phi,\Psi$ be balanced CM types of $K$, and $(U_1,\iota_1)$, $(V_1,\iota_2)$
$K$-CM abelian varieties of types $\Phi$, $\Psi$ over a number field with good
reduction (Definition~\ref{def:Fabvar}).  After a finite extension there is a
$K$-linear isogeny $\psi\colon\bar U_1\to\bar V_1$.  For each $\tau\in G$ the line
$\ell_{\psi,\tau}=\ell_\tau(U_1)\otimes\ell_\tau(V_1)^\vee$ is special, with special
vector the $\tau$-component of $\psi^*\in\Hom(H^1(\bar V_1),H^1(\bar U_1))$, and
\[
  v_{\ell_{\psi,\tau}}=\rho_\tau(\mathbf 1_\Phi-\mathbf 1_\Psi),\qquad
  \theta(\ell_{\psi,\tau})=[b_\tau],\quad\text{where }\psi^*\omega_{V_1,\tau}=b_\tau
  \omega_{U_1,\tau}.
\]
\end{lemma}

\begin{proof}
Take a common residue field of size $q=p^f$ over which both
reductions and all actions are defined, with $|D|\mid f$. The
$q$-Frobenii $\pi_{U_1},\pi_{V_1}$ centralize $K$, so belong to
$K$ by the one-variety centralizer calculation in the proof of
Lemma~\ref{lem:recip}(a), using the rank-one Tate module and
faithfulness with $F=K$. On the label $g$ of $U_1$,
$\phi^f=\pi_{U_1}^*$ acts by $g(\pi_{U_1})$. Applying
Lemma~\ref{lem:slope}(a) in weight one to the identity
label and its conjugates gives
\[
 v_p(g(\pi_{U_1}))=f|\Phi\cap Dg|/|D|,\qquad
 v_p(g(\pi_{V_1}))=f|\Psi\cap Dg|/|D|.
\]
Balance gives equality at every prime over $p$. Both Weil
numbers are units away from $p$ since each is integral with
product with its conjugate $q$. Their ratio has absolute value
one at every complex embedding and is an algebraic unit, hence
a root of unity by Kronecker. Extend the finite field to make
the Frobenii equal. For $\ell\ne p$ the two rank-one
$K\otimes\Q_\ell$ Tate modules are then isomorphic compatibly
with Frobenius. By \cite[Main Theorem, p.~134]{Tat66} the isomorphism is
in the scalar extension of the rational Hom space. Imposing
commutation with a rational basis of $K$ commutes with scalar
extension, so there is a nonzero rational $K$-linear map $\psi$.
For the compatible polarizations $\psi^\dagger\psi$ is in $K$
and is nonzero by Rosati positivity. Its inverse gives a left
inverse up to isogeny, and dimensions agree. Clear denominators
to obtain the required isogeny.

Project the special graph class $\psi^*$ by composing on the
left with the $\tau$-projector of $U_1$ and on the right with
that of $V_1$. These are algebraic correspondences with
coefficients in $K$. The resulting nonzero special vector is
$b_\tau\omega_{U_1,\tau}\otimes\omega_{V_1,\tau}^\vee$.
The Hodge function is
$g\mapsto(\mathbf1_\Phi-\mathbf1_\Psi)(g\tau)$, as asserted.
\end{proof}

\begin{lemma}\label{lem:Wspan}
(a) If $c\in D$, then $W=U$, of dimension $d$.  If $c\notin D$ and $D\ne1$, then
$\dim W=d-d/|D|$.  If $D=1$, then $W=0$.

(b) Let $\mathcal A\subset U$ be the set of functions $\rho_\tau(\mathbf 1_\Phi-
\mathbf 1_\Psi)$, $\tau\in G$, for: the pairs of CM types differing at exactly one pair
$\{a,ca\}$ ($\Phi\ni a$, $\Psi=(\Phi\smallsetminus\{a\})\cup\{ca\}$) if $c\in D$; the
pairs $\Phi=\Phi_0\cup\{a,csa\}$, $\Psi=\Phi_0\cup\{sa,ca\}$ ($a\in G$, $\Phi_0$ with one
element of each remaining pair $\{g,cg\}$) if $c\notin D$ and $D\ne1$.  These pairs are
balanced, $\mathcal A\subset\mathcal S$ and $\Q\mathcal A=W$.
\end{lemma}

\begin{proof}
If $c\in D$ the terms $v(tg)$ and $v(ctg)=-v(tg)$ cancel in $\sum_{t\in D}v(tg)$, so
$W=U$; the pairs differing at one pair are balanced since $a,ca$ lie in the same orbit under left multiplication by $D$,
with $\mathbf 1_\Phi-\mathbf 1_\Psi=\epsilon_a$, and $\rho_\tau\epsilon_a=\epsilon_{a\tau^{-1}}$
span $U$.

If $c\notin D$, the cosets $Dg$, $cDg$ are distinct; an odd $v$ is determined by its values
on one coset of each pair, and $P_Dv=0$ says that the sum over that coset vanishes; so
$\dim W=(d/|D|)(|D|-1)$.  If $D=1$, $W=0$.  Otherwise $a,ca,sa,csa$ are distinct ($s\ne1$,
$c\ne s$), $\Phi,\Psi$ are CM types, balanced since on $Da$ each contains exactly one of
$a,sa$ and on $cDa$ one of $ca,csa$, and $\mathbf 1_\Phi-\mathbf 1_\Psi=\epsilon_a-
\epsilon_{sa}\in W$.  We have $\rho_\tau(\epsilon_a-\epsilon_{sa})=\epsilon_{a\tau^{-1}}-
\epsilon_{sa\tau^{-1}}$, and for the coset $Dg=\{g,sg,\dots\}$ the differences
$\epsilon_{s^jg}-\epsilon_{s^{j+1}g}$ span, by telescoping, the functions on $Dg\cup cDg$
with zero sum on $Dg$.  So $\Q\mathcal A=W$.  Finally $\mathcal A\subset\mathcal S$ by
Lemma~\ref{lem:arrow}.
\end{proof}

\subsection{The period symbol}

By Lemmas~\ref{lem:slope} and~\ref{lem:Wspan}, $\Q\mathcal S=W$, so
$\theta\colon W\to\cP$ is a $\Q$-linear map with $\theta(v_\ell)=\theta(\ell)$ for every
special line.  For a subspace $B\subset W$ with basis $w_1,\dots,w_m$ choose
$b_i\in\Om^\times$ with $[b_i]=\theta(w_i)$ and put
\[
  r(B)=\trdeg_kk(b_1,\dots,b_m).
\]
Changing the $b_i$ by $k^\times$, the basis, or taking rational powers changes the field only up
to algebraic extension, so $r(B)$ is well defined and $r(B)\le\dim B$.  Also $r(B)\le
r(B')$ for $B\subset B'$, and if $r(B')=\dim B'$ then $r(B)=\dim B$ for every
$B\subset B'$ (extend a basis).

\begin{lemma}\label{lem:equiv}
For $v\in W$, $\sigma\theta(v)=\theta(\lambda_s\rho_sv)$.  Hence $r(\lambda_s\rho_sB)=
r(B)$ for every subspace $B\subset W$.
\end{lemma}

\begin{proof}
$W$ is stable under $\lambda_s\rho_s$ since $s\in D$ and $D$ is abelian.  Both sides are
linear, so take $v=\rho_\tau(\mathbf 1_\Phi-\mathbf 1_\Psi)$ for an arrow of
Lemma~\ref{lem:arrow}.  Transport by $\sigma$ (Section~\ref{subsec:cris}): the conjugates
$U_1^\sigma,V_1^\sigma$ with transported actions have types $s\Phi$, $s\Psi$ in the
twisted labelling, $\psi^\sigma$ is a $K$-linear isogeny of special fibres, and since
$\sigma^*$ commutes with pull-back by homomorphisms of special fibres and preserves
algebraic vectors, $\psi^\sigma$ has coefficient $\sigma(b_\tau)$ on the algebraic
generators $\sigma^*\omega_{U_1,\tau}$, $\sigma^*\omega_{V_1,\tau}$ of the eigenlines for
$s\tau$. Thus $\theta(\ell_{\psi^\sigma,s\tau})=[\sigma b_\tau]
=\sigma\theta(v)$ by Section~\ref{subsec:cris}; compare
\cite[\S3.3, the sentence containing (3.2)]{Bak26}.
The transported Hodge function at $g$ is
\[
 (\mathbf 1_{s\Phi}-\mathbf 1_{s\Psi})(gs\tau)
 =(\mathbf 1_\Phi-\mathbf 1_\Psi)(s^{-1}gs\tau)
 =v(s^{-1}gs)=(\lambda_s\rho_sv)(g).
\]
Compare the proof of \cite[Lemma~7.4]{Bak26} for the Frobenius symbol.
Since $\sigma(k)=k$, transcendence degrees over $k$ are preserved.
\end{proof}

\subsection{Unramifiedness}
\label{subsec:unram}

Unramifiedness of $K$ at $p$ makes $D=\langle s\rangle$ the
decomposition group. The embeddings over each prime form an
orbit $Dg$ under left multiplication. The CM projectors split
over a finite unramified field, Frobenius shifts their labels
by $s$ \cite[Lemma~7.2(b)]{Bak26}, and their orbit slope is the mean of the Hodge indices
on $Dg$. The exchanges in Lemma~\ref{lem:Wspan} balance on these
orbits, and the chosen $\sigma$ gives the action
$\lambda_s\rho_s$ in Lemma~\ref{lem:equiv}. The field of
definition of the varieties may be ramified over $\Q_p$.
For the specialization formula on characters as sums over decomposition-group
orbits, see Milne \cite[Appendix~A(d), p.~23]{Mil22}. Inversion takes
our left orbit $Dg$ to the coset $g^{-1}D$ in Milne's convention.

\subsection{The homogeneous space of a CM motive}

\begin{proposition}\label{prop:A}
Let $M\in\cC_K$.  Then $M$ is unramified above $p$, $\cH_M$ is irreducible, and
\[
  \dim\cH_M=\dim\mathcal L(M),\qquad\trdeg_k\sP_p(\langle M\rangle)=r(\mathcal L(M)).
\]
\end{proposition}

\begin{proof}
\emph{Unramified.} Let $N\in\langle M\rangle$ be CM in the sense
of \cite[Definition~7.4]{AF25}. Work in the rational Betti
realization $V$ of $N$, as in the proof of
\cite[Proposition~7.8]{AF25}. By Proposition~\ref{prop:torus},
$\End(N)=\End_T(V)$, a number field by the CM hypothesis. Since $T_K$ is split,
$V\otimes_\Q K$ is a sum of character spaces. Its commutant
$\End_T(V)\otimes_\Q K$ is a product of matrix algebras over $K$.
It is commutative, so every factor is $K$. Projection to any
factor embeds $\End(N)$ in $K$. Thus $M$ is unramified above $p$
by \cite[Definition~7.6]{AF25}.

\emph{The space $\cH_M$.}  By \eqref{eq:HM} and Proposition~\ref{prop:torus},
$\cH_M=T_M/G_{\mathrm{crys}}(M)$ is a torus, so irreducible, and $\dim\cH_M$ is the rank of
the group $Y$ of characters of $T_M$ trivial on $G_{\mathrm{crys}}(M)$.  Since
$Z_p(\mathrm{sp}\,N)=R_{\mathrm{dR}}(N)^{G_{\mathrm{crys}}(M)}$ (proof of
\cite[Theorem~6.4]{AF25}), $\chi\in Y$ if and only if $\ell_\chi$ is special.  For
$\chi\in Y$ the weight is $0$ and $v_\chi\in W$ (Lemma~\ref{lem:slope}), so $v_\chi\in
\mathcal L(M)$; the map $Y\otimes\Q\to\mathcal L(M)$ is injective by Lemma~\ref{lem:Hinj}.
It is onto: for $v\in\mathcal L(M)$ there is $N_1\ge1$ with $N_1v=v_\chi$,
$\chi$ of weight $0$ on $T_M$.  By Lemmas~\ref{lem:arrow} and~\ref{lem:Wspan} there are
$N_2\ge1$ and a special line $\ell'$ of $\cC_K\otimes k$ with $v_{\ell'}=N_2N_1v=
v_{\chi^{N_2}}$; by Lemma~\ref{lem:Hinj}, $\ell'\cong\ell_{\chi^{N_2}}$, an object of
$\langle M\rangle\otimes k$, and carrying a special vector is invariant under
isomorphism, so $\chi^{N_2}\in Y$.  So $\dim\cH_M=\dim\mathcal L(M)$.

\emph{The field.}  $\sP_p(\langle M\rangle)$ is generated by the numbers $\xi(x)$, for
$N\in\langle M\rangle$, $x\in Z_p(\mathrm{sp}\,N)$ and $\xi\in R_{\mathrm{dR}}(N)^\vee$
over $k$. For each $\chi\in Y$ choose $z_\chi\in\Om^\times$ with
$[z_\chi]=\theta(\ell_\chi)$. The isotypic projectors and the
projections onto individual copies over $k$ are morphisms. Each
nonzero component of $x$ is therefore special and has coordinates
in $kz_\chi$ for its character $\chi\in Y$. Thus $\xi(x)$ is a
finite sum of such multiples. Conversely each $\ell_\chi$ with
$\chi\in Y$ is a summand of some $N\otimes k$ with
$N\in\langle M\rangle$. Include a nonzero special vector on that
summand and take a coordinate nonzero on it, using the projection
back onto the summand. This realizes a nonzero $k$-multiple of
$z_\chi$. Hence $k(\sP_p(\langle M\rangle))=k(z_\chi:\chi\in Y)$.
Since $Y\otimes\Q\cong\mathcal L(M)$,
clearing denominators in both directions shows that it has the
same algebraic closure as the field of representatives for any
basis of $\mathcal L(M)$. This gives $r(\mathcal L(M))$.
\end{proof}

\subsection{Inflation}

Let $F\subset K$ be a Galois CM field, with group $G_F=G/N$, and $c_F,s_F,D_F=DN/N$,
$U_F$, $W_F$, $\theta_F$, $r_F$ defined as above for $F$ (it is unramified at $p$).  The
inflation $U_F\to U$ maps $W_F$ into $W$, since the sum over $D$ is $|D\cap N|$ times the
sum over $D_F$.

\begin{lemma}\label{lem:infl}
$\theta\circ\mathrm{infl}=\theta_F$ on $W_F$; hence $r(\mathrm{infl}\,B)=r_F(B)$ for
every subspace $B\subset W_F$.
\end{lemma}

\begin{proof}
The inclusion $\cC_F\subset\cC_K$ carries each line to a line
with inflated Hodge function.  The arrow lines of
Lemma~\ref{lem:arrow} for $F$ are therefore special lines of $\cC_K\otimes k$ with the
inflated functions and the same coefficients.  Both maps are linear and agree on the
functions of arrow lines, which span $W_F$.
\end{proof}

\section{\texorpdfstring{Proof of Theorems~\ref{thm:main} and~\ref{thm:dihedral}}{Proof of Theorems 1 and 4}}
\label{sec:proof}

We keep the notation of Section~\ref{sec:CM}.  In this section $F$ denotes a Galois CM
field unramified at $p$, with the corresponding $G_F$, $c_F$, $s_F$, $D_F$, $d_F$,
$U_F$, $W_F$, $\theta_F$, $r_F$; for $F=K$ we drop the index.

\subsection{\texorpdfstring{Lower bounds from Theorem~\ref{thm:Ebody}}{Lower bounds}}

\begin{proposition}\label{prop:lower}
\textup{(i)} If $c\in D$, then $r(U)=d$.
\textup{(ii)} If $c\notin D$ and $D\ne1$, then $\lceil d/2\rceil\le r(W)\le\dim W=d-d/|D|$.
\textup{(iii)} If $|D|=2$ and $c\notin D$, then $d$ is even and $r(W)=\dim W=d/2$.
\textup{(iv)} If $D=1$, then $W=0$.
\end{proposition}

\begin{proof}
(iv) is Lemma~\ref{lem:Wspan}.  (i) Take a pair $(\Phi,\Psi)$ differing at one pair, with
$\Phi\smallsetminus\Psi=\{a\}$, $h=1$, and $K$-CM abelian varieties of these types and a
$K$-linear isogeny $\psi$ between their reductions (Lemma~\ref{lem:arrow}).  By
Theorem~\ref{thm:Ebody} with $F=K$, $\trdeg\,k(b_\tau:\tau\in G)\ge d$.  By
Lemma~\ref{lem:arrow}, $[b_\tau]=\theta(\epsilon_{a\tau^{-1}})$, and the $\epsilon_x$ lie in
the $d$-dimensional space $U$, so each $b_\tau$ is algebraic over $k(b_1',\dots,b_d')$ for
representatives of a basis; hence $r(U)\ge d$, and $r(U)\le d$.

(ii) Take $\Phi=\Phi_0\cup\{1,cs\}$, $\Psi=\Phi_0\cup\{s,c\}$ as in Lemma~\ref{lem:Wspan}
(with $a=1$); then $\Phi\smallsetminus\Psi=\{1,cs\}$, $h=2$.  By
Theorem~\ref{thm:Ebody}, $\trdeg\,k(b_\tau)\ge\lceil d/2\rceil$.  Now $[b_\tau]=
\theta(\epsilon_{\tau^{-1}}-\epsilon_{s\tau^{-1}})$ with values in $W$.
Choose a basis from these translates, with their matching $b_\tau$;
the other coefficients are algebraic over the field of these representatives.
Hence $r(W)\ge\lceil d/2\rceil$.
(iii) Here $\langle s,c\rangle\cong C_2\times C_2$ has order $4$ dividing $2d$, so $d$ is
even and $\dim W=d/2=\lceil d/2\rceil$.
\end{proof}

\subsection{Subadditivity}

\begin{lemma}\label{lem:B}
Let $B\subset W$ be right-stable ($\rho_tB=B$ for all $t\in G$).  Then $r(\lambda_s^eB)=r(B)$
for all $e\ge0$, and for integers $e_1,\dots,e_j\ge0$, $r\bigl(\sum_i\lambda_s^{e_i}B\bigr)\le
j\,r(B)$.  If the sum is direct, $j(\dim B-r(B))\le\dim C-r(C)$ for $C=\sum_i
\lambda_s^{e_i}B$.
\end{lemma}

\begin{proof}
Since $\rho_sB=B$, $\lambda_s^e\rho_s^eB=\lambda_s^eB$, which is again right-stable
($\lambda$ and $\rho$ commute); by Lemma~\ref{lem:equiv}, $r(\lambda_s^{e+1}B)=r(\lambda_s
\rho_s\lambda_s^eB)=r(\lambda_s^eB)$, by induction on $e$ from $e=0$.  Since $\theta$ is
linear, $\theta(C)$ is generated up to rational powers and $k^\times$ by $\theta$ of the
union of bases of the $\lambda_s^{e_i}B$, so by subadditivity of transcendence degree
$r(C)\le\sum_ir(\lambda_s^{e_i}B)=j\,r(B)$.  If the sum is direct, $\dim C=j\dim B$ and
subtraction gives the last inequality.
\end{proof}

\subsection{The faithful quotient}

Let $\mathcal L=\mathcal L(M)\ne0$.  It is right-stable.  Let $N\subset G$ be the kernel of
the action $t\mapsto\rho_t|_{\mathcal L}$; it is normal.  Every $v\in\mathcal L$ is
right-$N$-invariant, so a function on $G'=G/N$.  Since $\rho_c=-1$ on $U$, $c\notin N$.  Let
$F=K^N$.  It is Galois over $\Q$ with group $G'$, unramified at $p$ (as $K$ is), and it is
not totally real, since $c$ acts nontrivially on it; as a subfield of a CM field it is
therefore a CM field.  Its complex conjugation is $c'$, the image of $c$, its Frobenius is
$s'$ and $D'=\langle s'\rangle$.  The space $\mathcal L'$ of functions on $G'$ with
$\mathrm{infl}\,\mathcal L'=\mathcal L$ lies in $W_F$ (the sums over $D'$ are the sums over
$D$ divided by $|D\cap N|$), is right-stable, and $G'$ acts faithfully on it.  By
Lemma~\ref{lem:infl}, $r(\mathcal L)=r_F(\mathcal L')$ and $\dim\mathcal L'=\dim\mathcal L$.
Proposition~\ref{prop:lower} applies to $F$, since it holds for every Galois CM field
unramified at $p$.

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:main}}{Proof of Theorem 1}}

For the split-prime case, compare Sugiyama \cite[Theorem~0.1(2)]{Sug13}
on the reduction of a simple CM abelian variety at an unramified
degree-one prime in the Galois closure of its endomorphism field.

By Proposition~\ref{prop:A}, $M$ is unramified above $p$, $\cH_M$ is irreducible,
$\dim\cH_M=\dim\mathcal L(M)$ and $\trdeg\sP_p(\langle M\rangle)=r(\mathcal L(M))$; so it
remains to prove $r(\mathcal L)=\dim\mathcal L$ with $\mathcal L=\mathcal L(M)$, the
inequality $\le$ holding always.  If $\mathcal L=0$ there is nothing to prove.

\emph{(d)} $D=1$: $W=0$, so $\mathcal L=0$.

\emph{(b)} $c\in D$: $r(U)=d$ by Proposition~\ref{prop:lower}(i), so every subspace has full
rank.

\emph{(c)} $|D|=2$: if $c\in D$ this is (b); otherwise $r(W)=\dim W$ by
Proposition~\ref{prop:lower}(iii), and every subspace has full rank.

\emph{(a)} Let $\dim\mathcal L\in\{1,2\}$ and pass to $F$, $G'$, $\mathcal L'$ as above;
it suffices to prove $r_F(\mathcal L')=\dim\mathcal L'$.  Note $s'\ne1$, since otherwise
$W_F=0$.

If $\dim\mathcal L'=1$, then $G'$ acts faithfully on a rational line, so $G'=\{1,c'\}$.
Since $D'\ne1$, $D'=G'\ni c'$, and Proposition~\ref{prop:lower}(i) for $F$ gives
$r_F(U_F)=d_F=1$.

If $\dim\mathcal L'=2$, averaging an inner product shows that $G'$ is a finite subgroup of
$O(2)$ acting faithfully on $\mathcal L'$ and containing $c'=-I$.  Its rotation subgroup
$G'_+$ is cyclic; a generator of order $n$ has trace $2\cos(2\pi/n)\in\Q\cap\overline{\Z}=\Z$,
so $n\in\{1,2,3,4,6\}$, and $-I\in G'_+$ forces $n\in\{2,4,6\}$.  If $G'\smallsetminus G'_+$
is nonempty it consists of reflections, of order two.  Consider $s'$.
\begin{itemize}
\item $s'$ a reflection: then $|D'|=2$ and $c'\notin D'$, since $c'=-I$ is a rotation;
  Proposition~\ref{prop:lower}(iii) for $F$ gives $r_F(W_F)=\dim W_F$.
\item $s'$ a rotation of even order $2m'$: then $s'^{m'}=-I=c'\in D'$, and
  Proposition~\ref{prop:lower}(i) applies.
\item $s'$ a rotation of order $3$: then $G'_+$ is cyclic of order $6$, and $G'$ is $C_6$ or
  the dihedral group of order $12$.  In both cases $c'\notin D'$ and $|D'|=3$.
\end{itemize}
If $G'=C_6$, then $d_F=3$ and $\dim W_F=d_F-d_F/3=2$, while
Proposition~\ref{prop:lower}(ii) gives $r_F(W_F)\ge\lceil3/2\rceil=2$; so $W_F$, hence
$\mathcal L'=W_F$ (of dimension $2$ inside $W_F$ of dimension $2$), has full rank.  If $G'$ is
dihedral of order $12$, then $d_F=6$, $\dim W_F=4$ and $r_F(W_F)\ge\lceil6/2\rceil=3$.  The
plane $\mathcal L'$ is irreducible for the right action of $G'$, since a stable rational line
would be an eigenline of $\rho_{s'}$, an order-three rotation, which has none over $\Q$.
Since $\lambda_{s'}$ commutes with the right action, $\mathcal L'\cap\lambda_{s'}\mathcal L'$
is right-stable, so it is $0$ or $\mathcal L'$.  Suppose it is $\mathcal L'$.  Then
$\lambda_{s'}|_{\mathcal L'}$ commutes with the faithful action of $G'$ on $\mathcal L'$,
which is the standard plane representation of a dihedral group, absolutely irreducible;
so $\lambda_{s'}|_{\mathcal L'}$ is a scalar $\alpha\in\Q$ with $\alpha^3=1$, hence
$\alpha=1$. Taking $0\ne v\in\mathcal L'$ gives $P_{D'}v=v\ne0$,
contradicting
$\mathcal L'\subset W_F$.  So the sum $\mathcal L'\oplus\lambda_{s'}\mathcal L'$ is direct,
of dimension $4=\dim W_F$, and equals $W_F$.  By Lemma~\ref{lem:B} with $j=2$,
$3\le r_F(W_F)\le2\,r_F(\mathcal L')$, so $r_F(\mathcal L')\ge2=\dim\mathcal L'$.\qed

\begin{remark}\label{rem:nonvacuous}
The cases occur.  For $K=\Q(\zeta_7)$ and $p=2$: $G=(\Z/7\Z)^\times$ is cyclic of order $6$,
$s=2$ has order $3$, $D=\{1,2,4\}$, $c=-1\notin D$, $d=3$, $\dim W=2$.  For the
dihedral case of order $12$ with $s'$ of order $3$: let $K$ be the compositum of the
splitting field of $x^3-4x+1$, a totally real $S_3$-field (its discriminant $229$ is not a
square, and it has three real roots), and $\Q(i)$, and $p=5$: the cubic has no root mod
$5$, and $5$ splits in $\Q(i)$, so the Frobenius is (a $3$-cycle, $1$) and $c$ is the central
element.
\end{remark}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:dihedral}}{Proof of the dihedral theorem}}

Let $G$ be dihedral of order $4\ell$, $\ell$ an odd prime, with cyclic rotation subgroup
$R=\langle r\rangle$ of order $2\ell$, central involution $c=r^\ell$, a reflection $\varrho\notin R$,
and $s$ of order $\ell$.  Then $s\in R$, $D=\langle r^2\rangle$ is normal in $G$ (so left and
right cosets coincide), $c\notin D$, $d=2\ell$, $\dim W=d-d/\ell=2(\ell-1)$ and
$G=\langle s,c,\varrho\rangle$, since $D$ has index two in $R$
and $c\in R\setminus D$. The cosets of $D$ are $D$, $cD$, $\varrho D$,
$c\varrho D$, so an odd function is determined by its restriction to $D\cup\varrho D$, and
$W$ is the space of functions with zero sum on $D$ and on $\varrho D$.  The right shift
$\rho_s$ cyclically permutes $D$ and $\varrho D$, so on each block $W$ is the augmentation
module of $C_\ell$, isomorphic to $\Q(\zeta)$, $\zeta=\zeta_\ell$, with $\rho_s$ acting as
multiplication by $\zeta$ (irreducible since the cyclotomic polynomial is).  Hence $W$ is a
$2$-dimensional $\Q(\zeta)$-vector space.  Since $\rho_\varrho\rho_s\rho_\varrho=
\rho_{\varrho s\varrho}=\rho_{s^{-1}}$ and $\rho_\varrho^2=1$, $\rho_\varrho$ is a
conjugate-linear involution.

Let $B\subset W$ be a nonzero right-stable irreducible subspace and $0\ne v\in B$.  If
$v+\rho_\varrho v\ne0$ put $w=v+\rho_\varrho v$; otherwise $w=(\zeta-\zeta^{-1})v\ne0$ (as
$\ell$ is odd), and $\rho_\varrho w=w$.  The line $\Q(\zeta)w\subset B$ is stable under
$\rho_s$, $\rho_\varrho$ ($\rho_\varrho(\alpha w)=\bar\alpha w$) and $\rho_c=-1$, hence under
$G$; so $B=\Q(\zeta)w$, of dimension $\ell-1$.  If $\lambda_sB=B$, then $\lambda_s|_B$ commutes
with $\rho_s$, so it is multiplication by some $\alpha\in\Q(\zeta)$; since it commutes with
$\rho_\varrho$ and $\rho_\varrho w=w$, $\alpha=\bar\alpha$, so $\alpha$ is real; and $\alpha^\ell=1$
with $\ell$ odd gives $\alpha=1$, so $P_Dw=w\ne0$, contradicting $w\in W$.  So
$\lambda_sB\ne B$; $\lambda_sB$ is also right-stable irreducible, so $B\cap\lambda_sB=0$ and
$B\oplus\lambda_sB=W$ by dimension.  By Lemma~\ref{lem:B} with $j=2$ and
Proposition~\ref{prop:lower}(ii), $\ell=\lceil d/2\rceil\le r(W)\le2r(B)$, so
$r(B)\ge\ell/2$, and $r(B)\ge(\ell+1)/2$ since it is an integer and $\ell$ is odd.\qed

\begin{remark}
For $\ell=3$ this gives $r(B)\ge2=\dim B$, in agreement with the dihedral case of order
$12$ above.  The configuration of Theorem~\ref{thm:dihedral} occurs: for $\ell=3$ with the
field of Remark~\ref{rem:nonvacuous}, where $G=S_3\times C_2$ is dihedral of order $12$.  For
general $\ell$, given a totally real dihedral extension of $\Q$
of degree $2\ell$, take its compositum with an imaginary quadratic
field. The intersection is $\Q$. In the product group take the
conjugacy class of $(r,1)$ for a rotation $r$ of order $\ell$.
Chebotarev's theorem gives unramified primes in this class.
\end{remark}

\section{\texorpdfstring{The values $\Gp(j/7)$ for $p\equiv2,4\pmod7$}{The values of the p-adic gamma function at j/7}}
\label{sec:gamma}

Throughout, $p\equiv2$ or $4\pmod7$, $K=\Q(\zeta_7)$, $G=(\Z/7\Z)^\times$, $c=-1=6$, $s=p\bmod7\in\{2,4\}$,
$D=\{1,2,4\}$, $cD=\{3,5,6\}$ (so $c\notin D$), $k_0=\Q(\sqrt{-7})=K^D$, and $p$ splits in $k_0$ since
$p$ is a square mod $7$.
This section does not use Theorem~\ref{thm:H}: from Section~\ref{sec:CM}
it uses only Lemma~\ref{lem:slope}(a).

\subsection{The curve}

Let $C\colon y^2=1-4x^7$ over $\Q$ and $A=\mathrm{Jac}(C)$, of dimension $3$.  For $p\ne7$ it has
good reduction at $p$: for odd $p$ the discriminant of $1-4x^7$ is a unit, and at $p=2$ the
substitution $y=1+2z$ gives $z^2+z=-x^7$, smooth over $\Z_2$.
At infinity the chart $u=1/x$, $v=u^4z$ has equation
$v^2+u^4v=-u$ with unit $u$-derivative at $(0,0)$. The automorphism
$[\zeta]\colon(x,y)\mapsto(\zeta x,y)$, $\zeta\in\mu_7$, defines an action $\iota$ of $K$ on
$A$ over $K$.  The classes $e_\tau=[x^{\tau-1}dx/y]\in H^1_{\mathrm{dR}}(A/\Q)$
(classes of differentials of the second kind, through the isomorphism of
$H^1_{\mathrm{dR}}(A/\Q)$ with $H^1_{\mathrm{dR}}(C/\Q)$ given by an Albanese map),
$\tau\in G$, form a $\Q$-basis with $\iota(\zeta)^*e_\tau=\zeta^\tau e_\tau$, and $e_\tau\in
\Fil^1$ if and only if $\tau\in\Phi=\{1,2,3\}$.  So $(A,\iota)$ is a $K$-CM abelian variety of
type $\Phi$ (Definition~\ref{def:Fabvar}) with good reduction at $p$.  Let $e_\tau^\vee$ be
the dual basis of $\Hone(A)$.

\begin{lemma}\label{lem:Aend}
$A_{\Qbar}$ is simple and $\End^0(A_{\Qbar})=K$.
\end{lemma}

\begin{proof}
The only proper CM subfield of $K$ is $k_0$, and a type induced from $k_0$ is stable under right
multiplication by $\Gal(K/k_0)=\{1,2,4\}$; but $2\Phi=\{2,4,6\}\ne\Phi$.  So $\Phi$ is primitive
and the claim follows from \cite[Propositions~3.12--3.13
and Corollary~7.10]{Mil20}.
\end{proof}

Let $\Pi\in\End(\bar A)$ be the $p$-Frobenius of $\bar A$ over $\Fp$, and $f_\tau\in\Q_p^\times$ the
numbers with $\Pi^*e_\tau=f_\tau e_{s\tau}$ on $H^1_{\mathrm{dR}}(A/\Q_p)=\Hcris(\bar A)[1/p]$ (the
crystalline Frobenius is $\Q_p$-linear, and $\Pi^*e_\tau\in\Q_p e_{s\tau}$ because the reduced action
satisfies $\Pi\circ\iota(x)=\iota(s(x))\circ\Pi$, as $\Pi$ transforms $[\zeta]$ into its
Frobenius twist $[\zeta^p]$).  Transposing, $\Pi_*e^\vee_{s\tau}=f_\tau e^\vee_\tau$.

\begin{lemma}\label{lem:Pi}
\textup{(a)} $\Pi\notin K$, and $\Pi^3=\pi_0\in k_0$.
\textup{(b)} $\mathfrak D=\End^0(\bar A_{\bar{\mathbb F}_p})$ is a division algebra containing $K$
and $\Pi$.
\textup{(c)} $f_\tau f_{s\tau}f_{s^2\tau}\in\Qbar^\times$ for every $\tau$.
\end{lemma}

\begin{proof}
(a) The centralizer of $K$ in $\End^0(\bar A)$ is $K$ (by the one-variety calculation in the proof of Lemma~\ref{lem:recip}(a), since
$V_\ell\bar A$ is free of rank one over $K\otimes\Q_\ell$).  Since $s^3=1$, $\Pi^3$ commutes with $K$,
so lies in $K$, and commutes with $\Pi$, so is fixed by $s$: $\Pi^3=\pi_0\in K^{D}=k_0$.  Since
$s\ne1$, $\Pi x\Pi^{-1}=s(x)\ne x$ for some $x\in K$, so $\Pi\notin K$.

(b) Over the unramified cubic field
$K_0=W(\mathbb F_{p^3})[1/p]$ the CM action splits and
$\phi=\Pi^*\otimes\phi_0$ in the rational frame, so
$\phi^3=(\Pi^3)^*\otimes1$. Lemma~\ref{lem:slope}(a), in weight one and
on the actual $H^1$ projectors, gives
the slopes $2/3$ on $D$ and $1/3$ on $cD$, since these orbits
contain respectively two and one elements of $\Phi$. Thus the
two valuations of $\pi_0$ over $p$, with $v_p(p)=1$, are $2$
and $1$. Every positive power of $\pi_0$ therefore generates
the quadratic field $k_0$.

For $\ell\ne p$, restriction of scalars from $K$ makes
$V_\ell\bar A$ free of rank three over $k_0\otimes\Q_\ell$.
Over $\mathbb F_{p^{3m}}$ for any $m\ge1$, the centralizer of
$\pi_0^m$ is consequently $M_3(k_0\otimes\Q_\ell)$.
By \cite[Main Theorem and Theorem~2(a),(e)]{Tat66} all these rational endomorphism
algebras have dimension $18$ over $\Q$. They contain the one
over $\mathbb F_{p^3}$, so are equal to it, and their union is
the geometric algebra $\mathfrak D$.

In $\mathfrak D$ one has
$\mathfrak D=K\oplus K\Pi\oplus K\Pi^2$. Indeed right
multiplication by $x\in K\setminus k_0$ is left $K$-linear with
distinct eigenvalues $x,s(x),s^2(x)$ on the three displayed
vectors, and the dimensions agree. Use the chosen valuation $v$
of $K$ with $v(p)=1$ and $v(\pi_0)=2$. It is invariant under
$s$ and integral on $K^\times$ since $p$ is unramified.
For $z=\sum_{i=0}^2 a_i\Pi^i\ne0$ put
\[
 \nu_*(z)=\min_{a_i\ne0}\{v(a_i)+2i/3\}.
\]
The minimum is unique by the distinct residues modulo $\Z$.
In a product the term weights add by $\Pi a=s(a)\Pi$ and
$\Pi^3=\pi_0$. The two minimizing terms give the unique least
weight among all pairs, which cannot cancel after collecting
equal powers. Thus a product of nonzero elements is nonzero.
Finite dimensionality now gives division.

The finite-field classification gives the same division conclusion.
The rational algebra over $\mathbb F_{p^3}$ is central simple of
degree $3$ over $k_0$ by \cite[Main Theorem, p.~83]{Hon68} and
\cite[Main Theorem and Theorem~2(a),(e)]{Tat66}. The local invariant
formula \cite[Theorem~1(ii), (1), p.~96]{Tat71} gives invariants
$2/3$ and $1/3$ at the two split primes. Hence its index is $3$.

(c) $\Pi^3=\pi_0\in K$ acts on $e_\tau$ through $\tau(\pi_0)\in\Qbar$, and $(\Pi^3)^*e_\tau=
f_\tau f_{s\tau}f_{s^2\tau}e_\tau$.
\end{proof}

\subsection{The dictionary to gamma values}

For $\tau\in G=\{1,\dots,6\}$ write $p\tau=7q_\tau+s\tau$ with $s\tau\in\{1,\dots,6\}$; thus
$q_\tau=\lfloor p\tau/7\rfloor$, $0\le q_\tau\le p-1$, and $s\tau=\langle p\tau\rangle$.
Recall that Morita's function $\Gp\colon\Z_p\to\Z_p^\times$ is continuous and satisfies
$\Gp(n)=(-1)^n\prod_{1\le j<n,\ p\nmid j}j$ for integers $n\ge1$, for every prime $p$
\cite[p.~1]{Fin16}.

\begin{proposition*}[The gamma dictionary]
Let $p\equiv2$ or $4\pmod7$; the prime $p=2$ is allowed.  Then
\begin{equation}\label{eq:fdict}
  f_\tau\ \doteqa\ \frac{\Gp(\langle2p\tau\rangle/7)}{\Gp(\langle p\tau\rangle/7)^{2}}\qquad(\tau\in G),
\end{equation}
and the quotient of the two sides of \eqref{eq:fdict} is a nonzero rational number.  More
precisely, for every $\tau\in G$,
\begin{equation}\label{eq:fexact}
  f_\tau=
  \begin{cases}
   -p\,\dfrac{\Gp(1-s\tau/7)^2}{\Gp(1-2s\tau/7)}, & \tau\in\{1,2,3\},\\[2.5ex]
   -\dfrac{7}{7-2\tau}\,\dfrac{\Gp(1-s\tau/7)^2}{\Gp(1-2s\tau/7)}, & \tau\in\{4,5,6\}.
  \end{cases}
\end{equation}
\end{proposition*}

In \eqref{eq:fdict}, $j=p\tau$ runs through $G$ as $\tau$ does.  The formula is quoted in
\cite[Theorem~1(i)]{Kas15} from Coleman \cite{Col90}; see the remark on Coleman's formula at
the end of this subsection.  We prove it by expanding at a point, a method of Katz
\cite[Sections~V and~VI]{Kat81}.  The argument is the same for $p=2$ and for odd $p$.

\begin{lemma*}[Expansion at a point]
Let $p$ be a prime, $\mathscr X$ a smooth projective curve over $\Z_p$ with geometrically
connected fibres, $\mathscr J$ its Jacobian, $P\in\mathscr X(\Z_p)$, and
$\mathrm{AJ}\colon\mathscr X\to\mathscr J$ the Albanese map with $\mathrm{AJ}(P)=0$.  Let $t$
be a function on a neighbourhood of $P$ such that the completion of $\mathscr X$ along $P$ is
$\operatorname{Spf}\Z_p[[t]]$, and let $U\subset\mathscr X$ be an affine open subscheme
containing $P$.  Let $\Pi$ be the Frobenius endomorphism of the special fibre of $\mathscr J$,
and $\Pi^*$ the endomorphism of $H^1_{\mathrm{dR}}(\mathscr J/\Z_p)\otimes\Q$ that it induces
through the canonical isomorphism with crystalline cohomology.  Let
$\omega,\omega'\in\Omega^1(U)\otimes\Q$, and let
$e,e'\in H^1_{\mathrm{dR}}(\mathscr J/\Z_p)\otimes\Q$ be classes such that $\mathrm{AJ}^*e$
and $\mathrm{AJ}^*e'$ restrict on $U$ to the classes of $\omega$ and $\omega'$.  Write
\[
  \omega=\sum_{i\ge1}a_i\,t^{i-1}\,dt,\qquad \omega'=\sum_{i\ge1}a_i'\,t^{i-1}\,dt
\]
for the expansions along $P$, and put $a_{i/p}=0$ when $p\nmid i$.  If $\Pi^*e=\kappa\,e'$
with $\kappa\in\Q_p$, then there is an integer $N$ such that
\begin{equation}\label{eq:expansion}
  p\,a_{i/p}-\kappa\,a_i'\ \in\ p^{-N}i\,\Z_p\qquad\text{for all }i\ge1 .
\end{equation}
\end{lemma*}

\begin{proof}
For a proper smooth $\Z_p$-scheme $Y$ with a marked point in $Y(\Z_p)$ let $\widehat Y$ be
the completion along the marked point and
\[
  \rho_Y\colon H^1_{\mathrm{cris}}(Y\otimes\Fp/\Z_p)\cong H^1_{\mathrm{dR}}(Y/\Z_p)\longrightarrow
  H^1_{\mathrm{dR}}(\widehat Y/\Z_p)
\]
the canonical isomorphism followed by restriction, where the target is the cohomology of the
formal de Rham complex \cite[\S5.1, p.~186]{Kat81}.  By \cite[Lemma~5.8.2, pp.~210--211]{Kat81},
in which $p$ is an arbitrary prime, if $f_0\colon Y'\otimes\Fp\to Y\otimes\Fp$ is a morphism
of special fibres of two such schemes that respects the marked points, and
$\widehat f\colon\widehat{Y'}\to\widehat Y$ is a morphism over $\Z_p$ that lifts the map
induced by $f_0$ on completions, then
\begin{equation}\label{eq:katz}
  \widehat f^{\,*}\circ\rho_Y=\rho_{Y'}\circ f_0^* ,
\end{equation}
where $f_0^*$ is the map on crystalline cohomology.

Take $Y=\mathscr J$ with marked point $0$ and $Y'=\mathscr X$ with marked point $P$.  Let
$\overline{\mathrm{AJ}}$ be the reduction of $\mathrm{AJ}$, $\widehat{\mathrm{AJ}}$ the map
induced by $\mathrm{AJ}$ on completions, and $\psi$ the endomorphism $t\mapsto t^p$ of
$\operatorname{Spf}\Z_p[[t]]$.  The absolute Frobenius $\mathrm{Fr}$ of $\mathscr X\otimes\Fp$
is a morphism over $\Fp$, fixes the reduction of $P$, and acts on the completed local ring
$\Fp[[t]]$ by $h\mapsto h^p=h(t^p)$; so $\psi$ lifts it.  Since absolute Frobenius commutes
with morphisms of $\Fp$-schemes,
$\overline{\mathrm{AJ}}\circ\mathrm{Fr}=\Pi\circ\overline{\mathrm{AJ}}$.

Apply \eqref{eq:katz} to $f_0=\overline{\mathrm{AJ}}$, $\widehat f=\widehat{\mathrm{AJ}}$.
Restriction to completions commutes with pull-back of de Rham classes by the morphism
$\mathrm{AJ}$ over $\Z_p$, so
$\widehat{\mathrm{AJ}}^{\,*}\rho_{\mathscr J}(\eta)=\rho_{\mathscr X}(\mathrm{AJ}^*\eta)$, and
\eqref{eq:katz} gives
$\rho_{\mathscr X}(\overline{\mathrm{AJ}}^{\,*}\eta)=\rho_{\mathscr X}(\mathrm{AJ}^*\eta)$ for
every $\eta\in H^1_{\mathrm{dR}}(\mathscr J/\Z_p)$.  Apply \eqref{eq:katz} to
$f_0=\Pi\circ\overline{\mathrm{AJ}}=\overline{\mathrm{AJ}}\circ\mathrm{Fr}$,
$\widehat f=\widehat{\mathrm{AJ}}\circ\psi$.  Since
$(\Pi\circ\overline{\mathrm{AJ}})^*=\overline{\mathrm{AJ}}^{\,*}\circ\Pi^*$ on crystalline
cohomology, the two applications give
\begin{equation}\label{eq:katz2}
  \rho_{\mathscr X}(\mathrm{AJ}^*\Pi^*\eta)
  =\rho_{\mathscr X}(\overline{\mathrm{AJ}}^{\,*}\Pi^*\eta)
  =\psi^*\,\widehat{\mathrm{AJ}}^{\,*}\rho_{\mathscr J}(\eta)
  =\psi^*\rho_{\mathscr X}(\mathrm{AJ}^*\eta).
\end{equation}
All maps are $\Z_p$-linear, so \eqref{eq:katz2} holds for
$\eta\in H^1_{\mathrm{dR}}(\mathscr J/\Z_p)\otimes\Q$ as well.

The group $H^1_{\mathrm{dR}}(\widehat{\mathscr X}/\Z_p)$ is $\Z_p[[t]]\,dt/d(\Z_p[[t]])$.  The
restriction from $H^1_{\mathrm{dR}}(\mathscr X/\Z_p)$ to
$H^1_{\mathrm{dR}}(\widehat{\mathscr X}/\Z_p)$ factors through $H^1_{\mathrm{dR}}(U/\Z_p)$, the
first cohomology of the complex of global forms on the affine scheme $U$, where it is the
expansion of forms along $P$.  Hence $\rho_{\mathscr X}(\mathrm{AJ}^*e)$ and
$\rho_{\mathscr X}(\mathrm{AJ}^*e')$ are the classes of the expansions of $\omega$ and
$\omega'$.  By \eqref{eq:katz2} with $\eta=e$ and $\Pi^*e=\kappa\,e'$, the form
$\psi^*\omega-\kappa\,\omega'$ has class zero in
$H^1_{\mathrm{dR}}(\widehat{\mathscr X}/\Z_p)\otimes\Q$; that is, it equals $dg$ for some
$g\in p^{-N}\Z_p[[t]]$ and some integer $N$.  As $\psi^*(t^{i-1}dt)=p\,t^{pi-1}dt$, the
coefficient of $t^{i-1}dt$ in $\psi^*\omega-\kappa\,\omega'$ is $p\,a_{i/p}-\kappa\,a_i'$, and
it equals $i$ times the coefficient of $t^i$ in $g$.  This is \eqref{eq:expansion}.
\end{proof}

\begin{lemma*}[The binomial step]
Let $p$ be a prime, $n\ge0$ and $0\le q\le p-1$ integers, $n'=pn+q$ and
$\delta=\lfloor2q/p\rfloor\in\{0,1\}$.  Then
\[
  \binom{2n'}{n'}=-\frac{\Gp(2n'+1)}{\Gp(n'+1)^2}\,\bigl(p(2n+1)\bigr)^{\delta}\,\binom{2n}{n}.
\]
\end{lemma*}

\begin{proof}
For an integer $M\ge0$, the product of the integers $1\le j\le M$ prime to $p$ is
$(-1)^{M+1}\Gp(M+1)$, and the remaining factors of $M!$ are $p,2p,\dots,\lfloor M/p\rfloor p$.
So $M!=(-1)^{M+1}\Gp(M+1)\,p^{\lfloor M/p\rfloor}\lfloor M/p\rfloor!$.  Since
$\lfloor n'/p\rfloor=n$ and $\lfloor2n'/p\rfloor=2n+\delta$,
\[
  (n'!)^2=\Gp(n'+1)^2\,p^{2n}\,(n!)^2,\qquad
  (2n')!=-\Gp(2n'+1)\,p^{2n+\delta}\,(2n+\delta)! ,
\]
and $(2n+1)!/(n!)^2=(2n+1)\binom{2n}{n}$.
\end{proof}

\begin{proof}[Proof of the gamma dictionary]
\emph{Step 1: the expansions.}  Let $\mathscr C$ be the smooth projective model of $C$ over
$\Z_p$ described at the beginning of this section, and $\mathcal A$ its Jacobian, the abelian
scheme over $\Z_p$ with generic fibre $A\otimes\Q_p$.  Let $U\subset\mathscr C$ be the
complement of the section at infinity; it is the affine curve $y^2=1-4x^7$ over $\Z_p$ for odd
$p$, and $z^2+z+x^7=0$ with $y=1+2z$ over $\Z_2$ for $p=2$.  The form $\theta=dx/y$ generates
$\Omega^1_{U/\Z_p}$: for odd $p$, $\theta=-dy/(14x^6)$ and $x$, $y$ have no common zero on $U$;
for $p=2$, $dx=(2z+1)\theta$ and $dz=-7x^6\theta$, and $2z+1$ and $x^6$ generate the unit ideal
because $(2z+1)^2=1-4x^7$.  Put $\omega_\tau=x^{\tau-1}\theta\in\Omega^1(U)$.  For
$\tau\ge4$ the form $\omega_\tau$ has a pole at infinity, without residue.  The class
$e_\tau\in H^1_{\mathrm{dR}}(A/\Q)$ is the class whose pull-back to $C$ by an Albanese map
restricts to the class of $\omega_\tau$ on the complement of the point at infinity; there is
exactly one such class, and the identification of $H^1_{\mathrm{dR}}(A)$ with
$H^1_{\mathrm{dR}}(C)$ does not depend on the base point
\cite[(5.9.1), pp.~214--215]{Kat81}.  Let $P\in U(\Z_p)$ be the point $x=0$, $y=1$.  The
derivative of the equation of $U$ with respect to $y$, respectively $z$, is $2y$, respectively
$2z+1$, a unit at $P$; so the completion of $\mathscr C$ along $P$ is
$\operatorname{Spf}\Z_p[[x]]$.  There $y$ is the square root of $1-4x^7$ with constant term $1$,
so $1/y=\sum_{n\ge0}\binom{2n}{n}x^{7n}$ and
\begin{equation}\label{eq:omegaexp}
  \omega_\tau=\sum_{n\ge0}\binom{2n}{n}\,x^{7n+\tau-1}\,dx .
\end{equation}

\emph{Step 2: the criterion.}  For $E=\Q$ and $E_v=\Q_p$ the isomorphism \ref{F:BO} is the
canonical isomorphism between crystalline and de Rham cohomology over $\Z_p$, tensored with
$\Q$ \cite[Remark~(2.6)(ii), p.~171]{BO83}.  So the expansion lemma applies to $\mathscr C$,
$\mathcal A$, $P$, $t=x$, $U$, the forms $\omega_\tau$, $\omega_{s\tau}$, the classes $e_\tau$,
$e_{s\tau}$ and $\kappa=f_\tau$, by the definition of $f_\tau$.  Let $n\ge0$ and
$n'=pn+q_\tau$.  Then $p(7n+\tau)=7n'+s\tau$, and by \eqref{eq:omegaexp} the left side of
\eqref{eq:expansion} at the index $p(7n+\tau)$ is $p\binom{2n}{n}-f_\tau\binom{2n'}{n'}$.  By
the binomial step with $q=q_\tau$ and $\delta_\tau=\lfloor2q_\tau/p\rfloor$ this is
$\binom{2n}{n}(p-f_\tau \xi_n)$, where
\[
  \xi_n=-\frac{\Gp(2n'+1)}{\Gp(n'+1)^2}\,\bigl(p(2n+1)\bigr)^{\delta_\tau}.
\]
Hence there is an integer $N$ such that, for all $n\ge0$,
\begin{equation}\label{eq:crit}
  \ord_p\binom{2n}{n}+\ord_p(p-f_\tau \xi_n)\ \ge\ 1+\ord_p(7n+\tau)-N .
\end{equation}

\emph{Step 3: a sequence of indices.}  We have $\delta_\tau=1$ if and only if $\tau\ge4$.
Indeed, if $\tau\le3$ then $2q_\tau\le6p/7<p$.  If $\tau\ge4$ and $p=2$ then $q_\tau=1$ and
$2q_\tau=p$.  If $\tau\ge4$ and $p$ is odd then $p\ge11$ and
$2q_\tau>2(4p/7-1)=p+(p-14)/7>p-1$, so $2q_\tau\ge p$.

Put $\tau_0=\tau$, $n_0=0$, and $\tau_{i+1}=s\tau_i$, $n_{i+1}=pn_i+q_{\tau_i}$.  Then
$7n_{i+1}+\tau_{i+1}=p(7n_i+\tau_i)$, so $7n_i+\tau_i=p^i\tau$ for all $i\ge0$.  By
the binomial step, and since $\Gp$ takes unit values,
\[
  \ord_p\binom{2n_{i+1}}{n_{i+1}}=\ord_p\binom{2n_i}{n_i}
  +\delta_{\tau_i}\bigl(1+\ord_p(2n_i+1)\bigr).
\]
Now $7(2n_i+1)=2p^i\tau+(7-2\tau_i)$.  For $i=0$ this is $7$; for $i\ge1$ the first term is
divisible by $p$ and $7-2\tau_i\in\{\pm1,\pm3,\pm5\}$ is not, since $p\ne3,5$.  So
$\ord_p(2n_i+1)=0$, and $\ord_p\binom{2n_i}{n_i}$ is the number of $l<i$ with $\tau_l\ge4$.
The sequence $(\tau_l)$ has period $3$ and runs through the orbit $\{1,2,4\}$ or $\{3,5,6\}$ of
$\tau$, which contains at most two elements $\ge4$.  Therefore $m_r=n_{3r}$ satisfies
\begin{equation}\label{eq:mk}
  7m_r+\tau=p^{3r}\tau,\qquad \ord_p\binom{2m_r}{m_r}\le2r\qquad(r\ge0).
\end{equation}

\emph{Step 4: the limit.}  As $r\to\infty$ we have $m_r\to-\tau/7$ in $\Z_p$ by \eqref{eq:mk},
hence $pm_r+q_\tau\to-p\tau/7+q_\tau=-s\tau/7$ and $2m_r+1\to(7-2\tau)/7$.  By continuity of
$\Gp$,
\[
  \xi_{m_r}\ \longrightarrow\ \xi_\infty=-\frac{\Gp(1-2s\tau/7)}{\Gp(1-s\tau/7)^2}\,
  \Bigl(\frac{p\,(7-2\tau)}{7}\Bigr)^{\delta_\tau}\ \ne0 .
\]
Suppose $p\ne f_\tau \xi_\infty$, and let $v_0=\ord_p(p-f_\tau \xi_\infty)$.  Then
$\ord_p(p-f_\tau \xi_{m_r})=v_0$ for all large $r$, and \eqref{eq:crit} at $n=m_r$, with
\eqref{eq:mk}, gives $2r+v_0\ge1+3r-N$ for all large $r$, which is absurd.  So
$f_\tau=p/\xi_\infty$.  With Step~3 this is \eqref{eq:fexact}.

\emph{Step 5: the form \eqref{eq:fdict}.}  By weak reflection, $\Gp(x)\Gp(1-x)\in\{\pm1\}$ for
$x\in\Z_p$ and every prime $p$ \cite[Appendix~1, p.~169]{Rob01}.  So
$\Gp(1-s\tau/7)^2=\Gp(s\tau/7)^{-2}$ and $\Gp(1-2s\tau/7)=\pm\Gp(2s\tau/7)^{-1}$.  If
$2s\tau<7$ then $\langle2p\tau\rangle=2s\tau$.  If $2s\tau>7$ put
$x=\langle2p\tau\rangle/7=2s\tau/7-1$; then $\Gp(x+1)$ is $-x\,\Gp(x)$ or $-\Gp(x)$
\cite[(3)]{Fin16}, and $x\in\Q^\times$.  Since $\langle p\tau\rangle=s\tau$, \eqref{eq:fexact}
gives \eqref{eq:fdict} with a nonzero rational factor.
\end{proof}

\begin{remark*}[Coleman's formula]
On the smooth projective Fermat curve $X_7\colon X^7+Y^7=1$ the classes
$\omega_{a,b}=X^{a-1}Y^{b-7}dX$, $0<a,b<7$, $a+b\ne7$, form a rational eigenbasis
\cite[\S2, p.~198, before Lemma~1]{Gro78}.  The map $\varpi\colon(X,Y)\mapsto(XY,2X^7-1)$ to
$C$ satisfies $\varpi^*e_\tau=-\omega_{\tau,\tau}$, because $d(XY)=-(2X^7-1)Y^{-6}dX$.  The formula
quoted from Coleman \cite{Col90} in
\cite[Definition~1, (22)--(23) and Theorem~1(i)]{Kas15}, with $m=7$ and $i=j=\tau$, expresses
the Frobenius coefficient of $\omega_{\tau,\tau}$ as a nonzero rational multiple of
$\Gp(\langle2s\tau\rangle/7)/\Gp(s\tau/7)^2$, in agreement with \eqref{eq:fdict}.  The proof of
the gamma dictionary does not use it.  For the beta factor
$\Gp(1/7)^2/\Gp(2/7)$ in a logarithmic period congruence, see Kashio and Yoshida's account of
Ogus's Proposition~2.4 \cite{Ogu90} in \cite[\S5, Remark~1, pp.~198--199]{KY09}.
\end{remark*}

\subsection{The single-vector case of the multiplicity estimate}

\begin{proposition}\label{prop:single}
There is no nonzero $y\in\Hone(A/\Q)\otimes\Qbar$ with $\Pi_*y\in\Hone(A/\Q)\otimes\Qbar$.
More generally, let $a_0,a_1,a_2\in\Qbar$ and $\tau\in G$ with $a_1,a_2\ne0$.  Then
$a_0+a_1f_\tau+a_2f_\tau f_{s\tau}\ne0$.
\end{proposition}

\begin{proof}
Suppose $0\ne y$ and $z=\Pi_*y$ are both algebraic. Choose
a number field $E\subset k$ containing their coordinates and $K$,
and base change the good models to the integers of $E_v$.
Apply Remark~\ref{rem:single} to $A^2$ with source the model of
$A$, $(g,b)=(6,3)$, $u=(1,\Pi)$ on the special fibres and
$\Lambda=0$, $h=3$. This graph is a closed immersion and
$v=(y,z)=u_{\rm cris}y$ spans an algebraic line in $W_*$, so
$w=1$ and $t=0$. A positive-dimensional quotient kills $v$.
Thus $v\in\Hone(C')\otimes k$ for the connected kernel $C'$,
a proper abelian subvariety of $A^2$.

By Lemma~\ref{lem:Aend} and complete reducibility, any nonzero
quotient of $A^j$ has an $A$-factor up to isogeny. In particular
$C'$ is contained in the kernel of a nonzero row
$(n_1,n_2)\in K^2$ after clearing denominators. By \ref{F:BO}
and transposition, $(n_1+n_2\Pi)_*y=0$ on crystalline homology.
If $n_2\ne0$, vanishing of $n_1+n_2\Pi$ would put $\Pi$ in $K$,
contrary to Lemma~\ref{lem:Pi}(a). If $n_2=0$ then $n_1\ne0$.
This nonzero element is invertible by Lemma~\ref{lem:Pi}(b),
contradicting $y\ne0$ and proving the first assertion.

Suppose $a_0+a_1f_\tau+a_2f_\tau f_{s\tau}=0$ with
$a_1a_2\ne0$. If $a_0=0$, then $f_{s\tau}=-a_1/a_2$ since
$f_\tau\ne0$, contradicting the first assertion on
$e^\vee_{s^2\tau}$. Take $E$ containing $K$ and all three
coefficients and again use the base-changed models over
$\cO_{E_v}$. With source $A^2$ and target $A^3$ take
$(b,g)=(6,9)$, $\Lambda=0$, $h=6$ and the closed immersion
$u(x_1,x_2)=(-\Pi x_1-\Pi^2x_2,x_1,x_2)$ of special fibres.
Take $y=(a_1e^\vee_{s\tau},a_2e^\vee_{s^2\tau})$. Then
\[
  v=u_{\mathrm{cris}}y=\bigl(a_0e^\vee_\tau,\ a_1e^\vee_{s\tau},\ a_2e^\vee_{s^2\tau}\bigr),
\]
since $\Pi_*e^\vee_{s\tau}=f_\tau e^\vee_\tau$ and $\Pi_*^2e^\vee_{s^2\tau}=f_\tau f_{s\tau}e^\vee_\tau$.
This is a nonzero algebraic vector; Theorem~\ref{thm:zero} at $(g,b,w,t)=(9,6,1,0)$ and
Remark~\ref{rem:single} give a proper abelian subvariety $C'\subset A^3_{\Qbar}$ with $v\in
\Hone(C')$, hence a nonzero $K$-linear form $n=(n_1,n_2,n_3)$ with $n_*v=0$.  The three components
of $v$ lie in the three distinct eigenlines $e^\vee_\tau,e^\vee_{s\tau},e^\vee_{s^2\tau}$
($s$ has order $3$), on which $n_{i*}$ acts by the scalar $\tau_i(n_i)$ for the corresponding label,
so $\tau_i(n_i)a_{i-1}=0$ for each $i$, and since all $a_i\ne0$, $n=0$: a contradiction.
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:gamma}}{Proof of the gamma theorem}}

\emph{(a)} Let $\tau\in G$.  If $f_\tau$ were algebraic, then $y=e^\vee_{s\tau}\in\Hone(A/\Q)$ and
$\Pi_*y=f_\tau e^\vee_\tau$ would contradict Proposition~\ref{prop:single}.  So each $f_\tau$ is
transcendental, and by \eqref{eq:fdict} so is $\Gp(\langle2j\rangle/7)/\Gp(j/7)^2$ for each
$j=p\tau\in G$.

\emph{(b)} Keep $K=\Q(\zeta_7)$ fixed and enlarge the field of
definition $E\supseteq K$ as needed for Theorem~\ref{thm:Ebody}. Take $X=(A,\iota)$ and
$Y=(A,\iota\circ s)$. The old label $\lambda$ on $Y$ becomes
$\lambda\circ s=s\lambda$ since $G$ is abelian. Thus $Y$ has
type $s\Phi$ and its $\tau$-generator is $e_{s^{-1}\tau}$.
The special $p$-Frobenius is an isogeny $\bar X\to\bar Y$ and
\[
 \Pi\iota(x)=(\iota\circ s)(x)\Pi,\qquad
 \Pi^*e_{s^{-1}\tau}=f_{s^{-1}\tau}e_\tau .
\]
This is precisely $K$-linearity for the two actions. No
separability is required. For $s=2$ and $4$ respectively the
types $s\Phi$ are $\{2,4,6\}$ and $\{4,1,5\}$, meeting $\Phi$
in $\{2\}$ and $\{1\}$. Thus $d=3$ and $h=2$ in both cases.
In the graph proof of Theorem~\ref{thm:Ebody} one has
$(g,b,w,h)=(6,3,6,2)$, $\dim\Lambda=1$, and
Lemma~\ref{lem:hyp1E} supplies the rank condition on the entire
closure. Hence $2t\ge3$ for
$t=\trdeg_k k(f_\tau:\tau\in G)$, since the six coefficients
are merely permuted. This gives $t\ge2$.

Put $\Gamma_j=\Gp(j/7)$ for $1\le j\le6$. By \eqref{eq:fdict}
the coefficient field is contained in $k(\Gamma_1,\ldots,\Gamma_6)$.
Both $p$ and $2$ permute $D$, so \eqref{eq:fdict} and
Lemma~\ref{lem:Pi}(c) give
\[
 1\doteqa\prod_{\tau\in D} f_\tau
   \doteqa(\Gamma_1\Gamma_2\Gamma_4)^{-1}.
\]
The same product follows from the Gross--Koblitz formula
\cite[Theorem~4 and Appendix~2, pp.~168--169]{Rob01} with
$q=p^3$ and $a=(q-1)/7$: the cyclic digit rotations give
$1/7,2/7,4/7$, and the Gauss sum and the accompanying power
of a root of $X^{p-1}+p$ are nonzero and algebraic.
Thus $\Gamma_4\in k(\Gamma_1,\Gamma_2)$. Weak reflection
\cite[Appendix~1, p.~169]{Rob01}
$\Gp(x)\Gp(1-x)\in\{\pm1\}$ holds also at $2$: the unit
recursion changes the product by a sign at consecutive integers,
and continuity extends this to $\Z_p$. It follows that
$\Gamma_{7-j}\in k^\times\Gamma_j^{-1}$ for $j=1,2,4$.
The whole field is therefore $k(\Gamma_1,\Gamma_2)$, of
transcendence degree exactly two. This proves the asserted
algebraic independence.\qed

\begin{proposition}\label{prop:lin}
For every $\tau\in G$ the numbers $1$, $f_\tau$, $f_\tau f_{s\tau}$ are linearly independent
over $\Qbar$.  For $p\equiv2\pmod7$ the numbers $1$,
$\Gp(4/7)/\Gp(2/7)^2$ and $\Gp(1/7)^2/\Gp(2/7)$ are linearly independent over $\Qbar$.
\end{proposition}

\begin{proof}
A relation $a_0+a_1f_\tau+a_2f_\tau f_{s\tau}=0$ with $a_i\in\Qbar$ not all zero has, by
Proposition~\ref{prop:single}, either $a_1=0$ or $a_2=0$.  If $a_2=0$ then $a_0+a_1f_\tau=0$, so $f_\tau$
is algebraic unless $a_0=a_1=0$, contradicting (a).  If $a_1=0$, $a_2\ne0$: then $a_0+a_2f_\tau
f_{s\tau}=0$, so $f_\tau f_{s\tau}\in\Qbar$ (or $a_0=0$, impossible as $f_\tau f_{s\tau}\ne0$), and
by Lemma~\ref{lem:Pi}(c) $f_{s^2\tau}\in\Qbar$, contradicting (a).  If $a_1=a_2=0$ then
$a_0=0$. For the gamma form, by \eqref{eq:fdict} with $p\equiv2\pmod7$,
$f_1\doteqa\Gp(4/7)/\Gp(2/7)^2$, $f_2\doteqa\Gp(1/7)/\Gp(4/7)^2$, and the relation $\Gp(1/7)
\Gp(2/7)\Gp(4/7)\in\Qbar^\times$ gives $f_1f_2\doteqa\Gp(1/7)^2/\Gp(2/7)$.  The linear
independence over $\Qbar$ of $1$ and two other numbers is not affected when these two are
multiplied by nonzero algebraic numbers; so the case $\tau=1$ of the first assertion gives the second.
\end{proof}

\section{Results used in the proofs}
\label{sec:inputs}

For the reader's convenience we list the results that the proofs quote; each is
cited at the point of use.
\begin{enumerate}[label=(C\arabic*)]
\item By \cite[Theorem~1.1, p.~1]{OAI26c}, on any complex CM abelian
  variety the Betti cycle map with rational coefficients surjects onto
  the rational Hodge classes in each codimension.  This includes all
  finite products of such varieties and all their powers.
\item The framework of \cite[\S2]{AF25}, Definitions~5.1, 5.3, 5.8,
  7.4, 7.6, Remark~5.2, Theorems~4.4, 6.3, 6.4,
  Proposition~6.10, proof of Proposition~7.8 and Conjecture~8.3, with
  Theorem~\ref{thm:H} of Section~\ref{subsec:AF}, which rests on
  \cite[Th\'eor\`eme~1, p.~978]{Kah03} and \cite[Corollary~8.3]{OAI26c}
  and, for the cycle classes and the trace of crystalline cohomology over
  finite fields, on \cite[Theorem~15.1 and Corollary~15.2(a),(c)]{Bak26p};
  the equality of
  homological and numerical equivalence on abelian varieties in
  characteristic $0$, as recalled in \cite[\S2a, p.~10]{Mil22}.  For
  Remark~\ref{rem:ramified}: \cite[Examples~5.13 and~7.1]{AF25}.
\item The universal vector extension \cite[Theorem~2.2.2(1)]{Cai14},
  its global functions \cite[Theorem~2.1]{FM22} and
  its invariant forms \cite[Propositions~2.4 and~2.7]{FM22},
  comparison and Frobenius \cite[Proposition~11.5 and proof of
  Corollary~11.6]{IIK21}, \cite[pp.~324, 337]{Tsu02},
  functoriality on tubes \cite[Proposition~5.1]{Tam14},
  \cite[Theorem~3.2.6 and Scholium~3.2.11]{CD09},
  and the comparison for families \cite[Propositions~3.1--3.2]{Laz17}.
\item Admissibility in good reduction
  \cite[Theorem~1.1 and preceding paragraph, p.~324]{Tsu02},
  stability under tensor operations and direct factors, and the
  implication from admissibility to weak admissibility
  \cite[\S5.3.3, Theorem~5.3.5(ii), Propositions~5.4.1(ii)
  and~5.4.2(i), pp.~161--163]{Fon94}.
\item Complex multiplication \cite[Example~2.9, Propositions~3.12--3.13,
  Corollary~7.10 and Proposition~7.12]{Mil20}, Tate's homomorphism
  and endomorphism theorems \cite[Main Theorem and Theorem~2]{Tat66},
  the local invariant formula \cite[Theorem~1(ii), (1)]{Tat71}
  in the setting of the isogeny classification
  \cite[Main Theorem, p.~83]{Hon68}, and Kronecker's theorem for
  algebraic integers all of whose conjugates have absolute value $1$.
\item Projective translation operators \cite[\S4.1]{Phi86},
  the cube identity and numerical intersections for Cartier cuts
  \cite[Tags 0BFE, 0BEL, 0BEU and 0BES]{Stacks}, regular sequences and
  regular sections \cite[Tags 00NQ, 02JN, 0BUS and 0AYL]{Stacks}, formal
  functions and formal GAGA \cite[Tags 087U and 088E]{Stacks}, and, for the
  elimination, finite morphisms and integral elements
  \cite[Tags 01WN and 00H7]{Stacks}.
  Lemma~\ref{lem:zeroest} constructs the required equations and
  proves the degree bound directly.
\item Morita's gamma function \cite[p.~1 and (3)]{Fin16}, reflection and
  the Gross--Koblitz formula \cite[Theorem~4 and Appendices~1--2]{Rob01},
  and, for the gamma dictionary of Section~\ref{sec:gamma}, the expansion of
  crystalline classes at a point \cite[\S5.1, Lemma~5.8.2 and (5.9.1)]{Kat81}
  together with \cite[Remark~(2.6)(ii)]{BO83}.
\item The Fermat eigenform basis \cite[\S2, p.~198]{Gro78}, for the remark on
  Coleman's formula in Section~\ref{sec:gamma}.
\item Chebotarev's density theorem for the remark following the
  proof of Theorem~\ref{thm:dihedral}.
\item For Appendix~\ref{app:ramified}: Diamond's function, its reflection
  formula and the distribution formula
  \cite[(8), (10) and (12)]{Fin16}; the formula of Ferrero and Greenberg
  \cite[Proposition~1, p.~91]{FG78}; and the description of the comparison
  isomorphism by parallel transport
  \cite[Theorem~(2.4), Corollary~(2.5) and Remark~(2.9)]{BO83}.
\end{enumerate}

\appendix
\section{\texorpdfstring{The ramified case $F=\Q(\sqrt{-3})$, $p=3$}{The ramified case}}
\label{app:ramified}

This appendix records the computation behind Remark~\ref{rem:ramified}.
We use the Iwasawa logarithm with $\log_3 3=0$ and Diamond's log
gamma function on $\Cp\smallsetminus\Z_3$ in the convention of
\cite[(8) and (10), p.~2]{Fin16},
\[
  G_3(x)=\int_{\Z_3}F(x+t)\,dt,\qquad F(y)=y\log_3 y-y,
\]
the Volkenborn integral, so that $G_3(1-x)=-G_3(x)$ and $F(y/3)=F(y)/3$ give $3G_3(u/3)=\int_{\Z_3}F(u+3t)\,dt$.
In this appendix matrices are written in bold letters.

\subsection{\texorpdfstring{The computation of \cite[I.4.6.4]{And03} and the product of \cite{AF25}}{The computation of Andre and the product of Ancona and Fratila}}
\label{subsec:andre}

Let $-3n$ be a fundamental discriminant with $3\nmid n$. Write
$\varepsilon=\chi_{-3}\chi'$ for its character, where
$\chi_{-3}=(\frac{-3}\cdot)$ and
$\chi'(u)=(n/u)$ is the Kronecker character of discriminant $n$,
trivial at conductor $1$. It is even since both $\varepsilon$
and $\chi_{-3}$ are odd. Let $h_n$ and $w_n$ be the class number and the
number of roots of unity of $\Q(\sqrt{-3n})$.  For $u$ prime to $m$ let
$\langle u/m\rangle$ be the rational number in $(0,1]$ with
$m\langle u/m\rangle\equiv u\pmod m$.  The computation of
\cite[I.4.6.4, pp.~50--51]{And03} rests on a formula of Ogus \cite{Ogu90} and
on Coleman's computation of the Frobenius matrices of Fermat curves
\cite{Col90}.  In it the
logarithm $\log_3\kappa$ of the number $\kappa$ considered there is brought
to the form
\begin{equation}\label{eq:andreG}
 \frac{w_n}{2h_n}\sum_{u\in(\Z/3n)^\times}\varepsilon(u)\,
 G_3\bigl(\langle u/3n\rangle\bigr),
\end{equation}
and this expression is then rewritten, ``by the Ferrero--Greenberg
formula'', as
\begin{equation}\label{eq:andreGamma}
 \frac{w_n}{2h_n}\sum_{v\in(\Z/n)^\times}\chi'(v)\,
 \log_3\Gamma_3\bigl(\langle v/n\rangle\bigr).
\end{equation}
The ramified case of \cite[Example~5.13, p.~18]{AF25} gives, with positive
representatives, the number
\[
 \kappa=\prod_{\substack{1\le u\le n\\(u,n)=1}}
             \Gamma_3(u/n)^{\chi'(u)w_n/(2h_n)} ,
\]
whose Iwasawa logarithm is \eqref{eq:andreGamma}, as the relevant $p$-adic
period.  The expressions \eqref{eq:andreG} and
\eqref{eq:andreGamma} are not equal: for $n=1$ the first is a $3$-adic unit
and the second is $0$.  We show this in three steps.

\emph{The expression \eqref{eq:andreGamma} is zero for every $n$.}
Clear the exponents of $\kappa$ by raising to $2h_n$. For $n>1$ the units pair
under $u\mapsto n-u$ with equal weights (the only possible fixed
case $n=2$ is excluded by the discriminant condition).
Reflection \cite[Appendix~1, p.~169]{Rob01} and $2\mid w_n$ give
$\kappa^{2h_n}=1$. At $n=1$ the representative is $1$ and
$\kappa=\Gamma_3(1)^3=-1$.  The Iwasawa logarithm vanishes on roots of unity,
so \eqref{eq:andreGamma} is zero.

\emph{The two expressions differ by the character $\chi_{-3}$.}
For $x\in\Z_3$ use the distribution formula that connects the functions of
Morita and of Diamond \cite[(12), p.~3]{Fin16}, with the integer $3$. Its
logarithmic correction vanishes since $\log_3 3=0$. Writing $v=u+jn$ for
$0\le j<3$ gives
\[
 \sum_{u=1}^{n}\chi'(u)\log_3\Gamma_3(u/n)
 =\sum_{\substack{1\le v\le 3n\\3\nmid v}}\chi'(v)G_3(v/(3n)).
\]
So \eqref{eq:andreGamma} is the sum \eqref{eq:andreG} with the weight
$\varepsilon(u)$ replaced by $\chi'(u)$: in each term the factor
$\chi_{-3}(u)$ is missing.  For $n=1$ we have $w_1/(2h_1)=3$, and the
expressions \eqref{eq:andreGamma} and \eqref{eq:andreG} are
$3(G_3(1/3)+G_3(2/3))=0$ and $3(G_3(1/3)-G_3(2/3))$ respectively.
The latter is congruent to $1$ modulo $3$ by Lemma~\ref{lem:cong}.

\emph{The formula of Ferrero and Greenberg.}  Let $p$ be an odd prime,
$\omega$ the Teichm\"uller character, and $\psi$ a primitive even Dirichlet
character such that the conductor $d$ of $\psi_1=\psi\omega^{-1}$ is prime to
$p$.  The formula reads
\[
  L_p'(0,\psi)=\sum_{c=1}^{d}\psi_1(c)\log_p\Gamma_p(c/d)
  +(1-\psi_1(p))\,B_{1,\psi_1}\log_pd
\]
\cite[Proposition~1, p.~91]{FG78}.  The weight $\psi_1$ of the values of
$\log_p\Gamma_p$ is then an odd character of conductor prime to $p$.  In
\eqref{eq:andreGamma} the weight $\chi'$ is even, and in \eqref{eq:andreG}
the weight $\varepsilon$ has conductor $3n$.  So the passage from
\eqref{eq:andreG} to \eqref{eq:andreGamma} is not an instance of that
formula.  Ferrero and Greenberg note that the similar formula of Diamond, in
terms of $G_p$, remains valid when $p$ divides $d$
\cite[pp.~92--93]{FG78}.

This subsection concerns the formulas printed in \cite{And03} and
\cite{AF25}.  It is independent of Theorem~\ref{thm:Ebody}, by which the
periods in question are transcendental (Remark~\ref{rem:ramified}).  It does
not use any identification of the number $\kappa$ of \cite{And03}, which is
defined through a semilinear action of the Weil group, with the coefficient
of the linear endomorphism computed in Section~\ref{subsec:goodmodel}.

\subsection{A congruence}

\begin{lemma}\label{lem:cong}
$3G_3(u/3)\equiv F(u)\pmod 3$ for $u\in\{1,2\}$.  Hence $3\bigl(G_3(1/3)-G_3(2/3)\bigr)\equiv1\pmod 3$.
\end{lemma}

\begin{proof}
$3G_3(u/3)$ is the limit of the averages of $F(u+3j)$ over $0\le j<3^m$.  Taylor expansion gives
$F(u+s)=F(u)+s\log_3u+\sum_{l\ge2}(-1)^l s^l/(l(l-1)u^{l-1})$, with $s=3j$.  Now $3\log_3u\in9\Z_3$, since
$\log_31=0$ and $\log_32=\log_3(1-3)\equiv-3\pmod 9$; and for $l\ge2$, $v_3(3^l/(l(l-1)))\ge2$.  The averages
$3^{-m}\sum_{0\le j<3^m}j^l$ lie in $\tfrac13\Z_3$ uniformly.
For $m=0,1$ this is immediate. For $m\ge2$ group the three
lifts of each residue modulo $3^{m-1}$. The sum is congruent
to three times the preceding sum modulo $3^{m-1}$, hence is
divisible by $3^{m-1}$ by induction. This uniform loss also
preserves convergence since $l-v_3(l(l-1))\to\infty$.
So every term beyond $F(u)$ is $\equiv0\pmod 3$.  Finally $3G_3(1/3)\equiv F(1)=-1$ and $3G_3(2/3)\equiv F(2)=2\log_32-2\equiv-2$,
and the difference is $\equiv1$.
\end{proof}

\subsection{The period at a good model}
\label{subsec:goodmodel}

Let $\Delta_t=t^2+4$ and take the smooth proper Weierstrass family
$E_t:Y^2=X^3+tX^2-X$ over $\Z_3[t,1/\Delta_t]$, with discriminant
$16\Delta_t$. Complete the base $3$-adically, with Frobenius lift
$t\mapsto t^3$ (the image of $\Delta_t$ is a unit modulo $3$).
The relative de Rham cohomology of this family, with its Gauss--Manin
connection, carries a Frobenius structure coming from crystalline
cohomology; it realizes a convergent $F$-isocrystal on the special fibre of
the base, compatibly with base change
\cite[Propositions~3.1(2) and~3.2 and the base-change isomorphism displayed
before Proposition~3.2, pp.~7--8]{Laz17}, and it is an $F$-crystal in the
sense used in \cite[Remark~(2.9), p.~174]{BO83}.  Let $\pi=\sqrt{-3}$, a
uniformizer of $\Z_3[\pi]$.  The points $t=0$ and $t=\pi$ of the base are
congruent modulo the maximal ideal of $\Z_3[\pi]$, and the first has values
in $\Z_3$.  Here $|\pi|_3=3^{-1/2}$ is the radius $p^{-1/(p-1)}$: the ideal $(\pi)$ has
divided powers, since $e=2=p-1$, but the divided powers $\pi^n/n!$ do not
tend to zero, so the convergence at $t=\pi$ of the Taylor series with
divided powers is not automatic.  We use instead the convergence of the
horizontal sections of an $F$-crystal on the whole open unit disc
$|t|_3<1$, which holds for every ramification index.  By
\cite[Remark~(2.9), p.~174]{BO83} the connection induces a canonical
isomorphism from the fibre at $t=\pi$ to the fibre at $t=0$, tensored with
the fraction field, and its composite with the identification of the fibre
at $t=0$ with the crystalline cohomology of the special fibre $Y^2=X^3-X$ is
the comparison isomorphism of Berthelot and Ogus for $E_\pi$
\cite[Theorem~(2.4), pp.~169--170, and Corollary~(2.5), p.~171]{BO83}, which
is \ref{F:BO}; see \cite[Proposition~11.5]{IIK21}.
Thus transport from $0$ to $\pi$ along the Gauss--Manin connection is
comparison through the common crystalline fibre of $Y^2=X^3-X$.  The
convergence at $t=\pi$ of the series that occur is also checked directly
below.

Adjoin $i$ with $i^2=-1$ and $\sqrt\pi$ as necessary.
The special automorphism $[i]\colon(X,Y)\mapsto(-X,iY)$ of the special fibre
lifts to $E_0$, by the same formula, and acts by
$\mathbf J=\operatorname{diag}(i,-i)$ on the
row frame $e=(dX/Y,X\,dX/Y)$ at zero. On $E_\pi$ use
$x=\pi X-1$, $y=\pi\sqrt\pi\,Y$ to identify the curve with
$y^2=x^3+1$. For $\zeta=(-1+\pi)/2$, multiplication of $x$
by $\zeta$ lifts the special automorphism $X\mapsto X+1$,
since $(1-\zeta)/\pi=(-1-\pi)/2$ reduces to $1$.

In the frame $e$ one has
\[
 \Delta_t\nabla_t e=e\,\mathbf G,\qquad
 \mathbf G=\begin{pmatrix}-t/2&-1\\-1&t/2\end{pmatrix}.
\]
Indeed, differentiating at fixed $X$ gives
$\partial_t(1/Y)=-X^2/(2Y^3)$, and the two entries of
$\Delta_t\partial_t e-e\,\mathbf G$ are the relative exact differentials of
$(2X^2+tX)/Y$ and $(-tX^2+2X)/Y$, respectively. These identities
of second-kind forms compute the proper de Rham classes.
Write the transported basis as $e(t)\boldsymbol\Phi(t)$, where
$\boldsymbol\Phi=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$.
Then
\[
 \Delta_t\boldsymbol\Phi'=-\mathbf G\boldsymbol\Phi,\qquad
 \boldsymbol\Phi(0)=\mathbf I,\qquad \det\boldsymbol\Phi=1
\]
by horizontality and trace zero. In either column, with entries $u$ above
and $z$ below,
\[
 \Delta_tu'=tu/2+z,\qquad \Delta_tz'=u-tz/2.
\]
Eliminating $u=\Delta_tz'+tz/2$ gives
\[
 \Delta_tz''+2tz'+z/4=0,\qquad
 z_{k+2}=-\frac{(2k+1)^2}{16(k+1)(k+2)}z_k
 \quad\left(z=\sum_{k\ge0}z_kt^k\right).
\]
The initial pairs $(z(0),z'(0))$ for $c,d$ are $(0,1/4)$
and $(1,0)$ respectively. Iterating at $k=2j$ and $k=2j+1$
and using $\pi^2=-3$ yields
\[
 d(\pi)=A_0=\sum_{j\ge0}\frac{3^j(1/4)_j^2}{(2j)!},
 \qquad
 c(\pi)=\frac{\pi}{4}B_0,\qquad
 B_0=\sum_{j\ge0}\frac{3^j(3/4)_j^2}{(2j+1)!}.
\]
Here $(x)_j=\prod_{0\le l<j}(x+l)$. Each progression
$4l+1$ or $4l+3$, $0\le l<j$, in the product contains at least
$\lfloor j/3^a\rfloor$ multiples of $3^a$ for each $a\ge1$.
Both factorials have valuation at most $j$, by Legendre's
formula. Thus both terms have valuation at least $2v_3(j!)$,
which tends to infinity.

The frame $(dx/y,x\,dx/y)$ from the rational model is
$\pi^{-1/2}e(\pi)\mathbf T$ with
$\mathbf T=\left(\begin{smallmatrix}1&-1\\0&\pi\end{smallmatrix}\right)$.
In it the matrix of the special pullback is
$\mathbf S=\mathbf T^{-1}\boldsymbol\Phi(\pi)\mathbf J\boldsymbol\Phi(\pi)^{-1}\mathbf T$, whence
\[
 \mathbf S_{21}=2i\,c(\pi)d(\pi)/\pi=ir,\qquad r=A_0B_0/2.
\]
On the special fibre $[i]$ conjugates $X\mapsto X+1$
to its inverse. By functoriality $\mathbf S$ therefore interchanges
the two eigenlines of $\operatorname{diag}(\zeta,\zeta^2)$
in the rational model frame. Its diagonal vanishes and
$\mathbf S^2=-\mathbf I$, giving
\[
 \mathbf S=\begin{pmatrix}0&i/r\\ir&0\end{pmatrix}.
\]
For $j\ge3$ the valuation bound above is at least two.
The terms $j=0,1,2$ give $A_0\equiv1+3/32+225/6144\equiv4$
and $B_0\equiv1\pmod9$, after cancellation. Thus
$r\in\Z_3^\times$, $r\equiv2$ and $-r\equiv7\pmod9$.
For the higher precision check the same bound is at least
eight for $j\ge9$. Summing $0\le j\le8$ gives
$(A_0,B_0,r)\equiv(1777,5446,3314)\pmod{3^8}$.

\begin{proposition}\label{prop:ramnonzero}
$-r\in1+3\Z_3$ and $v_3(\log_3(-r))=1$.  In particular $r\ne\pm1$ and the entry $ir$ is not an element of $3^{\Q}\mu_\infty$.
\end{proposition}

\begin{proof}
Since $-r\equiv7=1+6\pmod 9$, $-r=1+3w$ with $w\equiv2\pmod 3$, and $\log_3(1+3w)\equiv3w\pmod 9$, so the valuation is $1$.
The last assertion follows because $\log_3$ vanishes on $3^{\Q}\mu_\infty$ and $\log_3(-r)\ne0$.
\end{proof}

Thus in this frame the geometric entry $ir$ cannot equal the
value $\kappa=-1$ at $n=1$ of the product printed in
\cite[Example~5.13, p.~18]{AF25},
even up to $3^{\Q}\mu_\infty$. Proposition~\ref{prop:ramnonzero} alone
does not exclude that $r$ is algebraic; that is excluded by
Theorem~\ref{thm:Ebody} (Remark~\ref{rem:ramified}).

\begin{remark}[A computation]\label{rem:numerical}
Compute $A_0$, $B_0$ and $r$ from the series above, and
$3G_3(u/3)$ for $u=1,2$ from the expansion
\[
  3G_3(u/3)=\int_{\Z_3}F(u+3t)\,dt
  =F(u)-\tfrac32\log_3u+\sum_{l\ge2}\frac{(-1)^l\,3^l\,B_l}{l(l-1)\,u^{l-1}},
\]
obtained from the Taylor expansion of $F$ used in the proof of
Lemma~\ref{lem:cong}, the Volkenborn integral of $t^l$ being the Bernoulli
number $B_l$, with $B_1=-1/2$.  In exact rational arithmetic, reduced modulo
a power of $3$, one finds
\[
  3\log_3r\ \equiv\ 9\bigl(G_3(1/3)-G_3(2/3)\bigr)-2\log_32\pmod{3^{200}} .
\]
Here the series for $A_0$ and $B_0$ are truncated at $j\le223$ and the
expansion above at $l\le252$; the logarithms
$\log_32=\tfrac12\log_3(1+3)$ and $\log_3r=\tfrac12\log_3(1+(r^2-1))$ are
computed from the series $\log_3(1+y)=\sum_{k\ge1}(-1)^{k+1}y^k/k$ truncated
at $k\le635$; and all quantities are reduced modulo $3^{212}$.
So, to this precision,
$\log_3r=3(G_3(1/3)-G_3(2/3))-\tfrac23\log_32$: the logarithm of the entry
obtained above by transport is the expression \eqref{eq:andreG} for $n=1$,
up to the term $\tfrac23\log_32$, and it is not the expression
\eqref{eq:andreGamma}, which is $0$.  This is the result of a computation.
It is not proved here beyond the stated precision, and no proof in this
paper uses it.
\end{remark}

\subsection{Checks of the method}

\emph{Compatibility.} In the frame $e(\pi)$ the lift of
$X\mapsto X+1$ acts by
$\mathbf R=\left(\begin{smallmatrix}\zeta&1\\0&\zeta^2\end{smallmatrix}\right)$,
since $\zeta(1-\zeta)=\pi$. Put $\mathbf R_0=\boldsymbol\Phi(\pi)^{-1}\mathbf R\boldsymbol\Phi(\pi)$.
The special-fibre conjugation gives $\mathbf J^{-1}\mathbf R_0\mathbf J=\mathbf R_0^{-1}$ exactly.

\emph{Unramified control.}
Write $\boldsymbol\Phi(\pi)=\left(\begin{smallmatrix}a&\pi b'\\
\pi c'&d\end{smallmatrix}\right)$ with entries $a,b',c',d\in\Q_3$
by the parities of the horizontal solutions. Since $\mathbf R_0$ has
trace $-1$ and determinant one, the conjugation gives diagonal
entries $-1/2$ and off-diagonal product $\beta\gamma=-3/4$.
The diagonal difference is $\pi(ad-3b'c'+2c'd)=0$.
Combining with $ad+3b'c'=1$ gives for the upper-right entry
\[
 \beta=d^2-3b'd=-d/(2c')=-2A_0/B_0\in\Z_3^\times .
\]
Moreover $\beta\equiv1\pmod9$, because $A_0\equiv4$ and $B_0\equiv1\pmod9$,
and the lower-left entry $\gamma=-3/(4\beta)$ lies in $3\Z_3$.  So
$\mathbf R_0$ has entries in $\Z_3$ and reduces modulo $3$ to
$\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$, the matrix of
$X\mapsto X+1$ on the special fibre in the frame $(dX/Y,X\,dX/Y)$.  This is
as it must be, since $\mathbf R_0$ is the matrix of that automorphism on the
crystalline cohomology of the special fibre over $\Z_3$.

\emph{Scope.} The ramified transport computation here treats $n=1$.
For $n=8$, \cite[Example~5.13, p.~18]{AF25} notes that
$(8/3)=-1$ and reports algebraicity. The four weights at
$1,3,5,7$ are $+1,-1,-1,+1$ respectively, as also seen in
\cite[I.4.6.4, p.~51]{And03}. Thus the displayed product satisfies
\[
 \kappa^{2h_8}=
 \left(\frac{\Gamma_3(1/8)\Gamma_3(7/8)}
 {\Gamma_3(3/8)\Gamma_3(5/8)}\right)^{w_8}=1
\]
by reflection and the evenness of $w_8$. This checks the printed
product only. We make no identification of that product with a
geometric period for discriminant $-24$.
The coefficient $\alpha$ of Corollary~\ref{cor:quadratic}, defined through
\ref{F:BO}, is transcendental for every imaginary quadratic field, so for
discriminant $-24$ at every place above $3$ as well.
Nothing in the proof of Theorem~\ref{thm:Ebody} uses the unramifiedness of $F$ at $p$: the lift, the zero estimate, the local lengths and the product formula are insensitive to the ramification index, which enters only as a constant.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing. The author reviewed and
approved the final manuscript and accepts full responsibility for its
contents.

\end{document}